\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage{lmodern}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm,mathrsfs}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=2,
  pdfpagemode=UseOutlines,
  bookmarksdepth=2,
  pdftitle={Sharp constants in gradient and logarithmic Sobolev inequalities on Heisenberg groups},
  pdfauthor={Sheng-Chen Mao},
 backref=page
 ]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\title{\Large\bf Sharp constants in gradient and logarithmic Sobolev inequalities on Heisenberg groups}
\author{Sheng-Chen Mao \and Ye Zhang}
\date{}
\begin{document}
\maketitle
\pdfbookmark[1]{Abstract}{abs}
\noindent\textbf{Abstract.} We establish intrinsic representations and sharp
dimension asymptotics for the best constants in the heat semigroup
gradient inequality and the logarithmic Sobolev inequalities for
Haar and heat kernel measures on the Heisenberg groups $\mathbb H^n$.
Our approach combines weighted perimeter duality and divergence-free
matrix corrections, magnetic Fourier analysis and entropy duality,
as well as spectral approximation based on exact moment identities.
In particular, we determine the first correction of order $n^{-2}$
to the logarithm of the optimal product Gaussian quotient for the
Haar logarithmic Sobolev inequality, derive an expansion through
order $n^{-4}$ for the sharp heat kernel Poincar\'e constant, and
obtain finite approximation formulas for the three nonlinear sharp
constants with explicit global error bounds.



\section{Introduction}

The problem of determining a best constant is different from that of proving the existence of a functional inequality. On a Euclidean space the gradient commutes with the heat semigroup, and the Gaussian logarithmic Sobolev constant is known exactly. On the Heisenberg group the horizontal derivatives do not commute with the semigroup. We seek a quantitative description of this failure, its effect on the sharp entropy inequalities, and the geometry of their extremizers.

In the setting below these questions lead to three distinct variational problems: one for weighted horizontal variation, one for an entropy power on Haar measure, and one for entropy relative to the heat kernel. The main observations are, respectively, a divergence correction orthogonal to the kernel gradient, a magnetic energy inequality with an exact information deficit, and the separation of a nonlinear entropy quotient from its quadratic limit at constants. We treat these mechanisms before giving explicit approximation formulas; a finite list of trial functions alone cannot identify a sharp constant with a global error bound.

\subsection{Setting and  notation}\label{notn}

For $n\ge1$, let $\mathbb H^n=\mathbb R^{2n}\times\mathbb R$ be the Heisenberg group with multiplication
\begin{equation*}
 (w,z)(w',z'):=\big(w+w',z+z'+\tfrac12\langle Jw,w'\rangle\big),
 \qquad J(x,y):=(-y,x),
\end{equation*}
where $x,y\in\mathbb R^n$ and $w=(x,y)$. We use Lebesgue Haar measure $dg=dw\,dz$ and write
\[
 D:=2n+1,\qquad q:=n+1,\qquad Q:=2q
\]
for the topological dimension, half the homogeneous dimension, and the homogeneous dimension, respectively. The group dilations are $\delta_s(w,z):=(sw,s^2z)$. The horizontal vector fields and the sub-Laplacian are
\begin{equation*}
 X_j:=\partial_{x_j}-\tfrac12y_j\partial_z,\qquad
 Y_j:=\partial_{y_j}+\tfrac12x_j\partial_z,\qquad
 \Delta_H:=\sum_{j=1}^n(X_j^2+Y_j^2).
\end{equation*}
Put $\nabla_H:=(X_1,\ldots,X_n,Y_1,\ldots,Y_n)$, $P_t:=e^{t\Delta_H}$, and let $p_t$ be the heat kernel of $P_t$. Write $d\mu_t:=p_t\,dg$, $p:=p_1$, and $\mu:=\mu_1$. When a rank must be indicated explicitly, $\mu^{(n)}$ denotes the time one heat kernel measure on $\mathbb H^n$. With $r:=|w|$ the classical kernel formula (see, e.g., Lust-Piquard \cite{LP03}) is
\begin{equation}\label{kform}
 p(w,z)=\frac1{2\pi(4\pi)^n}\int_{\mathbb R}
       \left(\frac{\lambda}{\sinh\lambda}\right)^n
       e^{-r^2\lambda\coth\lambda/4+i\lambda z}\,d\lambda .
\end{equation}
In particular, we may write $p(r,z)$ for the radial expression of $p(w,z)$.

We denote the identity of the group by $o$, the Carnot--Carath\'eodory distance by $d$, and $d(o,g)$ simply by $d(g)$. For $R>0$ put
\[
 B_R:=\{g:d(g)<R\},\qquad D_R:=[-R,R]^{2n}\times[-R^2,R^2].
\]
For a positive measure $\nu$ define
\begin{align*}
 \mathcal E_\nu(f)&:=\int|\nabla_H f|^2d\nu,\qquad
 \mathcal E(f):=\mathcal E_{dg}(f),\\
 \operatorname{Ent}_\nu(f^2)&:=\int f^2\log\frac{f^2}{\int f^2d\nu}\,d\nu,
 \qquad S(f):=\int f^2\log f^2\,dg .
\end{align*}
We use $0\log0=0$. The entropy $S(f)$ may take the value $-\infty$. For a probability measure $\nu$ we write $\nu f:=\int f\,d\nu$ and
$\operatorname{Var}_\nu(f):=\int|f-\nu f|^2d\nu$.
We use the unweighted norms $\|\cdot\|_p$ unless the measure is explicitly specified. The space $W_H^{1,2}(\nu)$ is the closure of $C_c^\infty(\mathbb H^n)$ under $(\|f\|_{L^2(\nu)}^2+\mathcal E_\nu(f))^{1/2}$. Also set
\[
 \Gamma(f,g):=\nabla_Hf\cdot\nabla_Hg,\quad
 \Gamma(f):=\Gamma(f,f),\quad
 \Gamma_2(f):=\tfrac12\Delta_H\Gamma(f)-\Gamma(f,\Delta_H f).
\]
The sharp horizontal Sobolev exponent and constant in our normalization are denoted by
\[
 p_*:=2q/n,\qquad S_n:=\frac{(n!)^{1/q}}{\pi n^2};
\]
see \eqref{FS} below.

For the endpoint gradient problem, let $e$ be a horizontal unit direction, $\widehat X_e:=\partial_e-\tfrac12\langle Jw,e\rangle\partial_z$ the corresponding right invariant vector field, and $b_e:=-\widehat X_e p$. The weighted variation, weighted perimeter and directional load are denoted by
\begin{align*}
 \mathcal V(f)&:=\int p\,d|D_H f|,\\
 P_\mu(E)&:=\mathcal V(1_E),\\
 N_e(f)&:=\int f b_e\,dg,\qquad N_e(E):=N_e(1_E).
\end{align*}
Here $D_H f$ denotes the horizontal distributional derivative. The weighted $BV$ space consists of $f\in L^1(\mu)$ of locally bounded horizontal variation with $\mathcal V(f)<\infty$; the load extends to that space by truncation, as shown in Section~\ref{geom}.

We denote by $C_n^\sharp$, $\alpha_n^\sharp$ and $\omega_n^\sharp$ the least constants in, respectively,
\begin{align}
 |\nabla_H P_t f|&\le C_n^\sharp P_t(|\nabla_H f|),\qquad t>0,\label{grad}\\
 S(f)&\le q\log(\alpha_n^\sharp\mathcal E(f)),\qquad \|f\|_2=1,\label{alsi}\\
 \operatorname{Ent}_{\mu_t}(f^2)&\le\omega_n^\sharp t\mathcal E_{\mu_t}(f),
 \qquad t>0 .\label{hlsi}
\end{align}
They are initially defined using $f\in C_c^\infty(\mathbb H^n)$. The two entropy inequalities extend to their natural form domains as verified below. Translation and dilation reduce the gradient estimate to time one at the identity, and dilation reduces the heat kernel entropy estimate to $\mu$. The normalization of $dg$ in \eqref{alsi} is important for the value of $\alpha_n^\sharp$. The associated sharp Poincar\'e constant and the symmetric generator of the closed weighted form are
\begin{align}
 \mathcal P_n^\sharp&:=\sup_{\mathcal E_\mu(f)>0}
       \frac{\operatorname{Var}_\mu(f)}{\mathcal E_\mu(f)},\label{pdef}\\
 A_\mu&:=-\Delta_H-\langle\nabla_H\log p,\nabla_H\rangle .\label{gen}
\end{align}
The expression for the generator is understood on smooth tests and the operator in the sense of the closed form. We write $\lambda_n$ for the bottom of the spectrum of $A_\mu$ on the mean zero subspace.

We work with real-valued functions, except where we explicitly use complex Fourier or spherical functions. The supremum in \eqref{pdef} is over the natural weighted form domain. Constants belong to $W_H^{1,2}(\mu)$ by cutoff at infinity; in particular linearization at constants is legitimate after bounded approximation. In the Haar problem the value $S(f)=-\infty$ gives a trivial inequality.

The endpoint estimate was established on $\mathbb H^1$ by Li \cite{Li06}, following the $L^p$ estimates ($p>1$) of Driver and Melcher \cite{DM05}. See also Bakry, Baudoin, Bonnefont, and Chafa\"i \cite{BBBC08}. Its extension to H-type groups was obtained by Eldredge \cite{Eld10} and by Hu and Li \cite{HL10}. Zhang \cite{Z23} studied preservation under tensorization and central sums, and Mao and Zhang \cite{MZ25} obtained sufficient conditions on groups of step two. Baudoin and Yang \cite{BY26} have since established the H.-Q. Li inequality on arbitrary Carnot groups with a constant depending only on homogeneous dimension. None of these existence results in itself determines the sharp excess of the endpoint constant over one.

The sharp heat kernel logarithmic Sobolev constant and the corresponding Haar problem were singled out by Antonelli, Calzi, and Gordina \cite[(1.1), Question~2.4]{ACG24}. Their sharp defective inequality allows every energy coefficient strictly greater than $4$ at time one, but no finite defect at coefficient $4$; it does not identify the sharp constant without a defect. Earlier heat kernel logarithmic Sobolev inequalities and extensions may be found in \cite{Li06,HZ10,BCH20,GL22}. In particular, the Brownian bridge gradient in \cite{BCH20} is different from the horizontal gradient used here. Gordina and Luo \cite[Remark~17]{GL26} use the three-dimensional isotropic constant as an admissible constant in a reduced infinite-dimensional setting; this is not a formula for its sharp value. The distinction between admissible uniform bounds and optimal constants is essential for the present paper.

We use $a\lesssim b$ to mean $a\le Cb$ for a positive constant independent of the relevant parameters, with a subscript when appropriate; $a\asymp b$ denotes both inequalities. In dimension asymptotics the implicit constants are absolute unless specified otherwise.

\subsection{The endpoint gradient constant}\label{gdat}

For a horizontal unit vector $e$, the directionally optimal gradient estimate is governed by a scalar load on sets. On the mean zero subspace of $L^2(\mu)$ consider
\[
 \mathscr F_e(f):=\tfrac12\mathcal V(f)^2-N_e(f),
\]
with value $+\infty$ outside weighted $BV$. Here the extended load on this subspace agrees with its $L^2$ pairing with $b_e/p$, by the Fisher information identity \eqref{fish}. The key point of the following result is that the perimeter supremum is a maximum, not merely the norm of a pointwise matrix.

\begin{theorem}\label{gmain}
For every $n\ge1$ and every horizontal unit vector $e$,
\begin{align}
 C_n^\sharp&=\max_{0<\mu(E)<1}\frac{N_e(E)}{P_\mu(E)}
       =\min_{\operatorname{div}_H(pZ)=\widehat X_ep}\|Z\|_{L^\infty(\mu)},\label{cgeo}\\
 C_n^\sharp&=\big(-2\min\mathscr F_e\big)^{1/2}.\label{cmin}
\end{align}
The maximum is over sets of finite weighted perimeter and the minimum over essentially bounded horizontal fields with the stated distributional divergence. The directional problem admits extremal sets. Every maximizing sequence of functions with median zero and unit weighted variation has a subsequence converging in $L^1(\mu)$, with convergence of its variations.

The explicit bounds are
\begin{align}
 \sqrt{\frac{3n+5}{3n+1}}&\le C_n^\sharp<\frac{n}{n-1},\qquad n\ge2,\label{cbd}\\
 \sqrt{\frac{38}{17}}&\le C_1^\sharp<3\cdot10^7.\label{c3bd}
\end{align}
As $n\to\infty$,
\begin{equation}\label{casym}
 1+\frac{2}{3n}-\frac{28}{81n^2}+O(n^{-3})
 \le C_n^\sharp\le1+\frac7{8n}+O(n^{-5/4}).
\end{equation}
The left expression is the expansion of a particular trial quotient; in particular $C_n^\sharp=1+\Theta(n^{-1})$. Moreover,
\begin{equation}\label{cmon}
 C_{n+m}^\sharp<C_n^\sharp\qquad(n,m\ge1).
\end{equation}
\end{theorem}

The lower bound in \eqref{cbd} is due to Eldredge \cite[Proposition~4.1]{Eld10}. Our upper bound comes from a divergence correction in the orthogonal complement of the two horizontal directions in which a radial kernel varies. The same matrix gives a useful $L^2$ comparison used later for the spectral gap. Its refinement in the two kernel coordinates produces \eqref{casym}. The growth rate $n^{-1}$ is sharp, whereas the leading coefficient of $C_n^\sharp-1$ is not determined. The large numeric upper bound in rank one serves only as an explicit initial bound for the approximation formulas.

Unlike the reverse Poincar\'e problem of Baudoin and Bonnefont \cite[Proposition~2.5]{BB16}, which has a quadratic covariance formulation, the endpoint problem requires a variation norm. The flux at infinity has limiting norm one; since $C_n^\sharp>1$, this yields compactness in the natural variation space. We then reduce the variational problem to at most four coordinates by the stabilizer of $e$, characterize the equality cases by their level sets, and exclude characteristic points on regular smooth extremal boundaries.

\subsection{The Haar logarithmic Sobolev constant}\label{adat}

For the Haar problem define
\begin{align}
 L_n&:=\frac{2n+1}{2nq}(\pi e)^{-(n+1/2)/q}
             \left(\frac8{2n+1}\right)^{1/(2q)},\label{Ln}\\
 \mathcal J_n&:=\int_{\mathbb R}(1+\sqrt{1+x^2})^n e^{-n\sqrt{1+x^2}}\,dx,
 \qquad U_n:=\frac{(2^{-n}\mathcal J_n)^{1/q}}{\pi q}.\label{Un}
\end{align}
The number $L_n$ is the maximum of the entropy power quotient among products of isotropic horizontal and central Gaussians. The upper comparison $U_n$ is a one-dimensional Gibbs integral. For the ground state formulation, let $M_n^\star$ be the infimum of $\|U\|_2^2$ over nonzero nonnegative $U\in W_H^{1,2}(dg)$ satisfying
\[
 -\Delta_H U=U\log U^2,\qquad
 \mathcal E(U)=S(U)=q\|U\|_2^2
\]
(the first equation in the distributional sense).

\begin{theorem}\label{amain}
For every $n\ge1$,
\begin{equation}\label{abd}
 L_n\left(1+\frac1{3n}\right)^{1/2}e^{-1/(6q)}
       \left(1+\frac1{18n^2}\right)^{-1+1/(2q)}
 \le\alpha_n^\sharp<U_n<S_n.
\end{equation}
In the full space, without assuming rotational invariance,
\begin{equation}\label{aasym}
 \log\frac{\alpha_n^\sharp}{L_n}=\frac1{12n^2}+O(n^{-3})
 \qquad(n\to\infty).
\end{equation}
The sharp Haar inequality is attained. Every extremizing sequence, after taking absolute values and normalizing its mass and energy, has a strongly convergent subsequence in the horizontal Sobolev space modulo left translations. A nonnegative normalized extremizer $u$ is smooth and strictly positive, and
\begin{equation}\label{atail}
 \lim_{d(g)\to\infty}\frac{-\log u(g)}{d(g)^2}=\frac1{2q},
 \qquad \|u\|_2^2=\mathcal E(u)=1.
\end{equation}
Furthermore,
\begin{equation}\label{amas}
 \alpha_n^\sharp=\frac{e}{q(M_n^\star)^{1/q}},
\end{equation}
and the mass infimum is attained.
\end{theorem}

The logarithmic inequality with the sharp Sobolev constant $S_n$ follows from the first order Folland--Stein inequality of Jerison and Lee \cite{JL88} by Jensen's inequality. See also \cite{CKR23,CKR24,Sug24,Y24}. For instance, the constant in \cite[Theorem~1.2]{Sug24} is $4^{-1/q}S_n$ with their central coordinate $s=-4z$ and their Haar measure $dw\,ds$. Pulling back and normalizing mass multiplies that constant by $4^{1/q}$, so the comparison in \eqref{abd} is with the same inequality. Frank and Lieb \cite{FL12} determine the best constants for conformally invariant Sobolev and dual inequalities, including a logarithmic inequality arising at fractional order zero. The latter is not the local, first order entropy power inequality \eqref{alsi}. The bound in \eqref{abd} improves the estimate from the sharp Sobolev inequality; the strict comparison with $U_n$ follows from the additional information estimate \eqref{Wnmag}.

The coefficient in \eqref{aasym} is the first correction to the product Gaussian trial. In particular
\[
 \log(\pi e n\alpha_n^\sharp)
 =\frac{-\log n+\log(4\pi)}{2n}
   +O\left(\frac{\log n}{n^2}\right).
\]
Our proof uses the unitary Fourier transform in the central variable. A magnetic commutator bounds the phase energy in terms of the amplitude energy and frequency. A conditional Fourier entropy inequality then displays the mutual information as part of a nonnegative deficit. Accounting for this deficit, rather than assuming radial symmetry of an extremizer, determines the coefficient $1/12$. Rearrangement is used only for an auxiliary Euclidean cost. We complement this argument with a compact CR sphere representation, where the energy is explicitly diagonal, and with geometric consequences of \eqref{atail}. These results concern the logarithmic energy, rather than the power nonlinearities in ground state formulations for Sobolev and Gagliardo--Nirenberg inequalities such as \cite{GKR26}. The compact sphere description is related to, but distinct from, the conformal spectral techniques in \cite{FL12,CLTW26}.

\subsection{Heat kernel logarithmic Sobolev and Poincar\'e constants}\label{wdat}

At a constant function the denominator of the entropy quotient vanishes. For $a\in[0,\infty]$ define, for a real $f\in W_H^{1,2}(\mu)$,
\begin{equation}\label{qamp}
 \mathcal S_a(f):=
 \begin{cases}
 \operatorname{Ent}_\mu((a+f)^2),&a<\infty,\\
 2\operatorname{Var}_\mu(f),&a=\infty .
 \end{cases}
\end{equation}
The endpoint $a=\infty$ represents the quadratic limit, not a constant test with positive energy. Write $\mathscr T:=Jw\cdot\nabla_w$ for the generator of the common phase rotation, $S_p:=\int p\log p\,dg$, and let $\lambda_n$ be as in Section~\ref{notn}.

\begin{theorem}\label{wmain}
For every $n\ge1$,
\begin{align}
 \omega_n^\sharp&=\max_{\substack{a\in[0,\infty],\ \mu g=0\\
                                 \mathcal E_\mu(g)=1}}\mathcal S_a(g),\label{wlim}\\
 \mathcal P_n^\sharp&=1/\lambda_n .
\end{align}
The maximum in \eqref{wlim} is attained after adjoining the endpoint amplitude. Both $\mathcal P_n^\sharp$ and $\omega_n^\sharp$ are strictly decreasing in $n$, and
\begin{equation}\label{wbd}
 4+\frac2n<2\mathcal P_n^\sharp\le\omega_n^\sharp\le4(C_n^\sharp)^2.
\end{equation}
As $n\to\infty$,
\begin{equation}\label{pasym}
 \begin{split}
 \mathcal P_n^\sharp
 &=2+\frac1n+\frac1{9n^2}+\frac{83}{972n^3}
       -\frac{20467}{583200n^4}+O(n^{-5}),\\
 \omega_n^\sharp&=4+\Theta(n^{-1}).
 \end{split}
\end{equation}
The first $2n$ positive eigenvalues of the symmetric generator coincide for $n\ge22$, and the next eigenvalue is at least $1-O(n^{-1/2})$ as $n\to\infty$.

On the common phase invariant algebra the sharp logarithmic Sobolev constant is
\begin{equation}\label{hopf}
 \sup_{\mathscr T f=0,\,\mathcal E_\mu(f)>0}
           \frac{\operatorname{Ent}_\mu(f^2)}{\mathcal E_\mu(f)}=4.
\end{equation}
The two logarithmic constants satisfy
\begin{equation}\label{link}
 \frac4q e^{S_p/q}\le\alpha_n^\sharp
       \le\frac{e\omega_n^\sharp}{q}e^{S_p/q}
       \le\frac{4e(C_n^\sharp)^2}{q}e^{S_p/q}.
\end{equation}

If $\omega_n^\sharp>2\mathcal P_n^\sharp$, the heat kernel inequality has a nonconstant, strictly positive smooth extremizer. If an extremizing sequence of mass one has energy tending to zero, then $\omega_n^\sharp=2\mathcal P_n^\sharp$, and its centered, unit energy directions converge, after passage to a subsequence and choice of sign, to Poincar\'e extremizers in the form norm. Equality of these two constants does not exclude a nonconstant extremizer.
\end{theorem}

The symmetric generator has compact resolvent by the results of Inglis \cite[Corollary~4.13]{Ing12} and Bruno and Calzi \cite[Theorem~5.1]{BC18}. It is not the non-symmetric dilation Ornstein--Uhlenbeck generator: both operators are discussed in Lust-Piquard \cite{LP10}; see also \cite{BHT08,GS25}. Thus an eigenvalue expansion for the latter would not give \eqref{pasym}. We first separate the low spectral subspace of the symmetric operator using the matrix representation from the endpoint gradient problem. Moment identities then give a polynomial approximation with a controlled residual. The spectral separation, not just its Rayleigh quotient, is what turns the calculation into an expansion of the actual first eigenvalue.

In the entropy problem the new compactness assertion depends on the strict gap between the sharp constant and a defective coefficient from \cite{ACG24}, together with estimates uniform in $a$ in \eqref{qamp}. The strict inequality in \eqref{wbd} and the restricted result \eqref{hopf} show that simply imposing rotational symmetries of the kernel on trial functions misses the full sharp constant.

\subsection{Exact representations, scope, and outline}\label{meth}

In addition to the intrinsic representations in the main theorems, we give several evaluation formulas with prescribed inputs. The gradient problem reduces to a four variable variational problem and to finite means or a Gibbs integral over affine coefficients (Section~\ref{cmesh}). For Haar measure, one obtains a compact spherical moment formula and a finite list with elementary simplex integrals (Sections~\ref{sphr} and \ref{amesh}). The heat kernel problem has a finite entropy moment formula uniform at constants (Section~\ref{wmesh}); the auxiliary Poincar\'e problem has a matrix Rayleigh--Ritz and trace formula using only polynomial moments (Section~\ref{spec}). We prove global error estimates for the finite lists, not merely convergence on a fixed finite mesh. The compact sphere and matrix formulas are exact limits, but their moment-versus-maximum estimates do not give an explicit global bound on the outer degree truncation. The formulas require no unknown extremizer and make no assertion of a closed elementary form or an efficient numerical algorithm. When a heat kernel integral occurs, the error estimate is relative to its exact value; in particular a certified quadrature of the improper defect integral in \eqref{eta} requires additional tail estimates.

Several questions remain distinct. The leading coefficient of $C_n^\sharp-1$ is not identified by the local Gaussian model; a global concentration argument would be needed to rule out contributions in regions of small heat kernel probability. The exact positive profile and uniqueness of the Haar extremizer are open, even though its limiting decay and some exclusions of radial or product profiles are proved. The heat kernel problem may have a maximum at $a=\infty$, at a finite $a$, or both, and \eqref{wlim} does not decide equality with $2\mathcal P_n^\sharp$. The perimeter duality and entropy compactification suggest approaches to other Carnot groups. The specific flux at infinity, the four variable reduction, the magnetic scalar-frequency argument and the strict dimension comparison, however, exploit the isotropic Heisenberg structure. Extending them requires additional estimates; none follows just from a dimension-independent bound such as \cite{BGS26}.

Section~\ref{flux} develops the kernel and flux estimates; Section~\ref{geom} proves the perimeter and equality results. Section~\ref{haar} treats the Haar inequality, and Section~\ref{heat} the heat kernel inequality and spectral gap. Section~\ref{appx} supplies the common approximation method and the three localization estimates on which the global error bounds depend. We place explicit kernel comparisons and lengthy finite moment calculations in the appendices.

\section{Heat kernel and flux estimates}\label{flux}

The conditional transform of the kernel provides both its exact polynomial moments and the saddle point needed for the high dimensional bound. We exhibit two complementary flux constructions. The first uses the complement of the radial and phase directions to obtain a bound close to one as the rank grows. The second corrects a unit reflection along minimizing geodesics outside a large ball; the limiting norm one of this flux at infinity is the mechanism behind compactness in the endpoint problem.

\subsection{Conditional density and kernel bounds}

Put $\zeta:=r^2/4$. Factoring the first Gaussian marginal out of \eqref{kform} gives $p(w,z)=(4\pi)^{-n}e^{-\zeta} k_\zeta(z)$.
In particular, the horizontal marginal is $N(0,2I_{2n})$, and the Fourier transform of the conditional central density, in the probability convention, is
\begin{equation}\label{kcond}
 \widehat k_\zeta(\lambda)=\left(\frac{\lambda}{\sinh\lambda}\right)^n
                  e^{-\zeta(\lambda\coth\lambda-1)}.
\end{equation}
The kernel is positive and real analytic. Local analyticity also follows directly from \eqref{kform} by allowing the coordinates to vary in a sufficiently small complex neighborhood.

\begin{lemma}\label{klc}
For every $\zeta\ge0$, the density $k_\zeta$ is even and log-concave, and
\begin{equation}\label{zder}
 |\partial_z p(w,z)|\le\pi p(w,z),\qquad
 K_\zeta(\theta):=\log\int_{\mathbb R}e^{\theta z}k_\zeta(z)\,dz
 =n\log\frac{\theta}{\sin\theta}+\zeta(1-\theta\cot\theta),\quad |\theta|<\pi .
\end{equation}
In particular, the conditional central mean is zero, and its variance is $(n+2\zeta)/3$. The unconditional central moment generating function is $(\cos\theta)^{-n}$ for $|\theta|<\pi/2$.
\end{lemma}

\begin{proof}
Set $a_j:=j\pi$. Euler's product and its logarithmic derivative give
\begin{equation*}
 \frac{\lambda}{\sinh\lambda}=\prod_{j\ge1}(1+\lambda^2/a_j^2)^{-1},
 \qquad \lambda\coth\lambda-1=2\sum_{j\ge1}\frac{\lambda^2}{a_j^2+\lambda^2}.
\end{equation*}
For each $j$, let $T_j^+,T_j^-$ be independent random variables, each distributed as a gamma variable of rate $a_j$ and shape $n+N$, where $N$ is an independent Poisson variable of mean $\zeta$. The characteristic function of $T_j^+$ is
\begin{equation*}
 (1-i\lambda/a_j)^{-n}\exp\{\zeta[(1-i\lambda/a_j)^{-1}-1]\}.
\end{equation*}
Consequently $k_\zeta$ is the density of $\sum_{j\ge1}(T_j^+-T_j^-)$, with convergence in $L^2$ since the summands have variance $2(n+2\zeta)/a_j^2$.

For $n=1$, the density of $T_j^+$ on the positive half-line is $a_j e^{-a_j t-\zeta}F(\zeta a_j t)$, where $F(v):=\sum_{l\ge0}v^l/(l!)^2$. For $v>0$, $F'(v)/F(v)$ is the average of $1/(l+1)$ with weights proportional to $v^l/(l!)^2$. Its derivative with respect to $\log v$ is the covariance of $l$ and $1/(l+1)$, which is nonpositive. Thus $F$ is log-concave. For $n>1$, convolution with a gamma variable of shape $n-1$ gives the desired density. Log-concavity is preserved under convolution and weak convergence by Pr\'ekopa's theorem \cite{Pre73}. This proves the assertion for $k_\zeta$. The first gamma difference contains an independent rate $\pi$ Laplace variable with density $\ell(z):=(\pi/2)e^{-\pi|z|}$. Thus $k_\zeta=\ell*\nu_\zeta$ for a probability measure $\nu_\zeta$ with variance at most $(n+2\zeta)/3$. The derivative bound follows from $|\ell'|\le\pi\ell$. The product of the moment generating functions gives \eqref{zder}; convergence at slightly larger $|\theta|$ justifies passage to the infinite sum. The assertion about the unconditional central variable follows by integrating $e^{K_\zeta(\theta)}$ with respect to the gamma law of $\zeta$ of shape $n$ and rate $1$.
\end{proof}

We will use the logarithmic moment generating function also to choose a saddle point. For $-\pi<\theta<\pi$ put
\begin{equation}\label{tlfn}
 A(\theta):=1/\theta-\cot\theta,\qquad
 B(\theta):=\theta\csc^2\theta-\cot\theta
\end{equation}
(with the continuous values at zero). The first derivative of $K_\zeta$ is $nA+\zeta B$ and the second is strictly positive. Thus $z=nA(\theta)+\zeta B(\theta)$ has a unique signed solution $\theta\in(-\pi,\pi)$, since the first derivative diverges at both endpoints.

Here are explicit bounds on compact sets, to be used in our approximation formulas. Suppose $r\le W$ and $|z|\le Z$. Write
\begin{align}
 p_+&:=\frac1{\pi(4\pi)^n}\int_0^\infty(\lambda/\sinh\lambda)^n\,d\lambda,\notag\\
 p_-(W,Z)&:=(4\pi)^{-n}e^{-W^2/4}\frac\pi2
                 e^{-\pi(Z+\sqrt{(n+W^2/2)/3})},\notag\\
 L_p(W)&:=\frac{1+W/2}{\pi(4\pi)^n}
          \int_0^\infty(\lambda/\sinh\lambda)^n(1+\lambda)\,d\lambda,\label{kbnd}\\
 H_p(W)&:=\frac{(2n+1)(1+W)^2}{\pi(4\pi)^n}
          \int_0^\infty(\lambda/\sinh\lambda)^n(1+\lambda)^2\,d\lambda.\notag
\end{align}
Then $p_-\le p\le p_+$, $|\nabla_{\mathbb R^{2n+1}}p|\le L_p$, and the Euclidean Hessian has operator norm at most $H_p$ on the indicated set. Indeed, the lower bound follows by applying Jensen's inequality to the Laplace convolution in the proof of Lemma~\ref{klc}, using its second moment bound. The other estimates follow by differentiation in \eqref{kform} and $\lambda\coth\lambda\le1+|\lambda|$. These estimates require neither the locations of the extrema of $p$ nor a solution of an auxiliary differential equation.

For an estimate along geodesics, we need a global bound with the sharp exponential term. The comparison up to dimension-dependent multiplicative constants is classical (see \cite{Li07,Li10,Eld09,BC18}). We only need that comparison for qualitative compactness and decay. For the finite error formulas, however, the constants must be prescribed. We state their explicit versions here and prove the numerical comparisons in Appendix~\ref{kerap}.

\begin{lemma}\label{kenv}
Set
\begin{align*}
 \ell_n&:=(4\pi)^{-n}\frac{3(\pi/2)^n}{16e\sqrt{32\pi}}\,(64\pi n)^{1-n}n^{-1/2},\\
 u_n&:=(4\pi)^{-n}8(\pi^2/2)^n e^{2n}2^{n-1}\sqrt{200},\qquad
 M_n(s,r):=\frac{e^{-s^2/4}(1+s^2)^{n-1}}{(1+rs)^{n-1/2}} .
\end{align*}
Then $\ell_n M_n(d(g),r)\le p(g)\le u_n M_n(d(g),r)$. For $n=1$, one may take the sharper bounds
\begin{equation}\label{kone}
 \frac{1}{8\pi e}\frac{e^{-s^2/4}}{\sqrt{1+rs}}
 \le p(g)\le \frac{\sqrt6}{2}e^{7/6}\frac{e^{-s^2/4}}{\sqrt{1+rs}},\qquad s:=d(g).
\end{equation}
\end{lemma}

\subsection{A divergence-free matrix correction}

For a unit vector $e$, let $u:=w/r$ and $v:=Ju$ when $r>0$. By radial symmetry,
\begin{equation}\label{score}
 \nabla_H p=p_r u+\tfrac r2p_z v,\qquad
 \widehat X_e p=p_r\langle e,u\rangle-\tfrac r2p_z\langle e,v\rangle .
\end{equation}
The reflection $R_e:=e-2\langle e,v\rangle v$ has unit length and $R_e\cdot\nabla_Hp=\widehat X_ep$. Its divergence is $2\langle e,u\rangle/r$. For $n\ge2$ there is a horizontal complement of this two-dimensional plane. We can cancel the divergence of the reflection in that complement, without changing its scalar product with $\nabla_Hp$. Set
\begin{equation}\label{mat}
 \mathsf M(w):=uu^{\mathsf T}-vv^{\mathsf T}
           +\frac{n}{n-1}(I-uu^{\mathsf T}-vv^{\mathsf T}),\qquad r>0 .
\end{equation}
For $T_e:=(I-uu^{\mathsf T}-vv^{\mathsf T})e$ we have $T_e\cdot\nabla_Hp=0$. The Euclidean divergence of $T_e$ is $-(2n-2)\langle e,u\rangle/r$, whereas that of $R_e$ is $2\langle e,u\rangle/r$. Consequently, the field $\mathsf M e=R_e+T_e/(n-1)$ has divergence zero, and \eqref{score} gives $\operatorname{div}_H(p\mathsf M e)=\widehat X_ep$. This holds through the center axis in the distributional sense: integration by parts on $r>\epsilon$ has a boundary term bounded on compact sets by $O(\epsilon^{2n-1})$. It follows that
\begin{equation}\label{mrep}
 \nabla_H P_1 f(o)=\int\mathsf M(w)\nabla_H f(w,z)\,d\mu(w,z)
 \qquad(n\ge2).
\end{equation}
Indeed $P_1f(g)=\int f(gh)p(h)dh$, so differentiating $g=\exp(se)$ at $s=0$ gives $\int\widehat X_e f\,d\mu$; integrate by parts with the divergence identity. Left translation of the input function and homogeneous dilation give the corresponding identity at every base point and positive time. Since the eigenvalues of $\mathsf M$ on $u,v$ and their orthogonal complement are $1,-1,n/(n-1)$, respectively, we get $C_n^\sharp\le n/(n-1)$. Strictness will follow from attainment below.

The reference bounds, used below for the quantitative estimates, are
\begin{equation}\label{cbar}
 c_n:=\begin{cases}\sqrt{38/17},&n=1,\\\sqrt{(3n+5)/(3n+1)},&n\ge2,\end{cases}
 \qquad
 \overline C_n:=\begin{cases}3\cdot10^7,&n=1,\\ n/(n-1),&n\ge2.\end{cases}
\end{equation}

For the lower bound in \eqref{cbd} see \cite[Proposition~4.1]{Eld10}. For later use with the refined gradient bound, retain the trial $f=x+byz$, $x:=x_1$, $y:=y_1$. The conditional variance from Lemma~\ref{klc} gives $N_e(f)=1+b$ and $\mathcal E_\mu(f)=1-2b+(3n+2)b^2$ for $e=e_{x_1}$. By Cauchy--Schwarz, the directional quotient is at least $(1+b)/\sqrt{1-2b+(3n+2)b^2}$. With $b=2/(3n+3)$ this is the lower bound in \eqref{cbd}. Polynomial tests are admissible by cutoff, using the exponential moments of the heat kernel measure. Together with the upper bound this yields the stated sharp order.

There is a simple improvement of the three dimensional lower bound. Write $f=xA(y)+zB(y)$. The conditional moment calculation yields
\begin{align*}
 N_e(f)&=\mathbb E_\gamma(A+yB/2),\\
 \mathcal E_\mu(f)&=\mathbb E_\gamma\left[(A-yB/2)^2+2(A'+B/2)^2+
                                (2/3+y^2/6)(B')^2\right],
 \quad \gamma:=N(0,2).
\end{align*}
For $A=57-y^2$ and $B=27y-y^3$, the two values are $76$ and $2584$, giving $C_1^\sharp\ge\sqrt{38/17}$. This is the lower bound in \eqref{c3bd}.

\subsection{Exterior flux and a global divergence inverse}

To control the singularity at $r=0$, put
\begin{align*}
 \chi(r)&:=\frac{\pi^2r^4}{4+\pi^2r^4},\qquad V_0:=(1-\chi)e+\chi R_e,\qquad
 \rho:=\widehat X_e p-\operatorname{div}_H(pV_0).
\end{align*}
The two fields being interpolated have the same radial component, so no derivative of $\chi$ occurs in the residual. By Lemma~\ref{klc},
\begin{equation}\label{resid}
 \rho=-(1-\chi)r\langle e,v\rangle p_z-\frac{2\chi}{r}\langle e,u\rangle p,
 \qquad |V_0|\le1,\qquad
 \frac{|\rho|}{p}\le\frac{2\pi r}{\sqrt{4+\pi^2r^4}}\le\sqrt\pi.
\end{equation}

We describe a right inverse for the horizontal divergence on the exterior of a ball. Recall the minimizing geodesic parametrization (see \cite{Eld09}). A horizontal unit speed geodesic from the origin, parametrized by a unit vector $\omega\in S^{2n-1}$ and curvature $\kappa\in\mathbb R$, is
\begin{equation*}
 \gamma_\omega^\kappa(s):=\left(\frac{\sin(\kappa s)}{\kappa}\omega
  +\frac{1-\cos(\kappa s)}{\kappa}J\omega,
  \frac{\kappa s-\sin(\kappa s)}{2\kappa^2}\right),\quad
 0<s<S_\kappa:=2\pi/|\kappa|.
\end{equation*}
For $\kappa=0$ take the continuous extension and $S_0=\infty$. The polar coordinates cover the group except the center axis. The volume Jacobian, with respect to $ds\,d\kappa\,d\omega$, is
\begin{equation*}
 \mathcal J(s,\kappa):=\frac{s^{2n+2}}4
       \left(\frac{\sin\tau}{\tau}\right)^{2n-1}
       \frac{\sin\tau-\tau\cos\tau}{\tau^3},\qquad \tau:=|\kappa|s/2 .
\end{equation*}
Indeed, in dimension three compute the determinant of $(r,z)$ in $(s,\kappa)$ and multiply by $r$, then multiply by $r^{2n-2}$ in higher dimensions. The angular rotation inside the horizontal space preserves its sphere measure. Both functions of $\tau$ in this expression decrease on $[0,\pi]$, the second by its representation $\int_0^1x^2(\sin(\tau x)/(\tau x))\,dx$.

Use the comparison ratio $K_n:=u_n/\ell_n$ from Lemma~\ref{kenv}, with $K_1:=4\pi\sqrt6\,e^{13/6}<300$ for $n=1$. Define the explicit function
\begin{equation}\label{haz}
 \mathcal H_R:=K_n\frac2R\sum_{j=0}^{4n}\binom{4n}{j}j!\left(\frac2{R^2}\right)^j .
\end{equation}
For $t\ge s\ge R$ along a minimizing geodesic, the kernel and Jacobian comparisons yield
\begin{align*}
 \frac{p(\gamma(t))\mathcal J(t,\kappa)}
      {p(\gamma(s))\mathcal J(s,\kappa)}
 &\le K_n e^{-(t^2-s^2)/4}(t/s)^{2n+2}
    \left(\frac{1+t^2}{1+s^2}\right)^{n-1}
    \left(\frac{u_t}{u_s}\right)^{2n-1}
    \left(\frac{1+s^2u_s}{1+t^2u_t}\right)^{n-1/2}\\
 &\le K_n e^{-(t^2-s^2)/4}(t/s)^{4n},
\end{align*}
where $u_t:=\sin(|\kappa|t/2)/(|\kappa|t/2)$. In the last step use $u_t\le u_s$ and $(1+s^2u_s)/(1+t^2u_t)\le u_s/u_t$. Integrating the last bound in $t$ and using $t=s+h$, $h\ge0$, proves
\begin{equation*}
 \frac{\int_s^{S_\kappa}p(\gamma(t))\mathcal J(t,\kappa)\,dt}
      {p(\gamma(s))\mathcal J(s,\kappa)}\le\mathcal H_R.
\end{equation*}
We may also use the smaller bound $K_n\int_0^\infty(1+h/R)^{4n}e^{-Rh/2-h^2/4}\,dh$.

If $b$ is a source satisfying $|b|\le c p$, define the flux $T_{\rm ray}b$ by
\begin{equation}\label{ray}
 (T_{\rm ray}b)(\gamma(s)):=-\frac{\int_s^{S_\kappa}b(\gamma(t))\mathcal J(t,\kappa)\,dt}
                                 {\mathcal J(s,\kappa)}\dot\gamma_H(s),
 \qquad s>R .
\end{equation}
Here $\dot\gamma_H$ consists of the horizontal coefficients of the unit tangent. Integration by parts in $s$ shows that $\operatorname{div}_H T_{\rm ray}b=b$ in $\{d>R\}$. There is no additional source on the center axis: the flux multiplied by the Jacobian tends to zero at $S_\kappa$, and at the infinite endpoint it does so by integrability. Moreover, $|T_{\rm ray}b|\le c\mathcal H_R p$. Thus
\begin{equation}\label{ext}
 F_{\rm ext}:=pV_0+T_{\rm ray}\rho,\qquad
 \operatorname{div}_H F_{\rm ext}=\widehat X_ep,\qquad |F_{\rm ext}|\le A_Rp,\quad
 A_R:=1+\sqrt\pi\mathcal H_R
\end{equation}
on $\{d>R\}$. In particular, $A_R\downarrow1$ as $R\to\infty$. We obtain, for functions supported in the exterior,
\begin{equation}\label{extin}
 |N_e(f)|\le A_R\mathcal V(f),\qquad
 \int|f|\,d\mu\le\mathcal H_R\mathcal V(f).
\end{equation}
The second estimate follows by integrating the derivative of $f\circ\gamma$ starting at $s=R$ and using the bound for the integrated kernel. These inequalities also hold for bounded weighted $BV$ functions vanishing in a neighborhood of $B_R$. The usual approximation by cutoff and convolution extends them to functions vanishing on $B_R$ (or first use $R'<R$ and let $R'\uparrow R$).

For later use, we construct an explicit global inverse for any source of zero integral with $\|b/p\|_\infty<\infty$. Suppose first that $b$ is supported in $B_L$. For $k\in B_{2L}$ choose a measurable horizontal minimizing geodesic $\gamma_k$ from $o$ to $k$. The field
\begin{equation*}
 T_L b(g):=\frac1{|B_L|}\int_{B_{2L}}\int_0^{d(k)}
 b(a)1_{B_L}(ak)\dot\gamma_{k,H}(t)\,dt\,dk,\qquad a:=g\gamma_k(t)^{-1},
\end{equation*}
has divergence $b$, support in $B_{3L}$, and $\|T_Lb\|_\infty\le2^{Q+1}L\|b\|_\infty$. Indeed, subtract the average of a test function over $B_L$ from the test function in the pairing with $b$. The difference between its values at $a$ and $ak$ is an integral along $a\gamma_k$. Changing variables from $a$ to $g$ yields the formula with the required sign. The norm bound follows from the path length and $|B_{2L}|/|B_L|=2^Q$.

Now take a Lipschitz cutoff $\psi$ equal to one on $B_1$, zero outside $B_2$, with $|\nabla_H\psi|\le1$. Set $F:=(1-\psi)T_{\rm ray}b$, $b_1:=\psi b+\nabla_H\psi\cdot T_{\rm ray}b$. Then $b_1$ has support in $B_2$ and zero integral, since $b_1=b-\operatorname{div}_HF$ and $F$ is integrable. The field $Tb:=F+T_2b_1$ satisfies
\begin{equation}\label{gdiv}
 \operatorname{div}_H Tb=b,\qquad
 \|Tb/p\|_\infty\le D_n\|b/p\|_\infty,\quad
 D_n:=\mathcal H_1+2^{Q+2}(1+\mathcal H_1)\frac{p_+}{p_-(6,9)}.
\end{equation}
The constants on $B_6$ use $r\le6$ and $|z|\le d^2/4\le9$. The latter inequality follows by integrating $|z'|\le |w|/2$ along a unit speed horizontal path from the origin. If $b$ has compact support, so does $Tb$. By applying \eqref{gdiv} to $b=p(\operatorname{sgn}(f-\mu f)-\mu(\operatorname{sgn}(f-\mu f)))$, we conclude that
\begin{equation}\label{cheeg}
 \int |f-\mu f|\,d\mu\le H_n\mathcal V(f),\qquad H_n:=2D_n .
\end{equation}
The corresponding estimate for a median follows because a median minimizes the $L^1(\mu)$ distance to constants. Qualitative weighted $L^1$ Poincar\'e estimates are known (see \cite[Corollary~3.11]{Eld10}, and \cite{HZ10} in rank one); the construction above is used to make the reference bound explicit. The argument initially applies to smooth functions and extends by strict approximation in weighted variation. The field construction is independent of the unknown sharp endpoint constant.

We next give the explicit finite upper bound for $n=1$. This is useful as an initial bound for the constructive formulas, although it is not close to the expected sharp constant. With $\rho$ from \eqref{resid}, let $\mathcal R(w,z):=(-w,z)$ be the half-turn. The source $\rho$ satisfies $\rho\circ\mathcal R=-\rho$. Apply the construction preceding \eqref{gdiv} with a cutoff equal to one on $B_{3/4}$ and zero outside $B_1$, $|\nabla_H\psi|\le4$. The exterior field $F_1:=(1-\psi)T_{\rm ray}\rho$ has divergence $\rho-b_1$, where $b_1=\psi\rho+\nabla_H\psi\cdot T_{\rm ray}\rho$ is supported in $B_1$ and is odd under $\mathcal R$. We have
\begin{equation*}
 |F_1|/p\le\sqrt\pi\,\widetilde H,\qquad |b_1|/p\le\sqrt\pi(1+4\widetilde H),
 \qquad \widetilde H:=300(4/3)^4e^{9/64}\int_{3/4}^\infty t^4e^{-t^2/4}\,dt<24000 .
\end{equation*}
This bound follows from \eqref{kone} and the estimate following \eqref{haz}; in the last integral one may extend the lower endpoint to zero and use $\int_0^\infty t^4e^{-t^2/4}dt=12\sqrt{\pi}$. Instead of the general compact inverse, join $g=(w,z)$ to $\mathcal Rg$ by four horizontal segments. First shrink $w$ to $w/3$, rotate by $9\pi/8$, expand back to radius $r$, and rotate by $-\pi/8$. The net central displacement is zero. Along the path write
\begin{align*}
 \Phi_t(w,z)&:=(s(t)e^{\theta(t)J}w,z+r^2a(t)),\qquad a'(t)=s(t)^2\theta'(t)/2,\\
 &\hspace{1em}1/3\le s(t)\le1,\qquad 0\le a(t)\le\pi/16 .
\end{align*}
Its Jacobian is $s(t)^2$, and the horizontal speed is $r\sqrt{(s')^2+s^2(\theta')^2}$. By oddness of $b_1$,
\begin{equation*}
 \int b_1\varphi\,dg=\frac12\int b_1(g)(\varphi(g)-\varphi(\mathcal Rg))\,dg
 =-\frac12\int b_1(g)\int\nabla_H\varphi(\Phi_tg)\cdot\dot\Phi_{t,H}(g)\,dt\,dg .
\end{equation*}
Change variables by $\Phi_t$ to define a field $T_{\rm pair} b_1$ with divergence $b_1$ and bound its norm. From \eqref{kcond}, $k_\zeta=k_0*\nu$ with $\nu$ symmetric of variance $2\zeta/3$. Therefore $p(w,z)\ge p(0,0)e^{-r^2/4-\pi|z|-\pi r/\sqrt6}$ by \eqref{zder} and Jensen. On the four paths from $B_1$ one has $r\le1$ and $|z|\le1/4+\pi/16$. It follows that
\begin{equation*}
 \frac{p(g)}{p(\Phi_tg)}\le e^{1/4+\pi/4+\pi^2/16+\pi/\sqrt6}<19,\qquad
 \int\frac{\sqrt{(s')^2+s^2(\theta')^2}}{s^2}\,dt=4+7\pi/2<15 .
\end{equation*}
Hence $\|T_{\rm pair}b_1/p\|_\infty\le(285/2)\|b_1/p\|_\infty$. The field $pV_0+F_1+T_{\rm pair}b_1$ solves the divergence equation for $\widehat X_ep$, and its norm relative to $p$ is less than
\begin{equation*}
 1+\sqrt\pi\left[24000+\frac{285}{2}(1+4\cdot24000)\right]<3\cdot10^7 .
\end{equation*}
This completes the proof of the two bounds for $n=1$ in \eqref{c3bd}; we use the common upper reference bound $\overline C_n$ from \eqref{cbar} below.

\subsection{A refined estimate in high dimensions}\label{refin}

The matrix in \eqref{mat} uses the same reflection for every value of the two kernel coordinates. Allowing the matrix to depend on both coordinates, we now improve the upper asymptotic coefficient from $1$ to $7/8$. The construction requires uniform estimates of one complex translate of the heat kernel.

\begin{proof}[Proof of \eqref{casym}]
To obtain the lower bound, use $f=x+(a/n)yz$ with $a=2/3$, the polynomial considered in the previous subsection. Write $Z:=z/\sqrt n$, $S:=\zeta/n$, and $|\nabla_Hf|^2=1+\Delta$. Then
\begin{equation*}
 n\Delta=-a y^2+a^2(Z^2+y^2S+xyz/n),\qquad
 \mathbb E_\mu\Delta=\frac8{9n^2}.
\end{equation*}
The conditional moment identities following \eqref{kcond} give
$\mathbb E(z^4\mid w)=3((n+2\zeta)/3)^2+(2n+8\zeta)/15$. Hence $\mathbb E_\mu Z^4=3+O(n^{-1})$, $\mathbb E_\mu(y^2Z^2)=2+O(n^{-1})$, $\mathbb E_\mu(y^4S^j)=12+O(n^{-1})$ for $j=1,2$, and $\mathbb E_\mu(y^2SZ^2)=2+O(n^{-1})$. The terms linear in $xyz$ vanish by the evenness of the conditional central density, and $\mathbb E_\mu(xyz/n)^2=O(n^{-1})$. Thus
\begin{equation*}
 \mathbb E_\mu(n\Delta)^2
 =3a^4-4a^3(1-a)+12a^2(1-a)^2+O(n^{-1})
 =64/81+O(n^{-1}).
\end{equation*}
Also $\mathbb E_\mu|\Delta|^3=O(n^{-3})$, by the sixth moment of $z$ from \eqref{zder} and the Gaussian and gamma moments. For all $h\ge-1$, the error in the second order Taylor expansion of $\sqrt{1+h}$ is bounded by $C|h|^3$ (near zero use Taylor's theorem, and away from zero use the growth of the three terms). Consequently $\mathbb E_\mu|\nabla_Hf|=1+28/(81n^2)+O(n^{-3})$. Dividing $N_e(f)=1+2/(3n)$ by this quantity proves the lower estimate.

\medskip
\noindent\textit{Uniform complex translation of the kernel.}
For $n\ge3$ the Fourier integral \eqref{kform} converges absolutely at $z+2i$. Write
\begin{equation*}
 k:=p(\zeta,z+2i)/p(\zeta,z)=a-ib .
\end{equation*}
Here and below $p(\zeta,z)$ denotes the radial expression for $p(w,z)$. The Fourier identity
\begin{equation*}
 (\partial_\zeta+i\partial_z)(pk)=(\partial_\zeta-i\partial_z)p
\end{equation*}
follows from $(\lambda\coth\lambda-\lambda)/(\lambda\coth\lambda+\lambda)=e^{-2\lambda}$. It implies that $V_e:=a e+bJe$ solves $\operatorname{div}_H(pV_e)=\widehat X_ep$.

Use the signed parameter $\theta$ defined by $z=nA(\theta)+\zeta B(\theta)$, with $A,B$ from \eqref{tlfn}. Define $H:=nA'(\theta)+\zeta B'(\theta)$. The partial fractions used there give
\begin{equation}\label{Hbd}
 H\ge(n+2\zeta)/3,\qquad
 |\theta_\zeta|+|\theta_z|\lesssim(n+\zeta)^{-1}.
\end{equation}
Indeed, $\theta_\zeta=-B/H$ and $\theta_z=1/H$; near $|\theta|=\pi$, $B=O((\pi-|\theta|)^{-2})$ and $H\gtrsim n(\pi-|\theta|)^{-2}+\zeta(\pi-|\theta|)^{-3}$. We claim that uniformly in the full range of $\zeta,z$,
\begin{equation}\label{shift}
 k=e^{-2i\theta}(1+O(n^{-1})),\qquad
 |k|=1+2/H+O(n^{-2}).
\end{equation}
In addition, on $|\theta|\le3\pi/4$,
\begin{equation}\label{scor2}
 p_\zeta/p=-\theta\cot\theta+O((n+\zeta)^{-1}),\qquad
 p_z/p=-\theta+O((n+\zeta)^{-1}).
\end{equation}

The proof of the uniform contour estimates is given in Appendix~\ref{shpap}. The essential point is the use of the saddle of the full conditional transform, including its $n$-dependent amplitude. Near the poles the natural scale is $\pi-|\theta|$, not one; this is needed to control the operator norm throughout the horizontal and central variables.

\medskip
\noindent\textit{A formula for the orthogonal component of a flux.}
Let $D=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ be any sufficiently regular matrix depending on $\zeta,z$, specifying the action on the plane spanned by $u=w/r$ and $v=Ju$. For a unit vector $e$ with plane coordinates $e_u,e_v$, set
\begin{equation*}
 V_e:=(ae_u+be_v)u+(ce_u+de_v)v
       +(I-uu^{\mathsf T}-vv^{\mathsf T})(C_0 e+C_1 Je).
\end{equation*}
Write $A_p:=p_\zeta/p$ and $B_p:=p_z/p$. Direct differentiation shows that $\operatorname{div}_H(pV_e)=\widehat X_e p$ if we take
\begin{align}
 C_0&:=\frac{(2n-1)a-d+2\zeta[(a-1)A_p+a_\zeta+cB_p+c_z]}{2n-2},\notag\\
 C_1&:=-\frac{(2n-1)b+c+2\zeta[bA_p+b_\zeta+(d+1)B_p+d_z]}{2n-2}.\label{ortho}
\end{align}
For instance, the divergence of the plane part, before the center derivative is added, is the sum of its radial derivative, $(2n-1)(ae_u+be_v)/r$, and $(-de_u+ce_v)/r$. The divergence of the perpendicular part is $-(2n-2)(C_0e_u-C_1e_v)/r$. The derivatives of $p$, and the center derivatives, yield the remaining terms of \eqref{ortho}. In particular the norm is bounded by $\max(\|D\|_{\mathrm{op}},|C_0+iC_1|)$. The reflection plane matrix $\operatorname{diag}(1,-1)$ gives $C_0+iC_1=n/(n-1)$; the complex translation field constructed above gives a rotation and scaling with complex coefficient $\overline k$, and $C_0+iC_1=\overline k$. When two plane matrices are combined with weights, \eqref{ortho} gives the same weighted combination of their perpendicular coefficients, plus terms from the first derivatives of the weights.

\medskip
\noindent\textit{Choice of the plane matrix.}
Put $s:=\zeta/n$, $d_0:=-1/2$ and $c_*:=7/8$. Choose $0<\varepsilon<\varepsilon_0$, with $\varepsilon_0$ sufficiently small. In the region $0\le s\le5/4$ and $|\theta|\le2\delta$, where $\delta=c_0\varepsilon$ for a small absolute $c_0>0$, choose
\begin{equation*}
 D=R_{\gamma(s)\theta}\operatorname{diag}(1+\alpha(s)/n,d_0),
 \qquad \gamma(s):=\tfrac18+\eta+\tfrac14(s-1)_+ .
\end{equation*}
Here $R_\varphi$ denotes ordinary planar rotation, $\eta$ and $\iota$ are sufficiently small fixed positive multiples of $\varepsilon$, and $\alpha$ is a smooth nondecreasing function equal to zero on $s\le1$ and to $c_*$ on $s\ge1+\iota$, with $|\alpha'|\lesssim\varepsilon^{-1}$. Smooth $\gamma$ near $s=1$ with a uniform derivative bound and with a uniform difference from its displayed expression at most a sufficiently small multiple of $\eta$.

Let $a^0,b^0,c^0,d^0$ denote the entries of the same matrix with $\alpha=0$, and set $A_0:=-\theta\cot\theta$, $B_0:=-\theta$. The leading perpendicular coefficients are
\begin{equation*}
 L_0:=a^0+s[A_0(a^0-1)+B_0c^0],\qquad
 L_1:=-b^0-s[A_0b^0+B_0(d^0+1)].
\end{equation*}
Substitution in \eqref{ortho}, using \eqref{scor2} and the derivatives of $\theta$ in \eqref{Hbd}, gives
\begin{align*}
 C_0&=L_0+\frac{K(s)}n+O(|\theta|/n+\varepsilon^{-1}n^{-2}),\\
 C_1&=L_1+O(n^{-1}),\qquad
 K(s):=\tfrac34+(1-s)\alpha(s)+\frac{3s\gamma(s)}{1+2s}.
\end{align*}
For detail, $\theta_z=3/(n(1+2s))+O(\theta^2/n)$ and $\theta_\zeta=O(|\theta|/n)$ on the specified region. Thus $a_\zeta=O(\theta^2/n+\varepsilon^{-1}n^{-2})$ and $c_z=\gamma\theta_z+O(\theta^2/n+n^{-2})$. The score errors are multiplied in $C_0$ by $a-1=O(\theta^2+n^{-1})$ or $c=O(|\theta|)$. The geometric coefficient $\tfrac34$ comes from $(a^0-d^0)/2$ at $\theta=0$, while the $1/n$ perturbation of $a$ gives $(1-s)\alpha$. This explains the uniform dependence of the errors on $\varepsilon$. Since $L_0=1+O(\theta^2)$ and $L_1=O(\theta)$, only an $O(|\theta|/n)$ error is contributed to the norm by the error in $C_1$.

We check that the leading norm is at most one. The Taylor expansion is
\begin{align*}
 L_0^2+L_1^2&=1+H_2(s)\theta^2+O(\theta^4),\\
 H_2(s)&:=-(1-s)\gamma^2-2s\gamma+
                 ((1-s)d_0\gamma+s(d_0+1))^2 .
\end{align*}
For $0\le s\le1$ with the unsmoothed choice of $\gamma$, $H_2(s)$ is convex in $s$; its endpoint values are $-3\gamma^2/4$ and $1/4-2\gamma$. For $1\le s\le5/4$, substitution of $t=s-1$ and first $\eta=0$ gives $H_2=t(4t^3+52t^2+t-44)/256\le0$, and its derivative with respect to $\gamma$ is bounded above by a strictly negative constant on this compact interval for $\eta$ small. Hence $H_2\le-c\varepsilon$ uniformly, including the smoothing region. With $\delta=c_0\varepsilon$ this implies $L_0^2+L_1^2\le1$. Also $K(s)\le7/8+\eta$ for $s\le1$ before smoothing. On $s\ge1+\iota$ with $\eta=0$ and $\alpha=c_*$, one computes
$K(s)-7/8=-t(4t+7)/(4(2t+3))\le0$. On the transition interval $1\le s\le1+\iota$, changing $\alpha$ from $c_*$ costs at most $c_*\iota$, and changing $\gamma$ contributes $O(\eta)$. Thus $K\le7/8+O(\varepsilon)$. The plane norm is at most $1+c_*/n$, and the perpendicular norm is at most
$1+(7/8+O(\varepsilon))/n+O(\varepsilon^{-1}n^{-2})$.

On $6/5\le s\le16/5$, $|\theta|\le2\delta$, take $D=\operatorname{diag}(1+c_*/n,-1)$. Then $C_1=0$ and
\begin{equation*}
 C_0=1+\frac{1+c_*(1+sA_0)}n+O(n^{-2}).
\end{equation*}
The coefficient is strictly less than $7/8$ for $\delta$ small, since $A_0=-1+O(\theta^2)$ and $s\ge6/5$. For $s\ge3$, use the complex translation matrix, whose norm by \eqref{Hbd} and \eqref{shift} is at most $1+6/(7n)+O(n^{-2})$. Combine the three matrices smoothly on the fixed overlap intervals $[6/5,5/4]$ and $[3,16/5]$. In the first overlap their first row entries differ by $O(\theta^2)$ and $O(|\theta|)$, respectively, and in the second overlap by $O(\theta^2+n^{-1})$ and $O(|\theta|+n^{-1})$, respectively. The derivatives of the radial weights contribute $O(\delta/n+n^{-2})$ to \eqref{ortho}. Thus there is a single bounded inner field on $|\theta|\le2\delta$ whose plane and perpendicular norms are at most
\begin{equation*}
 1+(7/8+O(\varepsilon))/n+O(\varepsilon^{-1}n^{-2}).
\end{equation*}

On $|\theta|\ge\delta$, combine the reflection matrix with the complex translation using weights $7/8$ and $1/8$, respectively. The plane norm is at most $1+3/(4n)+O(n^{-2})$ by \eqref{Hbd} and \eqref{shift}. The perpendicular coefficient is $7n/(8(n-1))+\overline k/8$. When $\pi-|\theta|\le c_1\sqrt\varepsilon$, one has $n/H=O(\varepsilon)$ by the partial fraction estimate in the proof of Lemma~\ref{kenv}. The triangle inequality then gives norm at most $1+(7/8+O(\varepsilon))/n+O(n^{-2})$. On the remaining angles with $|\theta|\ge\delta$, the modulus of the leading perpendicular coefficient is strictly less than one, since
\begin{equation*}
 |7/8+e^{2i\theta}/8|^2=1-(7/16)\sin^2\theta .
\end{equation*}
The gap is at least $c\varepsilon^2$; the uniform $O(n^{-1})$ error can be absorbed when $n\ge C\varepsilon^{-2}$. Moreover, on the angular overlap $\delta\le|\theta|\le2\delta$ the outer perpendicular norm is at most $1-c\delta^2$ under the same condition with $C$ sufficiently large.

Finally combine the inner and outer matrices with weights $1-\lambda,\lambda$, where $\lambda$ is a function of $|\theta|$, zero up to $\delta$ and one past $2\delta$. For the normalized variable $t=(|\theta|-\delta)/\delta$ on the overlap, take $\lambda=t^3/(t^3+(1-t)^3)$. Then $|\partial_\theta\lambda|\lesssim\delta^{-1}\lambda^{2/3}$. By \eqref{Hbd} and \eqref{ortho}, the cost in the perpendicular norm from differentiating the weights is $O(\delta^{-1}\lambda^{2/3}/n)$. The plane norm is bounded by convexity, and the perpendicular norm is bounded by the same upper bound as for the inner matrix plus
\begin{equation*}
 \sup_{0\le\lambda\le1}(-c\delta^2\lambda+C\delta^{-1}\lambda^{2/3}/n)
 \lesssim \delta^{-7}n^{-3}.
\end{equation*}
Indeed, maximize the cubic in $\lambda^{1/3}$. The resulting field is bounded and satisfies the divergence equation through the center axis by the cylinder cutoff used in the proof of \eqref{mrep}. Its norm yields
\begin{equation*}
 C_n^\sharp\le 1+\frac{7/8+C\varepsilon}{n}
          +C'(\varepsilon^{-1}n^{-2}+\varepsilon^{-7}n^{-3}).
\end{equation*}
The constants are absolute for $0<\varepsilon<\varepsilon_0$, $n\ge C''\varepsilon^{-2}$. Taking $\varepsilon=n^{-1/4}$ proves the upper estimate in \eqref{casym}.
\end{proof}

For perspective on the remaining difference between the two coefficients, consider a smooth compactly supported function $\varphi$ on $\mathbb R^2$ and the tests $f=x+n^{-1/2}\varphi(y,z/\sqrt n)$. The conditional characteristic function \eqref{kcond} and the gamma law of $\zeta$ imply convergence of $(y,z/\sqrt n,\zeta/n)$ in distribution to $(y,Z,1)$ with $y\sim N(0,2)$ and $Z\sim N(0,1)$ independent. Fixed polynomial moments converge as well, by \eqref{zder}. Direct differentiation and the Taylor bound used above give
\begin{equation*}
 \lim_{n\to\infty}n\left(\frac{N_e(f)}{\mathcal V(f)}-1\right)
 =\int\left(y\varphi_Z-\tfrac12|\nabla\varphi|^2\right)d\gamma,
 \qquad \gamma:=N(0,2)\otimes N(0,1).
\end{equation*}
For example, the first two components of the horizontal gradient are
$1-y\varphi_Z/(2n)$ and $\varphi_y/\sqrt n+x\varphi_Z/(2n)$, and the square norm of the other components is $|w'|^2\varphi_Z^2/(4n^2)$. Gaussian integration by parts shows that the last integral is
\begin{equation}\label{locga}
 \frac23-\frac12\int\left|\nabla\varphi-\frac23(Z,y)\right|^2d\gamma .
\end{equation}
The supremum $2/3$ is approached by compactly supported approximations of $\varphi(y,Z)=2yZ/3$. Although this model explains the coefficient of the lower bound in \eqref{casym}, it does not control sequences of tests that concentrate their horizontal variation in regions of small heat kernel probability. In particular \eqref{locga} does not determine the global leading coefficient.

\section{Weighted perimeter and gradient extremizers}\label{geom}

The flux estimate at infinity separates nontrivial extremizers from sets with very small probability. In this section we use that separation to prove attainment, the strict matrix bound, and the equality conditions. The directional formulation will also allow a reduction to four spatial variables.

\subsection{Duality, compactness, and strict bounds}

Recall the directional load $N_e(f)$ and weighted variation $\mathcal V(f)$ of Section~\ref{notn}. Differentiating the convolution defining $P_1$ at the origin gives
\begin{equation*}
 e\cdot\nabla_H P_1f(o)=\int\widehat X_e f\,d\mu=N_e(f).
\end{equation*}
The action of $U(n)$ is transitive on horizontal unit directions and preserves the heat kernel, so the directional norm is independent of $e$ and equals $C_n^\sharp$. The source $b_e$ has zero integral and is integrable. More precisely, heat kernel scaling and entropy dissipation give
\begin{equation}\label{fish}
 \int p_t\log p_t\,dg=\int p\log p\,dg-q\log t,\qquad
 \int|\nabla_H\log p|^2\,d\mu=q.
\end{equation}
Integration by parts here is justified by the kernel and derivative bounds in \cite{Eld09,Li10,BC18}; it also follows by applying the entropy dissipation identity to $p_t$ for $t$ bounded away from zero. Since the norms of the left and right horizontal derivatives of the radial kernel agree, $\|b_e/p\|_{L^2(\mu)}\le\sqrt q$; in particular $\int|b_e|\,dg\le\sqrt q$.

We will use the horizontal $BV$ compactness and coarea theory of Garofalo and Nhieu \cite{GN96} and Franchi, Serapioni, and Serra Cassano \cite{FSSC01}. On every compact set the weight $p$ is smooth and bounded above and below by positive constants. Thus local compactness and lower semicontinuity carry over to weighted variation. Every bounded weighted $BV$ function can be approximated strictly in this space by first cutting it off at infinity, then convolving on the left with a nonnegative smooth group kernel. Indeed, the cutoff error is bounded by $O(R^{-1})\int|f|d\mu$, and horizontal derivatives commute with left convolution. Uniform continuity of $p$ on each compact set and lower semicontinuity prove convergence of the weighted variation. The load converges as well since $b_e$ is integrable and the approximants are uniformly bounded.

It follows from coarea and the layer cake formula that
\begin{equation}\label{cut}
 C_n^\sharp=\sup_{0<\mu(E)<1,\ P_\mu(E)<\infty}N_e(E)/P_\mu(E).
\end{equation}
The denominator is positive by horizontal connectedness. Indeed, for bounded $f$ the signed load is the integral of the loads of its superlevel sets, while $\mathcal V(f)$ is the integral of their perimeters. Constants have zero load. Conversely, every indicator of finite weighted perimeter can be approximated as just described. Applying the Hahn--Banach theorem to the functional on the subspace $\nabla_H C_c^\infty$ of $L^1(\mu;\mathbb R^{2n})$ gives a field $V$ with $\|V\|_\infty=C_n^\sharp$ representing that functional. The representing identity is exactly $\operatorname{div}_H(pV)=\widehat X_ep$ in distributions. Every such field supplies an upper bound, which proves the minimum identity in \eqref{cgeo}.

For unbounded weighted $BV$ functions define $N_e(f)$ by truncation. The difference of the loads of two truncations is bounded by $C_n^\sharp$ times the variation in the intervening level sets, which tends to zero by coarea. This extension agrees with the original integral for bounded functions and allows us to use the same formulas on the full natural space.

We need a quantitative form of the exclusion of small sets. The usual horizontal isoperimetric and $BV$ Sobolev inequalities are available from \cite{GN96}. The following elementary bound is convenient because its constant is explicit in our normalization. For a finite volume set $E$, right translation by $h$ satisfies
\begin{equation*}
 \|1_E(\cdot h)-1_E\|_1\le d(h)P_H(E).
\end{equation*}
For smooth functions this follows by integrating along a horizontal path and using unimodularity; strict $BV$ approximation proves it for indicators. If $v:=|E|$, average over $B_s$ of volume $2v$. For fixed $g\in E$, the average of $1_E(gh)$ is at most $1/2$. Consequently $s P_H(E)\ge v/2$. Coarea and Minkowski's inequality yield
\begin{equation}\label{bvso}
 \|f\|_{Q/(Q-1)}\le S_{\rm BV}P_H(f),\qquad
 S_{\rm BV}:=2^{1+1/Q}\left(\frac{\pi^n}{n!}\frac{2^{-2n}}{8\pi}\right)^{-1/Q}.
\end{equation}
We used $d(w,z)\le |w|+2\sqrt{\pi|z|}$, obtained by a horizontal line followed by a horizontal circle, so that the cylinder $\{|w|<1/2,\ |z|<1/(16\pi)\}$ lies in $B_1$.

Take the lower reference bound $c_n$ from \eqref{cbar}.
Choose an integer $R_0\ge1$ with $A_{R_0}(1+H_n/R_0)<c_n$, which is possible by \eqref{haz} and \eqref{ext}. Let $p_0:=p_-(2R_0,R_0^2)$ and $b_0:=(1+R_0)L_p(2R_0)$ be a lower bound for $p$ and an upper bound for $|b_e|$ on $B_{2R_0}$. Define the positive constants
\begin{align}
 K_0&:=S_{\rm BV}b_0p_0^{-1-1/Q}(1+H_n/R_0),\notag\\
 \eta_0&:=\min\left\{\frac12,
       \left(\frac{c_n-A_{R_0}(1+H_n/R_0)}{K_0}\right)^Q\right\},
 \qquad P_*:=\frac{2\eta_0(1-\eta_0)}{H_n}.\label{perlb}
\end{align}
For $E$ with $0<\mu(E)\le1/2$ and $P_\mu(E)>0$, set $f:=1_E/P_\mu(E)$ and let $\chi_R$ be a Lipschitz cutoff equal to one on $B_R$, zero outside $B_{2R}$, and with horizontal gradient at most $1/R$. By \eqref{cheeg}, $\int f\,d\mu\le H_n$. The local Sobolev estimate and H\"older's inequality give, with the evident $R$ dependent analog of $K_0$,
\begin{equation*}
 |N_e(\chi_R f)|\le
 S_{\rm BV}\sup_{B_{2R}}|b_e|\,p_-(2R,R^2)^{-1-1/Q}
      (1+H_n/R)\mu(E)^{1/Q}.
\end{equation*}
The remaining load is bounded by $A_R(1+H_n/R)$ using \eqref{extin}. In particular, taking first $\mu(E)\to0$ and then $R\to\infty$ shows
\begin{equation}\label{small}
 \limsup_{\min(\mu(E),1-\mu(E))\to0}
                 \frac{|N_e(E)|}{P_\mu(E)}\le1 .
\end{equation}
For sets whose quotient is at least $c_n$, the calculation with $R=R_0$ gives $\min(\mu(E),1-\mu(E))\ge\eta_0$. Complementing $E$ changes the sign of its load and not its perimeter. From \eqref{cheeg} applied to an indicator,
\begin{equation*}
 P_\mu(E)\ge\frac{2\mu(E)(1-\mu(E))}{H_n}.
\end{equation*}
This proves that every extremal set has perimeter at least $P_*$. The threshold in \eqref{small} is sharp: the half-spaces $\{x_1>L\}$ have quotient one and measure tending to zero as $L\to\infty$.

\begin{proposition}\label{atte}
For each fixed unit direction $e$, the supremum in \eqref{cut} is attained. Every maximizing sequence of sets has a subsequence converging in $L^1(\mu)$ to an extremal set, with convergence of the weighted perimeters. More generally, let $f_j$ have median zero, $\mathcal V(f_j)=1$, and $N_e(f_j)\to C_n^\sharp$. Then a subsequence converges in $L^1(\mu)$ to an extremizer $f$, with $\mathcal V(f)=1$.
\end{proposition}

\begin{proof}
For sets, \eqref{small} and $C_n^\sharp>1$ exclude probability tending to zero or one. Estimate \eqref{cheeg} gives a lower bound on their perimeters, while $|N_e(E)|\le\sqrt q$ gives an upper bound along a maximizing sequence. Local $BV$ compactness gives convergence of the indicators in $L^1_{\rm loc}$ and almost everywhere after taking a subsequence. Since they are bounded and $\mu$ is a probability measure, the convergence also holds in $L^1(\mu)$, and the loads converge by dominated convergence. The limiting load is positive. Lower semicontinuity of the perimeter and \eqref{cut} force equality, proving convergence of the perimeters and attainment.

For the second assertion, \eqref{cheeg} gives $\|f_j\|_{L^1(\mu)}\le H_n$. Split $f_j=\chi_R f_j+(1-\chi_R)f_j$. The product rule for variation and \eqref{extin} give
\begin{align*}
 N_e(f_j)&\le C_n^\sharp\mathcal V(\chi_R f_j)+A_R\mathcal V((1-\chi_R)f_j)\\
 &\le C_n^\sharp(1+2H_n/R)-(C_n^\sharp-A_R)\mathcal V((1-\chi_R)f_j).
\end{align*}
This calculation holds also for unbounded functions by truncation. For large $R$, we obtain
\begin{equation}\label{bvtai}
 \limsup_j\mathcal V((1-\chi_R)f_j)
          \le\frac{2C_n^\sharp H_n}{R(C_n^\sharp-A_R)}.
\end{equation}
By \eqref{extin}, the right side, multiplied by $\mathcal H_R$, controls the limiting $L^1(\mu)$ mass outside $B_{2R}$. Local compactness and this tail bound give convergence in $L^1(\mu)$ to a function $f$, with $\mathcal V(f)\le1$. The loads converge on compact sets, since $b_e/p$ is bounded there, and \eqref{bvtai} and \eqref{extin} control the exterior error. Thus $N_e(f)=C_n^\sharp$ and necessarily $\mathcal V(f)=1$.
\end{proof}

To obtain the strict upper bound in \eqref{cbd}, suppose $C_n^\sharp=n/(n-1)$ and take an extremal indicator from Proposition~\ref{atte}. In \eqref{mat}, the norm of $\mathsf M e$ can equal $n/(n-1)$ only where $\langle e,u\rangle=\langle e,v\rangle=0$. After rotating $e$ to $e_{x_1}$, this is the plane $x_1=y_1=0$. A bounded horizontal $BV$ function cannot have derivative measure on that plane: test a component of $D_Hf$ against a compactly supported function multiplied by a cutoff of the two coordinates with radius $\epsilon$ and gradient $O(\epsilon^{-1})$. The support has volume $O(\epsilon^2)$ on compact sets, so the derivative pairing tends to zero. Dominated convergence then excludes derivative mass on the plane. The same argument excludes mass on the center axis. The representing field is smooth away from that axis, and the integration by parts identity extends to bounded $BV$ functions by cutting off both the axis and infinity. Equality would force the entire derivative measure of an extremal indicator to lie on the plane, a contradiction.

The strict dimension inequality in \eqref{cmon} follows from a directional version of tensorization. In rank $d=n+m$, take any complex $n$ dimensional horizontal subspace $W$ containing $e$, and denote orthogonal projection onto it by $\Pi_W$. The map
\begin{equation*}
 ((w,z),(w',z'))\longmapsto(w,w',z+z')
\end{equation*}
from $\mathbb H^n\times\mathbb H^m$ to $\mathbb H^d$ is a group homomorphism that sends the product heat kernel measure to the heat kernel measure of $\mathbb H^d$. The latter follows directly by multiplying the Fourier formulas \eqref{kcond}. For smooth $f$ apply the directional estimate on each first factor slice of the pullback of $f$, then integrate in the second factor. We find
\begin{equation}\label{direc}
 |N_e(f)|\le C_n^\sharp\int p\,d|\Pi_WD_Hf|.
\end{equation}
Here and in this paragraph $p$ is the rank $d$ kernel. Strict approximation of projected variation (which follows by the same convolution argument as before) gives the formula for bounded weighted $BV$ functions. If equality of the constants in ranks $d$ and $n$ held, use an extremal indicator in rank $d$ in \eqref{direc}. Equality would imply $\Pi_{W^\perp}D_Hf=0$. The bracket of a horizontal conjugate pair in $W^\perp$ equals the central derivative, so $\partial_z f=0$ in distributions. Therefore $N_e(f)=\int p\,d(X_ef)\le\mathcal V(f)$, contrary to $C_d^\sharp>1$. This proves strict monotonicity. Averaging \eqref{direc} over all such $W$ gives the additional estimate
\begin{equation*}
 |N_e(f)|\le C_n^\sharp\int p\sqrt{1-\frac{d-n}{d-1}
                 |\Pi_{W_e^\perp}\xi|^2}\,d|D_Hf|,
 \quad W_e:=\operatorname{span}_{\mathbb R}\{e,Je\},\quad D_Hf=\xi|D_Hf|.
\end{equation*}
Indeed, $\mathbb E_W|\Pi_W\xi|^2=|\Pi_{W_e}\xi|^2+(n-1)|\Pi_{W_e^\perp}\xi|^2/(d-1)$ and the square root is concave.

\subsection{A four variable representation and equality conditions}

Averaging over the stabilizer $U(n-1)$ of $e=e_{x_1}$ preserves $N_e$ and does not increase $\mathcal V$, so it suffices to consider functions invariant under this stabilizer.

Fix $e=e_{x_1}$, write $x=x_1$, $y=y_1$ as scalars, and write $w=(x,y,w')$ after reordering the remaining horizontal coordinates. With $r':=|w'|$ and $s:=z+xy/2$, the reduced probability measure for $n\ge2$ is
\begin{equation}\label{nu4}
 d\nu_n:=|S^{2n-3}|(r')^{2n-3}
    p\big(\sqrt{x^2+y^2+(r')^2},s-xy/2\big)\,dx\,dy\,dr'\,ds.
\end{equation}
For $n=1$ take $r'=0$ in the density and omit the radial differential and sphere factor. In these coordinates define the load and variation
\begin{align}
 \ell(F)&:=\int (F_x+yF_s)\,d\nu_n,\notag\\
 V(F)&:=\int\sqrt{F_x^2+(F_y+xF_s)^2+F_{r'}^2+(r')^2F_s^2/4}\,d\nu_n .
 \label{lv4}
\end{align}
The two terms involving $r'$ are omitted when $n=1$. A reduced smooth test is one whose lift $f(w,z)=F(x,y,r',z+xy/2)$ is smooth, compactly supported and invariant under $U(n-1)$.

The chain rule for $X_1,Y_1,\widehat X_e$ and the remaining horizontal derivatives gives
$N_e(f)=\ell(F)$ and $\mathcal V(f)=V(F)$. By averaging smooth tests in the directional quotient, we conclude that
\begin{equation}\label{redv}
 C_n^\sharp=\sup_{V(F)>0}\frac{|\ell(F)|}{V(F)}.
\end{equation}
The supremum can be taken over reduced smooth tests. The same identities hold for compactly supported Lipschitz tests in the reduced coordinates; the radial lift is locally Lipschitz and approximable in weighted variation. The $r'=0$ axis has zero Haar measure. Thus both spatial integrals involve at most four variables, even when $n$ grows.

There is an exact characterization of bounded variation extremizers in terms of the maximizing sets. Put
\begin{equation*}
 \mathcal M_e:=\{E:0<P_\mu(E)<\infty,\ N_e(E)=C_n^\sharp P_\mu(E)\}.
\end{equation*}
For an extremizer of positive load, the coarea identity shows that almost every nontrivial superlevel set belongs to $\mathcal M_e$. Conversely, any such function is an extremizer. Formula \eqref{small} implies that extremizers on the natural weighted $BV$ space are essentially bounded, and \eqref{perlb} gives, for $a=\operatorname*{ess\,inf} f$ and $b=\operatorname*{ess\,sup} f$,
\begin{equation*}
 \mu(\{f=a\})\ge\eta_0,\qquad \mu(\{f=b\})\ge\eta_0.
\end{equation*}
In particular no nonconstant real analytic function of finite weighted variation is an extremizer. If $E,F\in\mathcal M_e$, modularity of the load and submodularity of horizontal perimeter imply that $E\cup F$ and $E\cap F$ are also extremal or trivial. Averaging over the stabilizer and taking level sets shows that at least one extremal set is invariant under $U(n-1)$. The description is exact in terms of sets but does not assert uniqueness or a global graph description.

To prove \eqref{cmin}, use the sharp inequality $N_e(f)\le C_n^\sharp\mathcal V(f)$ to complete the square in $\mathscr F_e(f)$. The resulting lower bound $-(C_n^\sharp)^2/2$ is attained: subtract the mean from an extremal indicator supplied by Proposition~\ref{atte}, normalize its variation to one, and multiply by $C_n^\sharp$. This gives a variational interpretation of the perimeter and flux duality. The explicit approximation formulas will not require a minimizer of $\mathscr F_e$ as input.

\subsection{Rigidity of regular extremal boundaries}

If an extremal set has a smooth boundary patch with horizontal outer normal $\nu$, then away from characteristic points (points where the horizontal projection of the normal is zero),
\begin{equation}\label{curv}
 \operatorname{div}_H\nu+\langle\nabla_H\log p,\nu\rangle
               =b_e/(C_n^\sharp p).
\end{equation}
In fact, the functional $C_n^\sharp P_\mu-N_e$ is nonnegative on sets and vanishes at an extremal set. For a local smooth deformation of a noncharacteristic patch, the perimeter derivative is the normal speed paired with $\operatorname{div}_H(p\nu)$, while the derivative of the load is the normal speed paired with $b_e$. One way to see the former identity is to extend the horizontal unit normal smoothly to the neighborhood. The flux through the deformed surface differs from its weighted perimeter by a quantity of order $O(\epsilon^2)$ for a deformation of size $\epsilon$, since the two unit normals initially coincide. The divergence theorem then computes the first variation. Vanishing for all normal speeds yields \eqref{curv}.

We prove that regular smooth extremal boundaries are noncharacteristic, even when the boundary is not analytic.

\begin{theorem}\label{nchar}
No $C^\infty$ regular boundary patch of an extremal set has a characteristic point. If a nonconstant $C^\infty$ function is an extremizer, then every point at which its ordinary differential is nonzero also has nonzero horizontal gradient. For $n\ge2$, every $C^2$ extremizer of positive directional load is invariant under the stabilizer $U(n-1)$ of that direction.
\end{theorem}

\begin{proof}
We first prove the last assertion. If $f$ and $g$ are smooth extremizers of the same sign of directional load, the triangle inequality for the variation of $f+g$ must be an equality. On $\Omega:=\{\nabla_H f\ne0\}$, continuity gives $\nabla_H g=a\nabla_H f$, where $a\ge0$ is $C^1$ there. Let $\vartheta:=dz-\langle Jw,dw\rangle/2$ be the contact form. Then $dg-a\,df=b\vartheta$ for a scalar function $b$. Differentiating and restricting to $\ker\vartheta\cap\ker df$ yields $b\,d\vartheta=0$ on that subspace. Its dimension is $2n-1>n$, whereas an isotropic subspace for the symplectic form $d\vartheta|_{\ker\vartheta}$ has dimension at most $n$. Hence $b=0$ and $dg=a\,df$ on $\Omega$. In particular, if $R_t$ is a periodic one parameter subgroup of $U(n-1)$ generated by $K$, then
\begin{equation*}
 \frac{d}{dt}f(R_tg_0)=a_t(g_0)Kf(g_0),\qquad a_t(g_0)\ge0,\quad a_0(g_0)=1
\end{equation*}
for $g_0\in\Omega$. Its integral over one period is zero, forcing $Kf(g_0)=0$. On the interior of the complement of $\Omega$, horizontal connectedness gives local constancy, and the conclusion extends by continuity to the boundary. Such one parameter subgroups generate $U(n-1)$.

To prove the characteristic point assertion, put $h:=b_e/p$. At a characteristic point of a $C^k$ regular patch, $k\ge3$, left translation puts the point at the origin and the surface has the form $z=\phi(w)$ with $\nabla\phi(0)=0$. The weight and source are pulled back under the translation. Write
\begin{equation*}
 F(w):=-\nabla\phi(w)+Jw/2,\qquad A:=DF(0).
\end{equation*}
Here $A-A^{\mathsf T}=J$, so $A$ has rank at least $n$ and in particular is nonzero. For any $\omega$ with $A\omega\ne0$ write $F(t\omega)=tU(t)$ with $U(0)=A\omega$, and let $g(t)$ be the corresponding point of the graph. Equation \eqref{curv}, multiplied by $|t|$, gives, up to the fixed orientation sign,
\begin{equation*}
 \frac{\operatorname{tr}DF(t\omega)}{|U(t)|}
 -\frac{U(t)^{\mathsf T}DF(t\omega)U(t)}{|U(t)|^3}
 +t\frac{\langle\nabla_H\log p(g(t)),U(t)\rangle}{|U(t)|}
 =\pm\frac{|t|h(g(t))}{C_n^\sharp}.
\end{equation*}
The left side is $C^{k-2}$ through $t=0$. For each $j\le k-3$, the two one-sided derivatives of order $j+1$ of $|t|h(g(t))$ have opposite signs unless the corresponding coefficient of order $j$ of $h(g(t))$ vanishes (induct on $j$). Thus $h$ restricted to the graph vanishes through order $k-3$ there. For each order the corresponding directional derivative is a homogeneous polynomial in $\omega$. It vanishes on the nonempty open set $A\omega\ne0$, hence on every direction. Thus every partial derivative of those orders vanishes. In particular, in the smooth case the vanishing is to all orders and $\nabla_H h=0$ at the point.

We now exploit a property of the zero set of the specific heat kernel load in the original coordinates. By rotation take $e=e_{x_1}$, and write $\rho=|w|^2$, $U_0:=\widehat X_e p=x a+y b$, with $a:=2p_\rho$, $b:=p_z/2$. Lemma~\ref{klc} and analyticity imply $p_z<0$ for $z>0$ and $p_z>0$ for $z<0$: an interval of constancy of the even log-concave density would contradict analyticity and integrability. At $z=0$, \eqref{kform} gives $p_\rho<0$. Thus $a^2+b^2>0$, and the real analytic map rotating $(x,y)$ to
\begin{equation*}
 \frac{(ax+by,-bx+ay)}{\sqrt{a^2+b^2}}
\end{equation*}
is a global analytic diffeomorphism (it preserves $\rho,z,w'$), mapping $S_0:=\{U_0=0\}$ to a coordinate plane. Moreover $dU_0\ne0$ on $S_0$: its angular derivative is nonzero when $(x,y)\ne0$, and its $(x,y)$ derivative is $(a,b)$ otherwise. In particular $S_0$ is a connected, regular analytic hypersurface.

At a hypothetical characteristic point of a smooth extremal patch, $h=0$, $\nabla_Hh=0$, and $dh\ne0$. Thus in the translated coordinates $S_0$ is an analytic center graph $z=\phi_0(w)$. The vanishing to infinite order of $h(w,\phi(w))$, and $\partial_z h\ne0$ there, imply that $\phi-\phi_0$ vanishes to infinite order. For a defining function $S$, consider the numerator of its weighted horizontal curvature,
\begin{equation*}
 \mathcal W(S):=|\nabla_HS|^2(\Delta_H S+\langle\nabla_H\log p,\nabla_H S\rangle)
       -\sum_{i,j=1}^{2n}(Z_iS)(Z_jS)Z_iZ_j S ,
\end{equation*}
where $Z_i$ range over the horizontal vector fields. For $S=z-\phi(w)$, \eqref{curv} implies $\mathcal W(S)=\pm h|\nabla_HS|^3/C_n^\sharp$ on the graph, with the identity extended at characteristic points by continuity. The left side thus vanishes to infinite order. Replacing $\phi$ by $\phi_0$ preserves all derivatives at the point. Analyticity implies vanishing on a neighborhood in $S_0$. Multiplication of a defining function by a nonvanishing factor multiplies $\mathcal W$ on its zero set by the cube of that factor. By connectedness and analyticity, we would obtain $\mathcal W(U_0)=0$ on all of $S_0$.

To rule this out, we give a local calculation at the identity in the original coordinates. Let $\mathbb E_0$ be expectation for the probability density on the frequency line proportional to $(\lambda/\sinh\lambda)^n$. Put $L:=\lambda\coth\lambda$, $A_2:=\mathbb E_0\lambda^2$, and $B_0:=A_2/2$. Near the identity the zero set $S_0$ has the defining function
\begin{equation*}
 S=x+yz(K+M\rho+Nz^2+O((\rho+z^2)^2)),\qquad
 K=\frac{A_2}{\mathbb E_0 L},\quad
 M=-\frac14\left(\frac{\mathbb E_0(\lambda^2L)}{\mathbb E_0 L}
               -\frac{A_2\mathbb E_0 L^2}{(\mathbb E_0 L)^2}\right).
\end{equation*}
This follows by expanding $p_z/(4p_\rho)$ in \eqref{kform}. Integrating the derivatives of $\lambda m$, $\lambda^3 m$, and $\lambda Lm$, where $m:=(\lambda/\sinh\lambda)^n$, and using $\lambda m'/m=n(1-L)$ and $\lambda L'=L-L^2+\lambda^2$, gives
\begin{equation*}
 \mathbb E_0 L=(n+1)/n,\quad \mathbb E_0(\lambda^2L)=(n+3)A_2/n,\quad
 \mathbb E_0 L^2=(n+2)/n+A_2/(n+1).
\end{equation*}
Consequently $M=-A_2(2n+3)/(4q^2)+A_2^2n^2/(4q^3)$. On the portion of $S_0$ with $w'=0$ we have $x=-Kyz+O((|y|+|z|)^4)$. Write $O_3$ for $O((|y|+|z|)^3)$. Direct differentiation gives
\begin{align*}
 X_1S&=1-Ky^2/2+O_3, & Y_1S&=Kz+O_3,\\
 \Delta_H S&=((4n+4)M-K^2)yz+O_3,\\
 \sum_{i,j}(Z_iS)(Z_jS)Z_iZ_jS&=(2M-K^2)yz+O_3,\\
 \langle\nabla_H\log p,\nabla_HS\rangle&=B_0yz+O_3.
\end{align*}
For example, $\Delta_w(y\rho)=(4n+4)y$, while $(Jw\cdot\nabla_w)\partial_z(Kyz)=Kx$. The mixed derivatives $X_1Y_1S+Y_1X_1S$ to first order give $-Ky$; $X_1^2S$ contributes $2Myz$. In the last line the horizontal radial terms cancel since $\log p=\log p(o)-(\mathbb E_0L)\rho/4-B_0z^2+O((\rho+z^2)^2)$. Therefore
\begin{equation*}
 \mathcal W(S)=\frac{A_2}{2}
    \left[-3+q^{-2}+(2n+1)n^2 A_2/q^3\right]yz+O_3.
\end{equation*}
Since $L^2>\lambda^2$, the moment identity for $\mathbb E_0L^2$ implies $A_2<(n+2)q/n^2$. The bracket above is strictly less than $-n/q$. This contradicts $\mathcal W(U_0)=0$ on $S_0$, as desired.

Finally, for a smooth extremizing function the first variation of $\mathcal V(f)-N_e(f)/C_n^\sharp$ on the open set $\nabla_Hf\ne0$ yields \eqref{curv} for its local levels, oriented by $-\nabla_H f$. Applying the graph argument at an ordinary regular point excludes horizontal characteristic points there, without requiring the entire level to be a regular extremal set.
\end{proof}

For instance, a compact regular smooth extremal surface must have a nowhere zero tangent field $J\nu$ (under the horizontal identification). Its Euler characteristic is zero, so in dimension three a connected compact oriented such surface must be a torus. The theorem is a rigidity result rather than a complete classification: noncharacteristic tori and noncompact smooth surfaces do exist in the group, and it remains to decide whether a nonconstant smooth extremizer exists for \eqref{grad}.

\section{The Haar logarithmic Sobolev inequality}\label{haar}

The Haar problem has a useful structure independent of the heat kernel. We first derive upper bounds by separating the amplitude of the central Fourier transform from its phase. An exact information deficit then leads to matching asymptotic estimates. We also examine the extremizers and their description in conformal coordinates.

\subsection{Magnetic energy and conditional Gaussian tests}

With the exponent $p_*$ and constant $S_n$ fixed in Section~\ref{notn}, the sharp first order Sobolev inequality of Jerison and Lee \cite{JL88} reads
\begin{equation}\label{FS}
 \|f\|_{p_*}^2\le S_n\mathcal E(f).
\end{equation}
This is the Jerison--Lee result in the present coordinates (cf. \cite{FL12}). The normalization can be checked with the conformal function $\tau^n$ in Section~\ref{sphr}, whose quotient is $\mathsf v_n^{-1/q}/n^2=S_n$. For $\|f\|_2=1$, Jensen's inequality implies $S(f)\le q\log(S_n\mathcal E(f))$. The positive part of the entropy is integrable on the mass-one form domain by this Sobolev bound. If $S(f)=-\infty$, the Haar inequality is automatic. Otherwise both entropy parts are integrable. Truncate at infinity with horizontal cutoffs and then smooth on the resulting compact sets: mass and energy converge, and so does the entropy. Indeed, for $t=\chi f$, $0\le\chi\le1$, one has $|t^2\log t^2|\le |f^2\log f^2|+C f^2$, allowing dominated convergence in the cutoff step. On a fixed compact set, strong $L^2$ convergence together with the $L^{p_*}$ bound gives uniform integrability of the entropy, including its negative part. After normalizing mass the sharp inequality passes to the limit. No lower semicontinuity of the full infinite-volume entropy alone is needed. Thus the sharp constant is unchanged by passage to the natural space.

For $f\in C_c^\infty$ of mass one let $\phi(w,\lambda)$ denote its unitary Fourier transform in $z$. Write
\begin{equation*}
 D_\lambda:=\nabla_w+i\lambda Jw/2,\quad
 M_\lambda:=\int|\phi|^2dw,\quad
 A_\lambda:=\int|\nabla_w|\phi||^2dw,\quad
 E_\lambda:=\int|D_\lambda\phi|^2dw.
\end{equation*}
We claim that the magnetic energy satisfies
\begin{equation}\label{mag}
 E_\lambda\ge A_\lambda+\frac{n^2\lambda^2 M_\lambda^2}{4A_\lambda}
 \qquad(M_\lambda>0).
\end{equation}
Indeed, for $j_k:=\operatorname{Im}(\overline\phi D_{\lambda,k}\phi)$ the commutator identity gives
\begin{equation*}
 \partial_{x_j}j_{y_j}-\partial_{y_j}j_{x_j}
 =2\operatorname{Im}(\overline{D_{\lambda,x_j}\phi}D_{\lambda,y_j}\phi)
   +\lambda|\phi|^2 .
\end{equation*}
Locally where $\phi\ne0$, write $\phi=re^{i\vartheta}$ and $D_\lambda\phi=e^{i\vartheta}(\nabla r+irv)$, with $v=\nabla\vartheta+\lambda Jw/2$. Integrating the displayed identity, summing in $j$, and using Cauchy--Schwarz gives
\begin{equation*}
 n|\lambda|M_\lambda\le2\int r|\nabla r||v|\,dw
                  \le2\sqrt{A_\lambda(E_\lambda-A_\lambda)} .
\end{equation*}
This argument uses the globally defined current, so no global choice of phase is needed. On the zero set the derivatives vanish almost everywhere by the Sobolev chain rule. Since a nonzero compactly supported amplitude cannot have zero gradient energy, \eqref{mag} follows.

Put $h(w):=\int|\phi(w,\lambda)|^2d\lambda=\int f(w,z)^2dz$ and $h_\lambda:=|\phi(\cdot,\lambda)|^2/M_\lambda$. Let $I$ denote the mutual information of the joint probability density $M_\lambda h_\lambda(w)$:
\begin{equation*}
 I:=\int M_\lambda D(h_\lambda\|h)\,d\lambda,\qquad
 D(a\|b):=\int a\log(a/b).
\end{equation*}
Using the sharp one-dimensional Fourier entropy inequality of Beckner \cite{Bec75} (also \cite{BM75}) on each conditional central function $f(w,\cdot)/\sqrt{h(w)}$ gives
\begin{equation}\label{fent}
 S(f)\le \int M_\lambda\left(\int h_\lambda\log h_\lambda\,dw\right)d\lambda
               -\log(\pi e)-\int M_\lambda\log M_\lambda\,d\lambda-2I.
\end{equation}
To verify the two copies of $I$, apply the entropy chain rule once to the frequency conditional densities over $w$, and once to the horizontal conditional densities over $\lambda$. The Fourier entropy inequality for a function $g$ of mass one reads $S(g)+S(\widehat g)\le-\log(\pi e)$ in our unitary convention. All the integrals used here are finite on smooth compactly supported tests: the joint Fourier density is compactly supported in $w$, rapidly decreasing in frequency, and the horizontal energy controls the positive logarithm of $A_\lambda/M_\lambda$.

For $a_\lambda:=A_\lambda/M_\lambda$, the sharp scale invariant Euclidean logarithmic Sobolev inequality (see \cite{Wei78,Car91}, or Gross \cite{Gro75} with rescaling) in dimension $2n$ gives
\begin{equation*}
 \int h_\lambda\log h_\lambda\le n\log(a_\lambda/(\pi e n)).
\end{equation*}
Combining this with \eqref{mag} and \eqref{fent}, we obtain
\begin{align*}
 S(f)&\le-n\log(\pi e n)-\log(\pi e)
            +\int M_\lambda(n\log a_\lambda-\log M_\lambda)d\lambda,\\
 \mathcal E(f)&\ge\int M_\lambda
             \left(a_\lambda+\frac{n^2\lambda^2}{4a_\lambda}\right)d\lambda .
\end{align*}
For $\eta>0$, maximize $n\log a-\eta(a+n^2\lambda^2/(4a))$ in $a>0$. Its maximum occurs at
\begin{equation}\label{opt}
 a_\lambda^*:=\frac{n}{2\eta}(1+\sqrt{1+\eta^2\lambda^2}),\qquad
 b_\lambda^*:=\frac{n^2\lambda^2}{4a_\lambda^*}.
\end{equation}
Here $\eta(a_\lambda^*+b_\lambda^*)=n\sqrt{1+\eta^2\lambda^2}$. The Gibbs entropy inequality with respect to the maximizing frequency density gives
\begin{equation*}
 S(f)\le-n\log(\pi e n)-\log(\pi e)+\eta\mathcal E(f)
         +n\log(n/(2\eta))-\log\eta+\log\mathcal J_n .
\end{equation*}
Taking $\eta=q/\mathcal E(f)$ gives $\alpha_n^\sharp\le U_n$ in \eqref{abd}. The integral in \eqref{Un} is one dimensional, and it has an alternative finite Bessel representation
\begin{equation*}
 \mathcal J_n=2^{1-n}\sum_{j=0}^{2n}\binom{2n}{j}K_{n-j+1}(n),
 \qquad K_l(n):=\int_0^\infty e^{-n\cosh t}\cosh(lt)\,dt .
\end{equation*}
It follows by substituting $x=\sinh t$ and expanding $(1+\cosh t)^n$.

For comparison with \eqref{FS}, make the substitution $v=\sqrt{1+x^2}-1$ and use $\log(1+v/2)\le v/2$, $(1+v)/\sqrt{1+v/2}\le1+3v/4$. Gamma integration yields
\begin{equation*}
 \mathcal J_n\le(2/e)^n\sqrt{4\pi/n}(1+3/(4n)).
\end{equation*}
Using $n!\ge\sqrt{2\pi n}(n/e)^n$ we conclude that
\begin{equation*}
 q\log(U_n/S_n)\le q\log(n/q)+\tfrac12\log2+\log(1+3/(4n))
 \le-1+\log(7\sqrt2/4)<0 .
\end{equation*}
Thus $U_n$ is a strictly smaller upper bound in every dimension.

We construct the lower estimate by permitting the precision of the central Gaussian to depend on the horizontal radius. Let $s=|w|^2$, and consider a probability density
\begin{equation*}
 f^2=\pi^{-n}e^{-s}(b(s)/\pi)^{1/2}e^{-b(s)z^2},\qquad
 b(s)=c e^{v(s)},\qquad \mathbb E v(s)=0,
\end{equation*}
where the horizontal variable $s$ has gamma law of shape $n$ and rate $1$. The conditional central density is Gaussian, and the horizontal and angular parts of the energy are orthogonal. Set
\begin{equation*}
 A:=n+\tfrac12\mathbb E(sv'(s)^2),\qquad
 G:=\mathbb E(se^{v(s)}).
\end{equation*}
Indeed, the derivative of $\log f$ in the horizontal variables equals
$-w+\nabla_w\log b(1/4-bz^2/2)$, and the last factor has conditional mean zero and second moment $1/8$. Therefore
\begin{equation*}
 \mathcal E(f)=A+cG/8,\qquad
 S(f)=-(n+\tfrac12)\log(\pi e)+\tfrac12\log c .
\end{equation*}
The quotient $e^{S(f)/q}/\mathcal E(f)$ is maximal in $c$ at $c=8A/((2n+1)G)$. For $v=0$ this gives $L_n$ from \eqref{Ln}; the same calculation after independent horizontal and central isotropic Gaussian scalings gives the same maximum. A horizontal mean would add a nonnegative contribution to the central part of the energy, and a central translation does not affect the quotient, so this is also the maximum within the stated product class. For general $v$ the logarithm of the ratio of the trial quotient to $L_n$ is
\begin{equation}\label{vopt}
 -\left(1-\frac1{2q}\right)\log(A/n)-\frac1{2q}\log(G/n).
\end{equation}
Taking $v(s)=-\beta(s/n-1)$ gives $A=n+\beta^2/(2n)$ and $G=ne^\beta(1+\beta/n)^{-q}$. In particular, with $\beta=1/3$, \eqref{vopt} gives the lower bound in \eqref{abd}. These trials have finite entropy and energy for all $n$. The logarithm of their improvement is positive: using $x-x^2/2\le\log(1+x)\le x$ for $x\ge0$ gives a lower bound $(3n-2)/(36n^2q)$. Its expansion is
\begin{equation}\label{trial}
 \log\frac{\alpha_n^\sharp}{L_n}\ge
 \frac1{12n^2}-\frac{43}{324n^3}+O(n^{-4}).
\end{equation}
In \eqref{trial} the expression on the right is the expansion of a specified trial quotient. No assertion about the sharp third coefficient is made.

\subsection{Radial transport and the second asymptotic coefficient}

The magnetic upper bound alone leaves a gap at order $n^{-2}$ in the logarithm of the sharp quotient. The decisive observation is that the magnetic minimization changes the preferred horizontal precision with the frequency. That change is not free: the conditional Fourier entropy inequality charges twice the mutual information. After the natural rescaling $Y=\sqrt n\lambda$, the preferred logarithmic precision is asymptotic to $B(Y)=Y^2/4$ under $G=N(0,2)$. The limiting scalar problem is
\begin{equation}\label{hlim}
 \inf_{c\in L^2(G)}
 \left\{\tfrac12\mathbb E_G(c-B)^2+\operatorname{Var}_G(c)\right\}
 =\tfrac16.
\end{equation}
Indeed the mean minimizes the first term at $\mathbb E_GB=1/2$, and completion of a square on centered functions gives
$c=1/3+B/3$ and value $\operatorname{Var}_G(B)/3=1/6$. The loss $1/(6n)$ at the entropy level becomes $1/(6n^2)$ at the logarithmic quotient level. Subtracting it from the coefficient $1/4$ of the unconstrained magnetic bound gives the desired $1/12$.

The difficulty is to justify this scalar model uniformly for near extremizers of the full Haar problem. There is no a priori bound on all high moments of their conditional precisions and no reason to assume their original horizontal densities are radial. We establish the necessary lower bound on the deficit using a rearranged auxiliary cost, radial transport, and bounded entropy tests. In particular, no symmetry or unproved stability theorem for Haar extremizers enters the argument.

\medskip
\noindent\textit{The exact deficit.}
Put $\eta=q/\mathcal E(f)$ and let $a_\lambda^*,b_\lambda^*$ be as in \eqref{opt}. The probability density that occurs in the Gibbs inequality is
\begin{equation*}
 M^*(\lambda):=\frac{\eta}{\mathcal J_n}
  (1+\sqrt{1+\eta^2\lambda^2})^n e^{-n\sqrt{1+\eta^2\lambda^2}} .
\end{equation*}
Define $\Phi(t):=t-1-\log t$ on $t>0$, and
$D_\lambda^0:=n\log(a_\lambda/(\pi e n))-\int h_\lambda\log h_\lambda$.
The deficit in the magnetic bound,
$\Delta:=q\log(U_n\mathcal E(f))-S(f)$, is the sum of nonnegative terms
\begin{align}
 \Delta={}&D(M\|M^*)+2I+D_{\rm Fourier}
        +\int M_\lambda D_\lambda^0\,d\lambda\notag\\
 &+\int M_\lambda\{n\Phi(t_\lambda)
            +\eta b_\lambda^*(t_\lambda+t_\lambda^{-1}-2)\}\,d\lambda
        +\eta\int\left(E_\lambda-A_\lambda-\frac{n^2\lambda^2M_\lambda^2}{4A_\lambda}\right)d\lambda,
 \label{defic}
\end{align}
where $t_\lambda=a_\lambda/a_\lambda^*$ and $D_{\rm Fourier}$ is the conditional deficit in the Fourier entropy inequality, averaged in $w$. To check \eqref{defic}, use the chain rule behind \eqref{fent}, followed by the Gibbs identity and $\eta(a_\lambda^*-b_\lambda^*)=n$. The expression in braces is precisely the loss in the maximization in \eqref{opt}.

First, by Laplace's method at $x=0$,
\begin{equation}\label{lap}
 \mathcal J_n=(2/e)^n\sqrt{4\pi/n}
        \left(1+\frac3{8n}-\frac{55}{128n^2}+O(n^{-3})\right),
 \qquad
 \log(U_n/L_n)=\frac1{4n^2}-\frac{35}{48n^3}+O(n^{-4}).
\end{equation}
Here is the error estimate. The function
$F(x):=\log((1+\sqrt{1+x^2})/2)-(\sqrt{1+x^2}-1)$ has its unique maximum at zero, and
\begin{equation*}
 F(x)=-x^2/4+x^4/32-x^6/96+O(x^8).
\end{equation*}
It is bounded above by $-c x^2$ on $|x|\le1$, and by $-c|x|$ for $|x|\ge1$, with an absolute $c>0$. Substitute $x=y/\sqrt n$, and expand $e^{nF(y/\sqrt n)}$ on $|y|\le n^{1/12}$. Up to order $n^{-2}$ the factor after $e^{-y^2/4}$ is
\begin{equation*}
 1+\frac{y^4}{32n}+
       \frac1{n^2}\left(-\frac{y^6}{96}+\frac{y^8}{2048}\right)
       +O\left(\frac{|y|^8+|y|^{10}+|y|^{12}}{n^3}\right).
\end{equation*}
The complement is negligible to any fixed polynomial order by the upper bounds for $F$. The fourth, sixth, and eighth moments for $N(0,2)$ are $12,120,1680$. This proves the first expansion; substitution of \eqref{Ln} gives the second. In particular the density of $Y=\sqrt n\lambda$ under $M^*$ at $\eta=1$ differs from $N(0,2)$ by $O(n^{-1})$ in every fixed polynomially weighted $L^1$ norm.

It suffices to consider smooth compactly supported mass one tests approaching the sharp quotient with relative logarithmic error $O(n^{-3})$. By \eqref{trial} and \eqref{lap}, their deficits satisfy $\Delta\le C/n$ with an absolute $C$. Dilate each test to have energy $q$, so $\eta=1$ and $\Delta$ is unchanged. All subsequent constants in dimension estimates are uniform on such tests.

For each frequency replace the horizontal conditional density $h_\lambda$ by its Euclidean radial decreasing rearrangement $p_\lambda$. Denote their mixture by $p_0:=\int M_\lambda p_\lambda\,d\lambda$. This is a rearrangement of an auxiliary cost, not a rearrangement of the original magnetic energy. By the P\'olya--Szeg\H{o} inequality (see Lieb and Loss \cite{LL01}), the energy of the square root decreases and its entropy stays the same. The entropy of the mixture increases. Indeed, for a finite volume set $B$, its centered ball rearrangement $B^*$ satisfies
$\int_B h\le\int_{B^*}p_0$ by the rearrangement inequality applied to each conditional density. Hence $\int(h-c)_+\le\int(p_0-c)_+$ for $c>0$, and the convex function $x\log x$ yields $\int h\log h\le\int p_0\log p_0$. This argument may be applied by regularization at zero, since the mixtures have compact horizontal support. Thus the mutual information cannot increase.

We use the following notation for the rearranged quantities:
\begin{align*}
 s(\lambda)&:=\tfrac12(1+\sqrt{1+\lambda^2}),\quad
 s_\lambda:=n^{-1}\int|\nabla\sqrt{p_\lambda}|^2,\\
 t_\lambda&:=s_\lambda/s(\lambda),\qquad
 D_\lambda:=n\log(s_\lambda/(\pi e))-\int p_\lambda\log p_\lambda .
\end{align*}
Now $I=\int M_\lambda D(p_\lambda\|p_0)\,d\lambda$ denotes the rearranged mutual information and $D:=D(M\|M^*)$, $D_0:=\int M_\lambda D_\lambda$. By \eqref{defic},
\begin{equation}\label{radc}
 \Delta\ge D+2I+D_0+n\int M_\lambda\Phi(t_\lambda)\,d\lambda .
\end{equation}
For this step one can first combine $D_\lambda^0+n\Phi(t_\lambda)$ before rearrangement into the Euclidean cost at the fixed scale $s(\lambda)$, namely
$a_\lambda/s(\lambda)-2n+n\log(s(\lambda)/\pi)-\int h_\lambda\log h_\lambda$. This cost decreases under rearrangement. In particular every term in \eqref{radc} is nonnegative and $n^2\mathbb E_M\Phi(t_\lambda)=O(1)$, where $\mathbb E_M$ denotes expectation for the frequency law.

\medskip
\noindent\textit{The radial Jacobian and its entropy loss.}
Next transport each $p_\lambda$ radially to the Gaussian density $(s_\lambda/\pi)^n e^{-s_\lambda |w|^2}$ by its increasing radial transport map $T(w)=\tau(r)w/r$. Put $L:=\log(\tau(r)/r)$ and $L_1:=\log\tau'(r)$. The entropy change of variables and an integration by parts give
\begin{equation*}
 D_\lambda=-\mathbb E_{p_\lambda}(L_1+(2n-1)L),\qquad
 \mathbb E_{p_\lambda}\operatorname{div}T
       \le 2\sqrt{ns_\lambda\int |T|^2p_\lambda}=2n .
\end{equation*}
The two Jacobian eigenvalues of the radial map are $\tau'(r)$ and $\tau(r)/r$, the latter of multiplicity $2n-1$. Therefore
\begin{equation}\label{trans}
 D_\lambda\ge\mathbb E_{p_\lambda}
       [\Phi(\tau')+(2n-1)\Phi(\tau/r)] .
\end{equation}
The integrations are valid for the rearranged densities: they are bounded with compact support and their square roots are in $H^1$. Approximate the increasing radius map by the radius truncated at a finite bound. The divergence is nonnegative. Integration by parts followed by Cauchy--Schwarz and Fatou's lemma justifies the second inequality. The total logarithm of the Jacobian is integrable by the entropy identity, and each logarithm has integrable positive part by the divergence bound. Thus each is integrable and \eqref{trans} holds without imposing a moment assumption on the horizontal conditional tails.

For the moment, \eqref{radc} and \eqref{trans} imply
\begin{equation}\label{Lests}
 \mathbb E\Phi(e^L)\le D_0/(2n-1),\quad
 \mathbb E\Phi(e^{L_1})\le D_0,\quad
 \mathbb E|L|=O(n^{-1}),
\end{equation}
where $\mathbb E$ is the joint expectation under $M_\lambda p_\lambda$. We need a signed rather than an absolute estimate of the transport logarithm. The first identity before \eqref{trans} will remove its leading term.

Set $Y:=\sqrt n\lambda$, $c:=n\log s_\lambda$, $c_*:=n\log s(\lambda)$ and $d_0:=c-c_*$. Let $G$ denote the Gaussian probability $N(0,2)$ and write $B(Y):=Y^2/4$. Under the target law of the transport, conditional on $\lambda$,
\begin{equation}\label{zlaw}
 Z_g:=\sqrt n\log(\tau(r)^2/n)=Z^0-c/\sqrt n,\quad
 Z^0:=\sqrt n\log(G_n/n),\quad G_n\sim\operatorname{Gamma}(n,1).
\end{equation}
Here $Z^0$ has a law independent of $\lambda$. On the original radial mixture $Z_p:=\sqrt n\log(r^2/n)=Z_g-2\sqrt n L$. The gamma moment identities imply $\mathbb E Z^0=O(n^{-1/2})$, $\mathbb E(Z^0)^2=1+O(n^{-1})$, $\mathbb E(Z^0)^3=O(n^{-1/2})$, and bounded fixed absolute moments. For example, the cumulants of $\log G_n$ are the derivatives of $\log\Gamma(n+s)$ at $s=0$, and their expansions follow from the series for the polygamma functions. Gamma Chernoff bounds give, for $z\ge0$,
\begin{equation*}
 \mathbb P(Z^0\ge z)\le e^{-n(e^{z/\sqrt n}-1-z/\sqrt n)},\qquad
 \mathbb P(Z^0\le-z)\le e^{-n(e^{-z/\sqrt n}-1+z/\sqrt n)}.
\end{equation*}
In particular, the tails past $\tfrac14\log n$, with fixed polynomial moments, are smaller than any fixed inverse power of $n$.

\medskip
\noindent\textit{A uniform correlation test.}
We use an entropy test in which the frequency and logarithmic radius are both truncated. The signed identity for the transport logarithm, together with the separate radial Jacobian bound, is what prevents a merely absolute error of order $n^{-1}$ from obscuring the coefficient. Put $u_0(y):=-\tfrac23(B(y)-1/2)$, and choose $\ell_n^{\rm cut}=\sqrt{K\log n}$ with a sufficiently large absolute $K$. Let $\chi_n$ be a continuous cutoff equal to one for $|Y|\le\ell_n^{\rm cut}$ and zero for $|Y|\ge\ell_n^{\rm cut}+1$, taking values in $[0,1]$. Define
\begin{equation*}
 u:=\chi_n(Y)(u_0(Y)-b_n),\qquad
 b_n:=\mathbb E_M(\chi_nu_0)/\mathbb E_M\chi_n.
\end{equation*}
Then $\mathbb E_Mu=0$, $b_n=O(n^{-1/2})$, $\|u\|_\infty=O(\log n)$, and $\mathbb E_M|u|^j=O_j(1)$ for fixed $j$. Here and below the comparison to $M^*$ follows from the Gibbs inequality: for a test bounded by $O((\log n)^k)$ and with bounded second moment under $M^*$, test the relative entropy with $\pm n^{-1/2}$ times the centered test. The log moment generating function is $O(n^{-1})$ and $D=O(n^{-1})$. Thus the two expectations differ by $O(n^{-1/2})$. The weighted Laplace expansion in \eqref{lap} then gives the assertions.

We retain $D$ in a more precise comparison of the objective. Since $c_*=B(Y)+O(Y^4/n)$ on the support of $u$, put $Q_n:=-u(c_*-1/2)-3u^2/4$. Using the Gibbs test $-4(Q_n-\mathbb E_{M^*}Q_n)/n$ gives
\begin{equation*}
 \mathbb E_M Q_n\ge\mathbb E_{M^*}Q_n-nD/4-O(n^{-1}).
\end{equation*}
In fact $Q_n=O((\log n)^2)$ uniformly, and its second moment under $M^*$ is bounded, so the quadratic Taylor error has the indicated size. By the weighted Laplace expansion and completion of a square,
\begin{align}
 -\mathbb E_M(uc_*)-3\mathbb E_M u^2/4
 &\ge \mathbb E_G\left[-u(B-1/2)-3u^2/4\right]-nD/4-O(n^{-1})\\
 &\ge 1/6-nD/4-O(n^{-1}).\label{objec}
\end{align}
Indeed the expression inside the expectation is $(B-1/2)^2/3-3(u-u_0)^2/4$, $\operatorname{Var}_G(B)=1/2$, the Gaussian cutoff tail is $O(n^{-1})$, and $b_n^2=O(n^{-1})$.

We now estimate the errors in the product test, keeping the remainder of the scale cost. Let
\begin{align*}
 L_n^{\rm sc}(z)&:=n^2(e^{z/n}-1-z/n),\quad d_u:=n\log(1+u/n),\quad e_0:=d_0-d_u,\\
 \mathcal R&:=\mathbb E_M[n^2(1+u/n)\Phi(e^{e_0/n})].
\end{align*}
The exact Legendre identity gives
\begin{equation}\label{leg}
 n^2\mathbb E_M\Phi(t_\lambda)=\mathbb E_M(ud_0)-\tfrac12\mathbb E_M u^2
                                   +\mathcal R+O(n^{-1}).
\end{equation}
Here the convex conjugate of $L_n^{\rm sc}$ at $u$ is $n(n+u)\log(1+u/n)-nu=u^2/2+O(|u|^3/n)$. To control the remainders, observe that \eqref{radc} implies
\begin{equation*}
 \mathbb E_M[d_0^2 1_{|d_0|\le n}]=O(1),\qquad
 \mathbb E_M[|d_0|1_{|d_0|>n}]=O(n^{-1}).
\end{equation*}
Thus $\mathbb E_M|ud_0|=O(1)$, and $\mathcal R=O(1)$ by the identity. The nonnegative remainder controls the scale error more precisely:
\begin{equation}\label{remsc}
 \mathbb E_M[e_0^2 1_{|e_0|\le n}]\lesssim\mathcal R,\qquad
 \mathbb E_M[|e_0|1_{|e_0|>n}]\lesssim\mathcal R/n.
\end{equation}
These follow from the lower bounds for $\Phi(e^t)$ by a constant times $t^2$ on $|t|\le1$ and $|t|$ outside that interval.

For completeness, the entropy condition also controls large values of $c_*$. With $v=\sqrt{1+x^2}-1$ one has $F(x)+\theta\log s(x)\le-(1-\theta)v/2$ for $0<\theta<1$, so that $\mathbb E_{M^*}e^{\theta c_*}=O(1)$ by Laplace's estimate. A Gibbs test with $(\theta/2)c_*1_{c_*>K_1}$, where $K_1=C_1\log n$ and $C_1$ is sufficiently large, gives
\begin{equation}\label{taisc}
 \mathbb E_M[c_*1_{c_*>K_1}]\lesssim D+n^{-4},\qquad
 \mathbb E_M[c_*^2 1_{c_*\le K_1}]=O(1).
\end{equation}
The second assertion follows from the bounded-test comparison above. In particular $\mathbb E_M|c|=O(1)$ and $\mathbb E_M|uc|=O(1)$.

Take $R:=\log n$ and $\psi_R(z):=\max(-R,\min(R,z))$. We claim the following correlation and moment estimates:
\begin{align}
 \left|\sqrt n\mathbb E[u\psi_R(Z_p)]+\mathbb E_M(uc)\right|
  &\lesssim \sqrt{D_0}+RD_0+\mathcal R/\sqrt n+n^{-1},\label{corr}\\
 \mathbb E_{p_0}\psi_R(Z_p)^2
  &\le1+O(n^{-1})+O\left(\sqrt{\mathcal R/n}+\mathcal R/n
                     +\sqrt{D_0}+D_0+R^2D_0/n+RD\right),\label{var}\\
 \mathbb E_{p_0}\psi_R(Z_p)^3&=O(n^{-1/2}),\qquad
 \mathbb E_{p_0}\psi_R(Z_p)^4=O(1).\label{mom4}
\end{align}
The proof of these uniform estimates is in Appendix~\ref{trapp}. Notice that the error in \eqref{corr} is controlled by the actual nonnegative deficit terms $D_0,\mathcal R$, not just a fixed bound of order $n^{-1/2}$. This is needed when the deficit is multiplied by $n$; the errors can then be absorbed at optimal order.

\medskip
\noindent\textit{Cancellation of the conditional scale.}
Apply the entropy duality formula to $I=D(Mp_\lambda\|Mp_0)$ with the bounded test $F=u\psi_R(Z_p)/(2\sqrt n)$. In the product measure $Mp_0$ its expectation vanishes, $\|F\|_\infty=O(R^2/\sqrt n)=o(1)$, and \eqref{mom4} implies
$\mathbb E_{Mp_0}F^3=O(n^{-2})$ and $\mathbb E_{Mp_0}F^4=O(n^{-2})$. Consequently
\begin{equation*}
 \log\mathbb E_{Mp_0}e^F=\tfrac12\mathbb E_{Mp_0}F^2+O(n^{-2}).
\end{equation*}
Using \eqref{corr} and \eqref{var}, we obtain
\begin{align*}
 2nI\ge{}&-\mathbb E_M(uc)-\tfrac14\mathbb E_Mu^2-O(n^{-1})\\
 &-C\left(\sqrt{D_0}+RD_0+R^2D_0/n
             +\sqrt{\mathcal R/n}+\mathcal R/\sqrt n+RD\right).
\end{align*}
Combining this with \eqref{leg} in $n$ times \eqref{radc} cancels the unknown conditional scale $c$. The remaining error terms can be absorbed by $nD+nD_0+\mathcal R$: for example, $C\sqrt{D_0}\le nD_0/4+C'/n$ and $C\sqrt{\mathcal R/n}\le\mathcal R/4+C'/n$. The coefficients of the other terms are $o(n)$ for $D,D_0$ and $o(1)$ for $\mathcal R$. By \eqref{objec} we conclude that
\begin{equation}\label{clos}
 n\Delta\ge1/6-O(n^{-1}) .
\end{equation}
All constants in this argument are independent of the near extremizers. By \eqref{lap}, $\log(U_n/L_n)=1/(4n^2)+O(n^{-3})$. Using \eqref{clos} and the approximation of the sharp quotient specified above yields the upper bound $\log(\alpha_n^\sharp/L_n)\le1/(12n^2)+O(n^{-3})$. The trial estimate \eqref{trial} proves the reverse estimate, completing the proof of \eqref{aasym}.

This proves that the variational value in \eqref{hlim} is the actual leading deficit, not just the outcome of a formal Gaussian reduction. Our bounded entropy tests did not assume globally bounded second moments of the unknown conditional scales. In fact one can keep positive fractions of $nD+nD_0+\mathcal R$ in \eqref{clos}, showing that for tests whose logarithmic quotient error is $O(n^{-3})$, $D=O(n^{-2})$, $D_0=O(n^{-2})$, and $\mathcal R=O(n^{-1})$. From \eqref{remsc} and the definition of $d_u$, $n\log s_\lambda-(1/3+Y^2/12)$ tends to zero in frequency probability. This is a necessary structure for asymptotic extremizers, not a finite dimensional symmetry theorem for extremal functions.

The same transport inequality also yields a strictly improved bound at each fixed dimension, without any asymptotic assumption. In \eqref{radc} take $\eta=1$ as before and let
\begin{align*}
 m_n(x)&:=\mathcal J_n^{-1}(1+\sqrt{1+x^2})^n e^{-n\sqrt{1+x^2}},\\
 a_n&:=\frac{\Gamma(n+i\sqrt n)}{\Gamma(n)},\qquad
 \kappa_n:=\frac1{2(1+8en/(2n-1)+2e\max(n,2)/n)} .
\end{align*}
Then
\begin{align}\label{Wnmag}
 \mathcal W_n&:=\iint_{\mathbb R^2}m_n(x)m_n(y)
 e^{-4\kappa_n|a_n|^2(1-\cos(\sqrt n\log(s(x)/s(y))))}\,dx\,dy,\notag\\
 \alpha_n^\sharp&\le U_n\mathcal W_n^{1/(2q)}<U_n .
\end{align}
In fact the expectation of $e^{i\sqrt n\log |w|^2}$ under a Gaussian of precision $s$ is $a_n s^{-i\sqrt n}$. The modulus satisfies
$|a_n|^2=\pi\sqrt n\,\prod_{j=1}^{n-1}(1+n/j^2)/\sinh(\pi\sqrt n)$.
Let $m_\lambda$ be this observable averaged under $p_\lambda$, $m$ its mixture average, and $z_\lambda:=a_n s(\lambda)^{-i\sqrt n}$. From \eqref{trans} and $|e^{iku}-1|^2\le \max(2e k^2,4e)\Phi(e^u)$ we get
\begin{equation*}
 |m_\lambda-a_n s_\lambda^{-i\sqrt n}|^2\le \frac{8en}{2n-1}D_\lambda,\quad
 |a_n s_\lambda^{-i\sqrt n}-z_\lambda|^2\le2e\max(n,2)\Phi(t_\lambda).
\end{equation*}
Also $|m_\lambda-m|^2\le2D(p_\lambda\|p_0)$ by Pinsker's inequality. The weighted triangle inequality and the variance identity give
$\iint |z_\lambda-z_\gamma|^2M_\lambda M_\gamma\,d\lambda d\gamma\le\kappa_n^{-1}(D_0+2I+n\mathbb E_M\Phi(t_\lambda))$.
Applying Gibbs duality on the product frequency measure to \eqref{radc} (whose entropy term is half the product relative entropy) proves \eqref{Wnmag}. Strictness follows because $s(x)$ is strictly increasing in $|x|$ and the product density is continuous and positive. Thus the upper estimate can be improved by an explicit observable of the horizontal radius, even in a fixed dimension.

\subsection{Existence, regularity, and geometry of Haar extremizers}

We next prove the compactness and tail assertions of Theorem~\ref{amain}. These properties describe the original extremal functions, rather than the relaxed Fourier problem.

Normalize a nonnegative extremizing sequence to satisfy $\|f_j\|_2^2=\mathcal E(f_j)=1$ by multiplication and homogeneous dilation. Then $S(f_j)\to q\log\alpha_n^\sharp$. Apply the concentration compactness principle of Lions \cite{Lio84} to the probability densities $f_j^2$. We recall the relevant exclusion arguments on the group. If the mass vanishes on every fixed CC ball, use a covering by unit CC balls with bounded overlap of their dilates, local cutoffs, and \eqref{FS} to obtain
\begin{equation*}
 \int |f_j|^{2+4/Q}
 \lesssim\left(\sup_g\int_{B_2(g)}f_j^2\right)^{2/Q}
                  (\|f_j\|_2^2+\mathcal E(f_j))\longrightarrow0 .
\end{equation*}
Such a covering follows by choosing a maximal separated set and using volume doubling. The local estimate follows from H\"older between $2$ and $2Q/(Q-2)$. Jensen's inequality for the probability $f_j^2dg$ now gives $S(f_j)\to-\infty$, a contradiction.

If the mass splits into two nonzero parts, the concentration function permits a subsequence, centers and radii $R_j\to\infty$ such that the masses in $B_{R_j}$ and outside $B_{2R_j}$ tend to $m$ and $1-m$ for $0<m<1$, with vanishing mass on the intervening annulus. The standard concentration function argument uses only the triangle inequality, left translation and the exhaustion by balls: select radii where the limiting concentration is close to its value at infinity, then use a diagonal subsequence. Take a partition $\chi_j^2+\psi_j^2=1$ with horizontal gradients $O(1/R_j)$ on that annulus. For $u_j=\chi_j f_j$, $v_j=\psi_j f_j$, write $m_j=\|u_j\|_2^2$. The IMS identity gives $\mathcal E(u_j)+\mathcal E(v_j)=1+o(1)$. Entropy splitting has error at most $\log2$ times the annular mass. Applying the sharp inequality to the two normalized parts, and using concavity of the logarithm, yields
\begin{equation*}
 S(f_j)\le q\log(\alpha_n^\sharp(1+o(1)))+
       m_j\log m_j+(1-m_j)\log(1-m_j)+o(1).
\end{equation*}
The strictly negative limit of the mixing term contradicts extremality. Thus the masses are tight up to left translation. More precisely one may choose centers of balls of a fixed radius that contain more than half the mass. The concentration function tending to one and the intersection of any two balls whose masses sum to more than one then prove tightness about these centers.

Local horizontal Rellich compactness (from the Sobolev and translation estimates on homogeneous groups, see Folland and Stein \cite{FS82}) gives strong $L^2(dg)$ convergence after these translations and passage to a subsequence. Let $u$ be the limit. Then $\|u\|_2=1$ and $\mathcal E(u)\le1$. The positive entropy parts converge: on bounded amplitudes use strong $L^2$, and the large amplitude tails are uniformly integrable by \eqref{FS}. The negative parts satisfy Fatou's inequality. Hence $S(u)\ge q\log\alpha_n^\sharp$. The sharp inequality forces $\mathcal E(u)=1$ and equality in entropy. Weak convergence of the horizontal gradients becomes strong because their norms converge. This proves attainment and compactness.

Differentiate the scale invariant logarithmic quotient at $u$ under the mass constraint (energy is one at $u$, not constrained during the variation). For a compactly supported variation $\varphi$, differentiating at $\epsilon=0$ along $(u+\epsilon\varphi)/\|u+\epsilon\varphi\|_2$ gives
\[
 q\int\Gamma(u,\varphi)\,dg
 =\int u\log u^2\,\varphi\,dg+(q-S(u))\int u\varphi\,dg.
\]
The logarithmic derivative is continuous at zero; the local Sobolev bound justifies differentiation. Hence the weak equation is
\begin{equation}\label{ELa}
 -\Delta_H u=a u\log u^2+b u,\qquad a:=1/q,\quad b:=1-\log\alpha_n^\sharp .
\end{equation}
Here $u\log u^2$ is defined continuously at zero. Here $b=(q-S(u))/q$ since $S(u)=q\log\alpha_n^\sharp$. One can test the equation by $u$ using cutoffs since $u^2\log u^2$ is integrable.

We give the positivity argument because the derivative of $s\log s$ is not bounded near zero. Let $F(s):=-a s\log s^2-b s$ for $s\ge0$. For $0<\epsilon<1/Q$, $|F(s)|\lesssim_\epsilon s^{1-\epsilon}+s^{1+\epsilon}$. The local subelliptic $L^p$ estimates of Rothschild and Stein \cite{RS76}, together with the Sobolev embedding on the group, yield continuity of $u$ by iteration. If $u\in L^r_{\rm loc}$, then $F(u)\in L^{r/(1+\epsilon)}_{\rm loc}$; the second order horizontal estimate improves the reciprocal exponent to $(1+\epsilon)/r-2/Q$ until the Morrey range is reached. At a critical exponent use any finite slightly smaller target exponent. Each improvement before that range decreases the reciprocal exponent by at least $1/Q$. Starting at $r=2$ gives a locally H\"older representative. The same local estimates give a uniform local H\"older bound as the ball is translated, because the coefficients are left invariant and the global $L^2$ mass is one. In particular $u(g)\to0$ as $d(g)\to\infty$: otherwise disjoint balls of a fixed radius would contain uniformly positive mass.

The same concavity argument proves positivity and a quantitative lower estimate. In fact $F(s)=-a s\log s^2-bs$, extended continuously at zero, is concave on $[0,\infty)$. For a fixed $g$, set $v(t)=P_tu(g)$. Strict positivity of $p_t$ gives $v(t)>0$ for $t>0$, since $u\ge0$ has mass one. Testing the weak equation against the translated heat kernel gives $v'(t)=P_tF(u)(g)$. This testing can first be performed with compact cutoffs and then without them by the heat kernel derivative bounds in \cite{Eld09,Li10}; indeed $F(u)\in L^{2/(1-\epsilon)}+L^{2/(1+\epsilon)}$, and the kernel and its horizontal derivatives belong to the corresponding dual spaces for time in compact subintervals of $(0,\infty)$. Jensen's inequality implies $v'(t)\le F(v(t))$. Therefore
\[
 \frac{d}{dt}\log v(t)\le-2a\log v(t)-b.
\]
Integrating from $s$ to $t$ for $0<s<t$ and letting $s\downarrow0$ using continuity and the heat kernel approximate identity proves
\begin{equation}\label{jens}
 u(g)\ge
     (P_tu(g))^{e^{2at}}\exp\left(\frac b{2a}(e^{2at}-1)\right)>0,
 \qquad t>0 .
\end{equation}
In this form the estimate does not presuppose positivity of $u$ at the starting point. Once positivity is established, the nonlinearity in \eqref{ELa} is smooth on compact sets, and subelliptic regularity gives $u\in C^\infty$. For a real extremizer its modulus is again an extremizer; its sign is constant by horizontal connectedness (use the horizontal Sobolev chain rule locally where the modulus is bounded away from zero). The analogous statement for complex functions is constant phase.

Here is a sharp consequence of \eqref{ELa} at infinity. Denote by $D(g):=\int d(gh)\chi(h)dh$ the right smoothing of the distance with any nonnegative compactly supported smooth probability kernel $\chi$. The triangle inequality gives $D=d+O(1)$, and differentiation after moving derivatives onto $\chi$ gives $|\Delta_H D|\lesssim1$: the differentiated kernels have zero integral, so $d(gh)$ can be replaced by $d(gh)-d(g)$ in this calculation and the difference is bounded by $d(h)$. To get the gradient with the sharp coefficient, note from the geodesic relation in Section~\ref{flux} that
\begin{equation*}
 \partial_z d=2\beta/d,\qquad |\beta|<\pi
\end{equation*}
away from the center axis, with the same upper bound on the absolute weak derivative off the origin. This follows by differentiating $d^2=r^2\beta^2/\sin^2\beta$ and $4z/r^2=(\beta-\sin\beta\cos\beta)/\sin^2\beta$. The distance has $|\nabla_H d|\le1$ almost everywhere by its metric definition. In the derivative of $d(g\exp(tX)h)$, conjugation by $h$ adds only a bounded central derivative when $h$ lies in a fixed compact set. Thus
\begin{equation*}
 |\nabla_H D(g)|\le 1+O(1/d(g)),\qquad d(g)\to\infty .
\end{equation*}

Write \eqref{ELa} as $\Delta_Hu=F(u)=-2a u\log u-bu$. For $0<c<a/2$ choose $\epsilon>0$ with $4c^2(1+\epsilon)^2<2ac$. On $D>R$ for large $R$, the barrier $v(g)=m e^{-c(D(g)-R)^2}$ satisfies
\begin{equation*}
 \Delta_Hv/v\le4c^2(1+\epsilon)^2(D-R)^2+2c\|\Delta_HD\|_\infty(D-R),
 \qquad F(v)/v=-2a\log m-b+2ac(D-R)^2 .
\end{equation*}
Choosing $m$ sufficiently small makes $F$ increasing on $[0,m]$ and ensures $\Delta_Hv\le F(v)$. Increasing $R$ makes $u\le m$ in the exterior. At the boundary $D=R$ one has $u\le v$, and both tend to zero at infinity. At a positive maximum of $u-v$ in the exterior, the inequality
$\Delta_H(u-v)\ge F(u)-F(v)>0$ would contradict the second derivative condition at a maximum. Thus $u\le v$, proving $\liminf(-\log u)/d^2\ge a/2$.

For the reverse inequality, take logarithms in \eqref{jens}. The lower heat kernel estimate in Lemma~\ref{kenv}, scaled to time $t$, implies $p_t(h)\ge c_{t,\lambda}e^{-\lambda d(h)^2}$ for every $\lambda>1/(4t)$. Integrating the heat evolution over a fixed compact ball on which $u>0$, \eqref{jens} gives a finite $\gamma:=\limsup_{d(g)\to\infty}(-\log u(g))/d(g)^2$. Let $C>\gamma$; then $u(h)\ge c_0e^{-C d(h)^2}$ globally. For $g$ at distance $r$, choose $y$ at fraction $s\in[0,1]$ of a minimizing geodesic from $o$ to $g$. Every $h\in B_1(y)$ has $d(h)\le sr+1$, $d(g^{-1}h)\le(1-s)r+1$. Therefore
\begin{equation*}
 \log P_tu(g)\ge -[Cs^2+\lambda(1-s)^2]r^2-O(r+1).
\end{equation*}
Optimize in $s$ and use \eqref{jens} to get $\gamma\le e^{2at}C\lambda/(C+\lambda)$. Taking $C\downarrow\gamma$, $\lambda\downarrow1/(4t)$ and recalling that $\gamma\ge a/2>0$, we infer $\gamma\le(e^{2at}-1)/(4t)$. Letting $t\downarrow0$ proves \eqref{atail}. This proof gives convergence along all directions, including the center axis.

We record two geometric consequences. For $z\ne0$ take any maximum point $w_z$ of $w\mapsto u(w,z)$. Dilations and \eqref{atail} show that the function
$-\log u(\sqrt{|z|}\xi,z)/|z|$ converges locally uniformly in $\xi$ to $d(\xi,\operatorname{sgn}z)^2/(2q)$. The maximizing points have bounded scaled radii because $d(w,z)\ge |w|$. At $z=1$, the geodesic formula gives $d^2=4\beta^2/(\beta-\sin\beta\cos\beta)$, whose unique minimizing parameter is $\beta=\pi/2$ (the derivative has the sign of $\cos\beta(\beta\cos\beta-\sin\beta)$). Its minimum is $2\pi$ and the corresponding squared horizontal radius is $8/\pi$. It follows that
\begin{equation}\label{ring}
 \frac{|w_z|}{\sqrt{|z|}}\longrightarrow\sqrt{8/\pi},\qquad
 \log\max_w u(w,z)=-\pi|z|/q+o(|z|).
\end{equation}
On the axis, instead, $\log u(0,z)=-2\pi |z|/q+o(|z|)$. Furthermore, if $R_t:=\sqrt{2q|\log t|}$, then for every $\epsilon>0$ and small $t>0$,
\begin{equation*}
 B_{(1-\epsilon)R_t}\subset\{u>t\}\subset B_{(1+\epsilon)R_t}.
\end{equation*}
The scaled low superlevel sets thus converge to the CC unit ball in measure and in Hausdorff distance after taking closures. These are tail properties, not exact radial symmetry.

Several natural candidates for the exact extremal shape are ruled out by the same equation. If $u(w,z)=A(w)B(z)$, restricting \eqref{ELa} at $w=0$ forces $B$ to be constant, contradicting square integrability. If $u=\varphi((r^4+16z^2)^{1/4})$, then the horizontal Laplacian equals zero at the nonzero axis, since for the homogeneous gauge $N=(r^4+16z^2)^{1/4}$ one has
$\Delta_H\varphi(N)=(r^2/N^2)(\varphi''(N)+(Q-1)\varphi'(N)/N)$. Equation \eqref{ELa} again forces constancy. For $u=\varphi(d)$, the expansion at $r=0$ for fixed $z>0$ is $d(w,z)=2\sqrt{\pi z}-r+O(r^2)$, by the same geodesic formulas. Smoothness at the axis forces $\varphi'$ to vanish at every positive radius. Finally, if $u$ happens to be $U(n)$ invariant, then writing $u=v(|w|^2,z)$ in \eqref{ELa} gives
\begin{equation*}
 -4n v_s(0,z)=v(0,z)(a\log v(0,z)^2+b).
\end{equation*}
For large $|z|$, $v_s(0,z)>0$. Thus horizontal radial monotonicity, even conditional on full horizontal rotational symmetry, is not possible. These observations leave open the uniqueness and exact geometric profile of the positive extremizers.

We finish the attainment argument by proving the ground state representation \eqref{amas}. The associated scaled positive extremizer
$U(g):=e^{qb/2}u(\delta_{\sqrt q}g)$ satisfies
$-\Delta_H U=U\log U^2$, with
\begin{equation*}
 M:=\int U^2dg=(e/(q\alpha_n^\sharp))^q,\qquad \mathcal E(U)=qM.
\end{equation*}
The equation and mass identities follow from \eqref{ELa} and dilation. In addition, $\mathcal E(U)=S(U)$ by the normalization of $u$. Conversely each solution in the class defining $M_n^\star$, of mass $M$, has quotient $e/(qM^{1/q})$ after mass normalization. By \eqref{alsi} this is at most $\alpha_n^\sharp$, so $M\ge(e/(q\alpha_n^\sharp))^q$. Equality holds for the displayed scaled extremizer, proving \eqref{amas}. The explicit approximation formulas do not require solving this equation.

\subsection{A compact CR sphere representation}\label{sphr}

The Cayley transformation gives a compact evaluation that retains the nonlocal entropy contribution from the mass weight. To specify the formula, we first describe the spherical quadratic form and the coefficient moment.

For the compact representation take the unit sphere $S^{2n+1}\subset\mathbb C^q$, with probability area measure $d\sigma$, and write $\boldsymbol\zeta=(\zeta_1,\ldots,\zeta_q)$, $\tau:=|1+\zeta_q|$, $\mathsf v_n:=\pi^q/n!$. Let $\Pi_{j,k}$ be the orthogonal projection onto the restrictions of harmonic polynomials of complex bidegree $(j,k)$. Write
\begin{equation}\label{cren}
 \mathcal E_b(u):=\sum_{j,k\ge0}(2j+n)(2k+n)\|\Pi_{j,k}u\|_{L^2(\sigma)}^2 .
\end{equation}
For a smooth function $v$ with $\|v\|_{L^2(\sigma)}=1$, define the spherical quotient
\begin{equation}\label{rsph}
 \mathcal R(v):=
 \frac{\exp\!\left(q^{-1}\int |v|^2\log|v|^2d\sigma+
                         2\int |v|^2\log\tau\,d\sigma\right)}
      {\mathcal E_b((1+\zeta_q)v)}.
\end{equation}
For $d\ge1$, choose an orthonormal basis $\phi_{d,1},\ldots,\phi_{d,N_d}$ of the spherical polynomials of degree at most $d$, and put
$v_c:=\sum_i c_i\phi_{d,i}$, $R_d(c):=\mathcal R(v_c)$ for $c\in S^{2N_d-1}$ in complex coefficient space. One may choose the basis by Gram--Schmidt from the ordered coordinate monomials restricted to the sphere, discarding zero remainders. We use $d\sigma_c$ for spherical probability measure on this coefficient sphere and the following explicit exponents:
\begin{align*}
 B_d^{\rm S}&:=4(n+2d+2)^2,\\
 \Lambda_d&:=10(1+N_d)/q+4N_d(n/2+\log2)+8N_d B_d^{\rm S}/n,\\
 \varepsilon_d&:=1/(d(1+\Lambda_d)),\qquad
 \kappa_d:=\lceil 2dN_d\log(8/\varepsilon_d)\rceil.
\end{align*}
\begin{proposition}\label{crth}
With the preceding definitions,
\begin{align}
 \alpha_n^\sharp&=\mathsf v_n^{-1/q}
        \sup_{d\ge1,\ c\in S^{2N_d-1}}R_d(c),\notag\\
 &=\mathsf v_n^{-1/q}
       \lim_{d\to\infty}\left(\int_{S^{2N_d-1}}
                 R_d(c)^{\kappa_d}d\sigma_c\right)^{1/\kappa_d}.\label{crex}
\end{align}
\end{proposition}

The standard Cayley transformation, in our coordinates $w\in\mathbb C^n$, is
\begin{equation}\label{cay}
 \boldsymbol\zeta=\mathcal C(w,z):=\left(\frac{2w}{D_0},\frac{2-D_0}{D_0}\right)
           \in S^{2n+1},\qquad D_0:=1+|w|^2+4iz .
\end{equation}
With the spherical notation above, $\tau=2/|D_0|$ under the Cayley map. The standard horizontal gradient on the CR sphere, denoted by $\nabla_b$, uses the round metric on the tangent subspace orthogonal to $i\boldsymbol\zeta$. Direct computation gives
\begin{equation}\label{conft}
 dg=\mathsf v_n\tau^{-2q}d\sigma,\qquad
 |\nabla_H(F\circ\mathcal C)|^2=\tau^2(|\nabla_b F|^2\circ\mathcal C).
\end{equation}
Indeed, for a horizontal tangent $dw=h$, $dz=\operatorname{Im}(\overline w\cdot h)/2$, one has $dD_0=2\overline w\cdot h$ and the spherical tangent has Hermitian product zero with $\boldsymbol\zeta$ and squared length $\tau^2|h|^2$. For general differentials the contact form pulls back to $-2\tau^2(dz-\operatorname{Im}(\overline w\cdot dw)/2)$, so the surface area Jacobian is $2\tau^{2q}$. The sphere area is $2\mathsf v_n$. These conventions agree with the conformal analysis of Frank and Lieb \cite{FL12} after rescaling the central variable.

For $A=(1+r^2)^2+16z^2$ one has $|\nabla_H A|^2=16r^2A$, $\Delta_H A=8n+8(n+2)r^2$, giving $-\Delta_H\tau^n=n^2\tau^{n+2}$. The ground state transformation and \eqref{conft} consequently yield
\begin{equation*}
 \mathcal E(\tau^n u\circ\mathcal C)=\mathsf v_n\int(|\nabla_bu|^2+n^2|u|^2)d\sigma .
\end{equation*}
The transformation by $\tau^n$ alone does not make the mass on the sphere uniform. To remove the mass singularity at the south pole, take $\|v\|_{L^2(\sigma)}=1$ and set
$f=\mathsf v_n^{-1/2}\tau^n[(1+\zeta_q)v]\circ\mathcal C$. Temporarily allow complex functions, interpreting the mass and entropy with $|f|^2$. This does not change the Haar sharp constant by the modulus inequality for the horizontal energy. The mass is exactly one. The spherical Laplacian and the Hopf derivative have eigenvalues $-(j+k)(j+k+2n)$ and $i(j-k)$ on the range of $\Pi_{j,k}$, respectively. Hence the conformal horizontal energy is precisely \eqref{cren}. By \eqref{conft}, the ground state transformation and the mass identity give
\begin{equation}\label{crra}
 \frac{e^{S(f)/q}}{\mathcal E(f)}
   =\mathsf v_n^{-1/q}\mathcal R(v),
\end{equation}
where $\mathcal R(v)$ is the spherical quotient in \eqref{rsph}.
For smooth $v$ the mass and energy are finite; the factor $1+\zeta_q$ cancels the singular mass and $|\nabla_H\log\tau|=r\tau$ is bounded. The ground state identity may be justified by cutoffs at infinity. The last spherical complex coordinate has marginal density $n(1-|s|^2)^{n-1}/\pi$ on the unit disk. Thus $\sigma(\tau<\epsilon)\le n\epsilon^2$ and $\int |\log\tau|d\sigma\le n/2+\log2$. Conversely a smooth compactly supported $f$ pulls back to a smooth $v$ that vanishes near the south pole. The density of spherical polynomials in $C^1$ for smooth spherical functions, together with the logarithmic integrability just noted, proves that the supremum of the quotient in \eqref{crra} over spherical polynomials equals $\alpha_n^\sharp$.

To pass from the supremum over spherical polynomials to the moment in \eqref{crex}, use the coefficient sphere and the data preceding Proposition~\ref{crth}.
Indeed, the diagonal of the reproducing kernel is constant, so $\sum_i|\phi_{d,i}|^2=N_d$. Taking $\epsilon=(2nN_d)^{-1/2}$, $\int_{\tau<\epsilon}|v_c|^2\le1/2$, giving $\mathcal E_b((1+\zeta_q)v_c)\ge n/(4N_d)$. Its largest eigenvalue as a coefficient quadratic form is at most $B_d^{\rm S}$ by \eqref{cren} and degree at most $d+1$. The derivative bound $|(s^2\log s^2)'|\le10(1+s^2)$ for $s\ge0$, logarithmic integrability, and these energy bounds show that $\log R_d$ is $\Lambda_d$-Lipschitz on the coefficient sphere. Every Euclidean spherical cap of radius $\varepsilon_d\le1$ about a maximum point in real dimension $2N_d$ has probability at least $(\varepsilon_d/8)^{2N_d}$, by integrating the polar angle over $[\varepsilon_d/4,\varepsilon_d/2]$ and using $\sin t\ge2t/\pi$ there. The logarithmic loss in the quotient on that cap is at most $\Lambda_d\varepsilon_d\le1/d$. With the power $\kappa_d$ chosen above, the moment in \eqref{crex} lies between $e^{-2/d}\max R_d$ and $\max R_d$. Density proves the equality in the limit. This is a compact spectral expression in which all energy multipliers are explicitly known. It should not be confused with the conformal limiting inequalities of Frank and Lieb \cite{FL12}: the entropy here is coupled to the local quadratic energy and a nonconstant logarithmic weight. Nor does the finite sphere moment estimate control the outer degree truncation; for the latter we provide a different formula with a global error bound in Section~\ref{appx}.

\section{Logarithmic Sobolev and Poincar\'e inequalities for the heat kernel}\label{heat}

For probability measure $\mu$, the principal difficulty is that constants have zero energy. They can be approached by extremizing sequences of the logarithmic Sobolev quotient. We first develop a uniform entropy decomposition that includes this limit. We then use it to separate the compactness issue from the computation of the sharp spectral gap.

\subsection{Defective inequalities and compactness}

The standard implication from gradient estimates to the heat kernel logarithmic Sobolev inequality (cf. \cite[(2.17)]{ACG24}) gives, in our time convention,
\begin{align*}
 \operatorname{Ent}_{\mu_t}(f^2)
 &=\int_0^t P_s\left(\frac{|\nabla_H P_{t-s}(f^2)|^2}{P_{t-s}(f^2)}\right)(o)\,ds\\
 &\le4(C_n^\sharp)^2\,t\mathcal E_{\mu_t}(f).
\end{align*}
The equality is obtained by differentiating $P_s((P_{t-s}f^2)\log(P_{t-s}f^2))$; for the bound apply Cauchy--Schwarz after \eqref{grad}. These calculations are first performed on $f^2+\epsilon$, then $\epsilon\downarrow0$. By linearizing at a constant along bounded mean zero form tests (then approximating an arbitrary form test), $\omega_n^\sharp\ge2\mathcal P_n^\sharp$. We first establish a strict lower bound, which will also identify the necessary gap for the entropy compactness argument.

\begin{lemma}\label{strp}
For every $n\ge1$, $\mathcal P_n^\sharp>2+1/n$.
\end{lemma}

\begin{proof}
In this proof set $x=x_1$, $y=y_1$, $R=|w|^2$; by the conditional transform, every polynomial used below is a legitimate form test by cutoff.
The strict bound for all $n$ is already detected by a four-dimensional trial space using only the central conditional second moment. Put
\[
 \mathbf b=(x,yz,yzR,yzR^2),\qquad
 M=(\mu(b_i b_j))_{i,j=0}^3,\quad K=(\mu\Gamma(b_i,b_j))_{i,j=0}^3 .
\]
Each polynomial has mean zero. Let $m_j:=\mu(R^j)=4^j(n)_j$ (where $(n)_j=n(n+1)\cdots(n+j-1)$ and $(n)_0=1$) and $c(R):=(n+R/2)/3$. Since $\mu(z^2\mid w)=c(R)$ and $\mu(y^2\mid R)=R/(2n)$, the entries are particularly simple. For $0\le i,j\le2$,
\begin{align*}
 &M_{00}=2,\quad K_{00}=1,\qquad M_{0,i+1}=0,\quad K_{0,i+1}=-m_{i+1}/(4n),\\
 &M_{i+1,j+1}=\frac{\mu(c(R)R^{i+j+1})}{2n},\\
 &K_{i+1,j+1}=\left(1+\frac{i+j+2ij}{n}\right)
             \mu(c(R)R^{i+j})+\frac{m_{i+j+2}}{8n}.
\end{align*}
For the last identity, differentiate $yR^i$ horizontally in $w$; the cross terms between the Euclidean and central parts integrate to zero by conditional evenness. In particular every entry uses just $m_j$ and the linear polynomial $c$. These formulas give
\begin{align}
 \det((2n+1)K-nM)&=-\frac{8192(n+1)^2(n+2)}{27}\,P(n),\label{pdet}\\
 P(n)&=864n^5+5548n^4+6701n^3+2511n^2+28n-92.\notag
\end{align}
Here $P(n)>0$ for all $n\ge1$, since already $864n^5>92$. The symmetric matrix in \eqref{pdet} consequently has a negative direction. Its coefficients give a nonzero mean zero test with $(2n+1)\mathcal E_\mu(f)<n\mu(f^2)$, so $\mathcal P_n^\sharp>2+1/n$. A single argument therefore covers the three-dimensional group as well.

\end{proof}

In particular $\omega_n^\sharp>4+2/n$. Set
\begin{equation*}
 \overline\omega:=4\overline C_n^2,\qquad B:=\overline\omega/2,\qquad
 \theta_n:=4+1/n,\quad \theta_0:=4+1/(2n),\quad
 \epsilon_0:=1-\theta_0/\theta_n=1/(8n+2).
\end{equation*}
We have $\theta_n<\omega_n^\sharp$.

We need an explicit defective inequality with coefficient $\theta_n$. Let $\xi:=\log p$ and
\begin{align}
 W&:=\xi+\tfrac{\theta_0}{2}\frac{\Delta_H p}{p}
                           -\tfrac{\theta_0}{4}|\nabla_H\xi|^2,\qquad
 Z:=\int e^{-W/\epsilon_0}\,d\mu,\notag\\
 \eta&:=\max\left\{0,\frac{q\log(q S_n/(e\theta_0))+\epsilon_0\log Z}
                                      {1-\epsilon_0}\right\}.\label{eta}
\end{align}
The bound from below for $W$ when $\theta_0>4$ is precisely the estimate of Antonelli, Calzi, and Gordina \cite[Lemma~3.2 and (3.6)]{ACG24}, so $0<Z<\infty$. For mass one $f$, put $v=f\sqrt p$. Integration by parts gives
\begin{equation*}
 \mathcal E(v)=\mathcal E_\mu(f)-
          \int f^2\left(\tfrac12\Delta_H\xi+\tfrac14|\nabla_H\xi|^2\right)d\mu .
\end{equation*}
The Haar inequality with the Sobolev constant $S_n$, and the tangent line to the logarithm at $q/\theta_0$, yield
\begin{equation*}
 \operatorname{Ent}_\mu(f^2)\le\theta_0\mathcal E_\mu(f)
            +q\log(qS_n/(e\theta_0))-\int Wf^2d\mu .
\end{equation*}
Gibbs duality bounds the last term by $\epsilon_0\operatorname{Ent}_\mu(f^2)+\epsilon_0\log Z$. Rescaling the mass gives
\begin{equation}\label{dlsi}
 \operatorname{Ent}_\mu(f^2)\le\theta_n\mathcal E_\mu(f)+\eta\|f\|_{L^2(\mu)}^2.
\end{equation}
The calculation extends from compactly supported smooth functions by the closed form and entropy lower semicontinuity. In contrast to the minimum of $W$ in the usual ground state argument, \eqref{eta} is an explicit kernel integral. Moreover, heat kernel scaling gives $\Delta_H p/p=-q-r\xi_r/2-z\xi_z$ and $|\nabla_H\xi|^2=\xi_r^2+r^2\xi_z^2/4$, so $Z$ needs only a two dimensional radial integral with first derivatives.

For a nonconstant test $f$, normalize by its energy and write $f/\sqrt{\mathcal E_\mu(f)}=a+g$, where $\mu g=0$, $\mathcal E_\mu(g)=1$, and $\mu g^2\le B$. By changing the overall sign suppose $a\ge0$. By homogeneity and linearization at constants, $\omega_n^\sharp$ is the supremum of $\mathcal S_a(g)$ over these normalized directions and $0\le a\le\infty$. This proves the supremum identity in \eqref{wlim}; attainment in the compactified class will follow from the compactness argument below. Define
\begin{equation*}
 \Phi_a(x):=x^2\log(x^2/(1+a^2)),\qquad
 J_a(t):=\Phi_a(a+t)-\Phi_a(a)-\Phi_a'(a)t .
\end{equation*}
For any real $v$ of finite energy put $b=\mu v$, $c=\mu v^2$ and $M=a^2+2ab+c$. Then
\begin{equation}\label{Jid}
 \operatorname{Ent}_\mu((a+v)^2)=\mu J_a(v)-H_a(b,c),\qquad
 H_a(b,c):=M\log\frac M{1+a^2}-\Phi_a(a)-\Phi_a'(a)b .
\end{equation}
All functions are defined continuously at zero. The subtraction in \eqref{Jid} is essential for estimates uniform in arbitrarily large $a$.

\begin{lemma}\label{scal}
Let $0\le\chi\le1$, $\psi=(1-\chi^2)^{1/2}$. For $a\ge0$ and $t\in\mathbb R$,
\begin{equation}\label{Jcut}
 J_a(t)-J_a(\chi t)\le(\psi t)^2\log_+(\psi t)^2+6t^2 1_{\chi<1}.
\end{equation}
For $0<\gamma<1$,
\begin{equation}\label{Jder}
 |J_a'(t)|\le C_\gamma(|t|^{1-\gamma}+|t|^{1+\gamma}),\qquad C_\gamma:=1000(1+\gamma^{-1}).
\end{equation}
On $b^2\le c\le B_0$, $b'^2\le c'\le B_0$, writing $r_0=|b-b'|+|c-c'|$, one has
\begin{equation}\label{Hmod}
 |H_a(b,c)-H_a(b',c')|\le h_{B_0}(r_0):=C_{B_0}(\sqrt{r_0}+r_0),
\end{equation}
where one may take $A_0=4\sqrt{B_0}+2$, $U_0=(A_0+\sqrt{B_0})^2$, and $C_{B_0}=100(1+B_0+A_0+U_0)^3$. All estimates are uniform in $a$.
\end{lemma}

\begin{proof}
The second derivative $\Phi_a''(x)=6+2\log(x^2/(1+a^2))$ has only a locally integrable logarithmic singularity. On the line between $a$ and $a+t$ its upper bound is $6+4\log(1+|t|)$. Integrating $t J_a'(s t)$ for $s$ between $\chi$ and one gives the bound $(1-\chi^2)t^2(3+2\log(1+|t|))$. Since $2\log(1+|t|)\le\log_+t^2+2\log2$ and $\psi^2\log(1/\psi^2)\le1/e$, this proves \eqref{Jcut}. For \eqref{Jder}, if $a\ge2|t|$ and $a\ge1$ then $\Phi_a''$ is uniformly bounded on the interval. If $2|t|\le a<1$, its absolute value there is bounded by a constant plus $4|\log(2|t|)|$. For $a<2|t|$ use the formula $\Phi_a'(x)=2x(\log x^2-\log(1+a^2)+1)$ on $|x|\le3|t|$. In all cases $|\log s|\le(s^\gamma+s^{-\gamma})/\gamma$ for $s>0$ gives the stated constant.

For $a\ge A_0$ the ratio $M/a^2$ is between $9/16$ and $25/16$. On the convex feasible region the derivatives of $H_a$ are
$\partial_bH_a=2a\log(M/a^2)$ and $\partial_c H_a=1+\log(M/(1+a^2))$. These are uniformly bounded since $|M/a^2-1|\le2\sqrt{B_0}/a+B_0/a^2$. For $a\le A_0$, one has $0\le M\le U_0$, $|M-M'|\le(2A_0+1)r_0$, and $x\log x$ on $[0,U_0]$ has modulus at most $(4+\log_+U_0)(\sqrt{|d|}+|d|)$ for increment $d$, by integration of $1+\log x$. The other terms of $H_a$ have bounded linear coefficients on this bounded range. These estimates prove \eqref{Hmod}.
\end{proof}

For an integer $R\ge1$ let
\begin{align*}
 \vartheta_R&:=\tfrac\pi2\min(1,(\max_i(|w_i|/R,|z|/R^2)-1)_+),\\
 \chi_R&:=\cos\vartheta_R,\qquad \psi_R:=\sin\vartheta_R .
\end{align*}
This choice of cutoff is used only in the entropy sections; it has $\chi_R=1$ on $D_R$ and support in $[-2R,2R]^{2n}\times[-2R^2,2R^2]$. Since $|\nabla_H\vartheta_R|^2\le K/R^2$ with $K=\pi^2 n/2$, the IMS identity gives
\begin{equation}\label{ims}
 \mathcal E_\mu(\chi_R g)+\mathcal E_\mu(\psi_Rg)
 \le B_E(R):=1+KB/R^2 .
\end{equation}
Using \eqref{dlsi}, we have $\mu(g^2\log_+g^2)\le S_*:=\theta_n+\eta B+B\log_+B+1/e$. Let $\delta_R:=\mu(D_R^c)$, and set
\begin{equation}\label{kr}
 k_R:=\min\{B,\sqrt{\delta_R}+2S_*/\log(1/\delta_R)\}.
\end{equation}
Indeed $\int_{D_R^c}g^2\,d\mu\le k_R$: split at $g^2=\delta_R^{-1/2}$ and use the entropy estimate on the larger values. In particular $k_R\to0$ uniformly over all normalized directions $g$. The tail probability can be evaluated from the kernel. More usefully, the horizontal Gaussian law and the central moment generating function in Lemma~\ref{klc} give
\begin{equation}\label{ptail}
 \delta_R\le4n e^{-R^2/4}+2(\cos1)^{-n}e^{-R^2}.
\end{equation}
Consequently $k_R=O_n(R^{-2})$ as $R\to\infty$.

By \eqref{Jcut}, \eqref{Hmod}, and the defective inequality on $\psi_Rg$,
\begin{align}
 \operatorname{Ent}_\mu((a+g)^2)&\le\operatorname{Ent}_\mu((a+\chi_Rg)^2)+\theta_n\mathcal E_\mu(\psi_Rg)+e_R,\notag\\
 e_R&:=(6+\eta)k_R+k_R\log_+ k_R+\delta_R/e+h_B(\sqrt{\delta_R k_R}+k_R).
 \label{ecut}
\end{align}
To verify this, the changes in the first and second moments after cutting off $g$ are at most $\sqrt{\delta_R k_R}$ and $k_R$, respectively. Indeed the first change is supported in $D_R^c$ and Cauchy--Schwarz uses both its measure and its squared mass. The integral of $(\psi_Rg)^2\log_+(\psi_Rg)^2$ is bounded by \eqref{dlsi} plus the mass logarithm and the potential negative entropy of at most $\delta_R/e$ on the exterior. Equation \eqref{ecut} is uniform in $a$ and $e_R=O_n(R^{-1})$, by \eqref{ptail} and the modulus in \eqref{Hmod}.

We use compactness of the closed weighted form in $L^2(\mu)$. Indeed, $\mathbb H^n$ is an H-type group with the indicated sub-Laplacian, $p=p_1$ is smooth and positive, and the operator \eqref{gen} is exactly the operator in \cite[Theorem~5.1]{BC18} at $t=1$ (see also \cite[Corollary~4.13]{Ing12}). Thus its closure has compact resolvent, or equivalently the form-domain embedding is compact. Its kernel consists of constants by horizontal connectedness; $\lambda_n$ is positive and attained by smooth eigenfunctions. We retain the quantitative estimates \eqref{kr}--\eqref{ecut} because compact resolvent alone would not control the entropy lost at infinity.

Take finite amplitudes $a_j$ and centered, unit energy directions $g_j$ with quotients approaching $\omega_n^\sharp$; they exist from the definition of the sharp constant before adjoining $a=\infty$. Passing to a subsequence, $g_j\to g$ in $L^2(\mu)$, weakly in the form domain, and $a_j\to a\in[0,\infty]$. For a fixed cutoff, local Sobolev bounds give $L^{p_*}$ bounds and strong $L^2$ convergence for $v_j=\chi_R g_j$. Equations \eqref{Jder} and \eqref{Hmod} show that
$\operatorname{Ent}_\mu((a_j+v_j)^2)-\operatorname{Ent}_\mu((a_j+\chi_Rg)^2)\to0$, uniformly in the sequence of amplitudes. For fixed $v=\chi_Rg$, dominated convergence in \eqref{Jid} gives the limit at finite $a$ and at infinity. In the latter case $J_{a_j}(t)\to3t^2$, $H_{a_j}(b,c)\to c+2b^2$, so the entropy tends to $2\operatorname{Var}_\mu(v)$. In other words, the limit is $\mathcal S_a(v)$ in the notation of \eqref{qamp}.
By \eqref{ecut}, \eqref{ims}, and lower semicontinuity of the inner energy,
$\omega_n^\sharp\le \mathcal S_a(\chi_Rg)+\theta_n(B_E(R)-\mathcal E_\mu(\chi_Rg))+e_R$. Letting $R\to\infty$ yields
\begin{equation}\label{comp}
 \omega_n^\sharp\le \mathcal S_a(g)+\theta_n(1-\mathcal E_\mu(g))
 \le\omega_n^\sharp\mathcal E_\mu(g)+\theta_n(1-\mathcal E_\mu(g)).
\end{equation}
Here if $a<\infty$ the entropy of the cutoff converges by dominated convergence since $g^2\log_+g^2$ is integrable, and for $a=\infty$ use $L^2$ convergence. Since $\theta_n<\omega_n^\sharp$, equality forces $\mathcal E_\mu(g)=1$ and convergence in the form norm. The limit $(a,g)$ attains the maximum in the amplitude formulation \eqref{wlim}. A finite $a$ gives a nonconstant extremizer. For $a=\infty$, \eqref{comp} and linearization force $\omega_n^\sharp=2\mathcal P_n^\sharp$ and $g$ to be a sharp Poincar\'e direction. For mass one sequences $\|a_j+g_j\|_{L^2(\mu)}^2=1/\mathcal E_\mu(f_j)$, so these are exactly the positive energy and vanishing energy alternatives. Conversely, if $\omega_n^\sharp=2\mathcal P_n^\sharp$, small perturbations of a constant along bounded approximations of a Poincar\'e extremizer yield vanishing energy extremizing sequences. This argument does not assert that equality rules out nonconstant extremizers.

Finally, if a nonconstant heat kernel extremizer exists, its modulus is an extremizer. For mass one $u\ge0$ the first variation of $\operatorname{Ent}_\mu(u^2)-\omega_n^\sharp\mathcal E_\mu(u)$ gives
\begin{equation}\label{ELh}
 A_\mu u=(\omega_n^\sharp)^{-1}u\log u^2 .
\end{equation}
As in the Haar case, the local subelliptic estimates give a continuous representative, since the drift is smooth and bounded on each compact set. Let $Q_t=e^{-tA_\mu}$ be the conservative symmetric Markov semigroup of the weighted form. Hypoellipticity and horizontal connectedness give a strictly positive smooth kernel at positive times (equivalently compare locally with Dirichlet heat kernels along horizontal paths).

To use the argument of \eqref{jens}, put $a=(\omega_n^\sharp)^{-1}$ and $F(s)=-a s\log s^2$. We justify differentiating $Q_tu$. On any positive time interval bounded away from zero, the finite logarithmic Sobolev inequality and Gross hypercontractivity \cite{Gro75} give bounded maps $Q_t:L^{p_0}(\mu)\to L^2(\mu)$ and $Q_t:L^2(\mu)\to L^{p_0'}(\mu)$ for some $1<p_0<2$. As $u\in L^2(\mu)$, $F(u)\in L^{p_0}(\mu)$. Testing \eqref{ELh} against $Q_tj$, $j\in L^2(\mu)$, is legitimate: $Q_tj$ belongs to the form domain and to $L^{p_0'}$, and cutoff followed by local convolution approximates it in both norms. Thus $\partial_tQ_tu=Q_tF(u)$ in $L^2$ away from zero. By Jensen's inequality, $\partial_tQ_tu\le F(Q_tu)$; the scalar integration used for \eqref{jens}, with $b=0$, yields
\[
 Q_su\ge (Q_tu)^{e^{2a(t-s)}}\qquad(0<s<t).
\]
One may first integrate for almost every spatial point by the $L^2$ time differentiation and Fubini, and use continuity for positive times. Choose $s\downarrow0$ along a sequence with almost everywhere convergence, using strong continuity on $L^2$. The right side converges to a strictly positive continuous function. The continuous representative of $u$ is thus positive everywhere, and \eqref{ELh} implies smoothness. This proves the asserted regularity without applying a Harnack theorem to the singular derivative of the logarithmic nonlinearity.

\subsection{The sharp spectral gap and its dimension expansion}\label{spec}

We prove the expansion for the sharp Poincar\'e constant, going beyond the fixed rank strict bound of Lemma~\ref{strp}. The argument first identifies a separated spectral subspace and then estimates the eigenvalue within it. The conditional moments provide a controlled residual without a pointwise expansion of the density.

For $R=|w|^2$, the conditional moment generating function in Lemma~\ref{klc} has logarithm $\sum_{j\ge1}b_j u^{2j}$, where
\begin{equation}\label{moms}
 b_j:=\left(\frac n j+\frac R2\right)\frac{2^{2j-1}|B_{2j}|}{(2j)!},\quad
 a_0:=1,\quad a_k:=\frac1k\sum_{j=1}^k j b_j a_{k-j},\quad
 \mathbb E(z^{2k}\mid w)=(2k)!a_k .
\end{equation}
Here $B_{2j}$ are the Bernoulli numbers, with $B_2=1/6$. Odd moments vanish. These identities follow by expanding the Euler product, since $\sum_{l\ge1}(\pi l)^{-2j}=2^{2j-1}|B_{2j}|/(2j)!$. For $x=x_1,y=y_1$ and even nonnegative integers $a,b$,
\begin{equation*}
 \mu(x^a y^b R^l)=\frac{a!}{(a/2)!}\frac{b!}{(b/2)!}
                 4^l\big(n+(a+b)/2\big)_l ,
\end{equation*}
where $(s)_l=s(s+1)\cdots(s+l-1)$; the moment vanishes if either $a$ or $b$ is odd. This follows by Gaussian integration in the horizontal variable. For functions of $(x,y,z,R)$ the bilinear integrand of the energy is
\begin{align}
 \Gamma(F,G)={}&F_xG_x+F_yG_y+
 2F_R(xG_x+yG_y)+2G_R(xF_x+yF_y)+4RF_RG_R\notag\\
 &+\tfrac12(F_z(-yG_x+xG_y)+G_z(-yF_x+xF_y))+(R/4)F_zG_z.\label{gpoly}
\end{align}
All fixed polynomials are legitimate tests by cutoff using the moment bounds.

For the asymptotic expansion we first separate the low eigenvalues of $A_\mu$ from the rest. Let $n\ge2$ and use the matrix $\mathsf M$ of \eqref{mat}. Its mean under $\mu$ is $I$ and for any unit $e$,
\begin{equation*}
 \mu(|(\mathsf M-I)e|^2)=\sigma_n^2:=\frac{2n-1}{n(n-1)}.
\end{equation*}
Both identities follow from spherical averaging of $uu^{\mathsf T},vv^{\mathsf T}$ in the horizontal Gaussian law. For a mean zero function $f$, put $E:=\mathcal E_\mu(f)$, $a:=\mu\nabla_Hf$, and
\begin{equation*}
 D(s):=E-P_s(|P_{1-s}\nabla_Hf|^2)(o),\qquad
 H:=E^{-1}\int_0^1D(s)\,ds .
\end{equation*}
By conditional Cauchy--Schwarz in the translated version of \eqref{mrep}, at each base point the error between $\nabla_HP_tf$ and $P_t\nabla_Hf$ has norm at most $\sigma_n$ times the square root of the variance of $\nabla_H f$ under that heat kernel. Integrate the square of this estimate at times $s,1-s$, with Cauchy--Schwarz on the cross term. The semigroup variance identity gives
\begin{equation}\label{splow}
 \frac{\mu f^2}{2E}\le1-(1-\sigma_n^2)H+2\sigma_n\sqrt H .
\end{equation}
The estimates extend from smooth compactly supported functions by continuity in the form norm. The dilation Ornstein--Uhlenbeck semigroup $T_\tau f:=P_{1-e^{-\tau}}f(\delta_{e^{-\tau/2}}\cdot)$ preserves $\mu$ and has carr\'e du champ $\Gamma$ (see Lust-Piquard \cite{LP10}). Thus the Poincar\'e inequality applied to the derivative of $\|T_\tau f-\mu f\|_{L^2(\mu)}^2$ implies decay of the variance by $e^{-2\lambda_n\tau}$, where $\lambda_n=1/\mathcal P_n^\sharp$ is the gap of the symmetric operator \eqref{gen}. Since $P_s$ at $o$ has the law of $\delta_{\sqrt s}g$ with $g\sim\mu$,
\begin{equation*}
 D(s)\ge(1-s^{2\lambda_n})(E-|a|^2),\qquad
 H\ge\frac{2(E-|a|^2)}{(\mathcal P_n^\sharp+2)E}.
\end{equation*}

Define the centered horizontal score $\mathscr R:=\nabla_H\log p+w/2$. Equation \eqref{fish}, the horizontal Gaussian moments, and integration by parts imply $\mu|\mathscr R|^2=1$; unitary invariance gives $\mu(\mathscr R\mathscr R^{\mathsf T})=I/(2n)$. If $f\perp1,w_1,\ldots,w_{2n}$ in $L^2(\mu)$, then $a=-\mu(f\mathscr R)$ so that $|a|^2\le\mu f^2/(2n)$. From the bound $\mathcal P_n^\sharp\le B_n:=2n^2/(n-1)^2$ and the last inequality for $H$, we get
$H\ge H_0:=2(1-B_n/(2n))/(B_n+2)=1/2-O(n^{-1})$ for large $n$. Substitution in \eqref{splow} gives $\mu f^2/E\le1+O(n^{-1/2})$. If the positive eigenvalues are enumerated with multiplicity, the min-max principle yields
\begin{equation}\label{gap}
 \lambda_{2n+1}(A_\mu)\ge1-O(n^{-1/2}),\qquad
 \lambda_{2n}(A_\mu)\le\tfrac12
\end{equation}
(the latter by the coordinate subspace). For $n\ge22$ one has $\sigma_n^2<1$ and the explicit quantities above satisfy $(1-\sigma_n^2)^2 H_0>4\sigma_n^2$. Therefore $-(1-\sigma_n^2)H+2\sigma_n\sqrt H<0$ for all $H\ge H_0$, with a uniform gap at each fixed $n$; the Rayleigh lower bound on the orthogonal complement is strictly above $1/2$. For completeness the difference has numerator
$n^6-25n^5+70n^4-85n^3+50n^2-13n+1$ and positive denominator $n^2(n-1)^2(2n^2-2n+1)$. Upon setting $n=k+22$ its numerator is
$k^6+107k^5+4580k^4+98035k^3+1049560k^2+4499999k+55859>0$ for $k\ge0$. Thus precisely $2n$ positive eigenvalues are at most $1/2$. Projection of their spectral subspace onto the coordinates is an isomorphism: a nonzero vector in its kernel would violate the strict bound. The projection intertwines the unitary group action, which on the real coordinate space is irreducible. Since $A_\mu$ commutes with this action, all these eigenvalues coincide with the first positive eigenvalue $\lambda_n$.

We next approximate the score by explicit moment polynomials. Set
\begin{equation*}
 h:=n^{-1/2},\qquad T:=h(R-4n)/4,\qquad Z:=hz.
\end{equation*}
The conditional moment recursion yields bounds, uniform for $n$ large, on all fixed moments of $x,y,T,Z,h|w|$. We also need bounds for $\mathscr R$. By \eqref{kcond}, $k_\zeta=\rho^{*n}*\nu_\zeta$, where $\rho(z)=(\pi/4)\operatorname{sech}^2(\pi z/2)$ has characteristic function $\lambda/\sinh\lambda$ and $\widehat\nu_\zeta=e^{-\zeta(\lambda\coth\lambda-1)}$. The latter is a probability law by the partial fraction construction in Lemma~\ref{klc}. The center score of this convolution equals the conditional expectation of the average of the $n$ independent scores of $\rho$ given their sum plus the independent variable of law $\nu_\zeta$. The individual scores are bounded and have mean zero. Hence for each fixed finite $p_0\ge2$, $\|\partial_z\log k_\zeta\|_{L^{p_0}(k_\zeta)}=O_{p_0}(n^{-1/2})$ uniformly in $\zeta$.

Similarly,
\begin{equation*}
 \partial_\zeta k_\zeta=L*k_\zeta'',\qquad
 L(z):=-\pi^{-1}\log(1-e^{-\pi|z|}),\qquad
 \widehat L(\lambda)=2\sum_{j\ge1}(\pi^2j^2+\lambda^2)^{-1}.
\end{equation*}
Replace one factor $\rho$ by $L*\rho$ and distribute the two derivatives over two different factors among the remaining $n-1$ copies, taking their average over ordered pairs. More precisely let $X_1,\ldots,X_n$ be independent with density $\rho$, let $U$ have law $\nu_\zeta$ independently, and let $S=X_1+\cdots+X_n+U$. Write $b_\rho=\rho'/\rho$ and $v_\rho=(L*\rho)/\rho$. For $n\ge3$,
\begin{equation}\label{cscr}
 \frac{\partial_\zeta k_\zeta(z)}{k_\zeta(z)}=
 \mathbb E\left[
 v_\rho(X_1)\frac{\displaystyle\sum_{2\le i\ne j\le n}
             b_\rho(X_i)b_\rho(X_j)}{(n-1)(n-2)}\ \middle|\ S=z\right].
\end{equation}
This is a conditional expectation of a product, not a product of conditional expectations. Independence is used before conditioning, and conditional Jensen's inequality transfers the bound to $k_\zeta$. The first factor has bounded $L^{p_0}(\rho)$ norm. Indeed $\rho(z)\asymp e^{-\pi|z|}$, while $L(y)\lesssim1+|\log|y||$ for $|y|\le1$ and $L(y)\lesssim e^{-\pi|y|}$ otherwise. Splitting the convolution at $|y|=1$ and using
$\int_{\mathbb R} e^{-\pi|y|-\pi|z-y|}dy=(|z|+1/\pi)e^{-\pi|z|}$
gives $v_\rho(z)\lesssim1+|z|$. The second factor has $L^{p_0}$ norm $O_{p_0}(n^{-1})$ by writing the sum of pairwise products as the square of the sum minus the sum of squares and using bounded independent centered variables. Hence $\|\partial_\zeta\log k_\zeta\|_{L^{p_0}(k_\zeta)}=O_{p_0}(n^{-1})$. Since
\begin{equation*}
 \mathscr R=\tfrac12 w\partial_\zeta\log k_\zeta+\tfrac12 Jw\partial_z\log k_\zeta ,
\end{equation*}
the uniform conditional estimates and the horizontal moments give $\|\mathscr R\|_{L^{p_0}(\mu)}=O_{p_0}(1)$.

Use the polynomial field $Q_h:=h w F(T,Z;h)+h Jw G(T,Z;h)$. The inner products needed to fit the score are known exactly:
\begin{align*}
 \mu(\mathscr R\cdot h w f)&=\mu[h((R/2-2n)f-hR f_T/2)],\\
 \mu(\mathscr R\cdot h Jw g)&=-\mu(h^2R g_Z/2),\\
 \mu|Q_h|^2&=\mu[h^2R(F^2+G^2)] .
\end{align*}
The first two follow by integration by parts with the definition of $\mathscr R$. Write $F=\sum_{j=0}^5h^jF_j$, $G=\sum_{j=0}^5h^jG_j$. Their coefficients can be obtained by projection onto the polynomials of total degree at most six (even and odd in $Z$ respectively). In detail, let $b$ be the ordered basis of the appropriate parity, use the matrix $M(h)=\mu(h^2Rbb^{\mathsf T})$, and the right hand side $B(h)$ from the preceding displayed inner products. Expand both by \eqref{moms}. Since $M(0)$ is four times the moment matrix of two independent standard Gaussians, it is positive definite. The coefficients satisfy $c_0=M(0)^{-1}B_0$ and $c_j=M(0)^{-1}(B_j-\sum_{i=1}^jM_i c_{j-i})$. The six coefficient pairs are given in Appendix~\ref{spapp}.
Projection is a way to find candidate polynomials; the required remainder does not follow from a formal projection. We evaluate their error using the exact identity $\|\mathscr R-Q_h\|_2^2=1-2\mu(\mathscr R\cdot Q_h)+\mu|Q_h|^2$. With the coefficients in Appendix~\ref{spapp}, the moment recursion cancels all powers through $h^{10}$ and yields
\begin{equation}\label{scre}
 \|\mathscr R-Q_h\|_{L^2(\mu)}^2=\frac{16710294646}{120558375}h^{12}+O(h^{14}).
\end{equation}
For reproducibility, the scalar polynomial to average by the conditional and gamma moments in \eqref{moms} is
$1-4TF+4(1+hT)(F_T+G_Z)+4(1+hT)(F^2+G^2)$.
For fixed $n=h^{-2}$, the substitution $h\mapsto-h$ reverses $T,Z$; the displayed averaged polynomial is invariant under this joint reversal, so odd powers vanish. Thus \eqref{scre} is an exact finite moment computation with a polynomial error, not an approximation to the density. The uniform $L^8$ bounds for the score and polynomial give, by interpolation, $\|\mathscr R-Q_h\|_{L^{16/7}(\mu)}=O(h^5)$. For polynomials in $x,y,T,Z$ with fixed degrees and bounded coefficients, the horizontal gradient has uniformly bounded $L^{16}$ norm by \eqref{gpoly} and the moment bounds. Thus replacing the score by $Q_h$ in the generator applied to such a polynomial has $L^2$ error $O(h^5)$.

Write $A_h=-\Delta_H+w\cdot\nabla_H/2-Q_h\cdot\nabla_H$. In the variables $(x,y,T,Z)$ its expression is
\begin{align*}
 A_h={}&-\partial_x^2-\partial_y^2+(x\partial_x+y\partial_y)/2
       +T\partial_T-(1+hT)(\partial_T^2+\partial_Z^2)\\
 &-h(x\partial_{xT}+y\partial_{yT}-y\partial_{xZ}+x\partial_{yZ})\\
 &-hF(x\partial_x+y\partial_y)-2(1+hT)F\partial_T
      -hG(-y\partial_x+x\partial_y)-2(1+hT)G\partial_Z .
\end{align*}
At $h=0$ this is the sum of four independent Gaussian Ornstein--Uhlenbeck generators. Matching coefficients in $A_hg=\lambda g$ through degree four gives a polynomial $g=\sum_{j=0}^4h^jg_j$ beginning with $g_0=x$, $g_1=yZ/2$, and $g_2=-yTZ/4-x(Z^2-1)/24$. The exact coefficients, including the needed third and fourth orders, are specified in Appendix~\ref{spapp}.

For the approximate eigenvalue $\lambda_0=1/2-h^2/4+7h^4/72$, direct substitution into the preceding differential operator gives zero coefficients at $h^0,\ldots,h^4$ in $(A_h-\lambda_0)g$. All remaining polynomial terms have uniformly bounded $L^2$ norms after removing $h^5$, by the moment bounds. Thus \eqref{scre} and interpolation give $\|(A_\mu-\lambda_0)g\|_{L^2(\mu)}=O(h^5)$, with $\mu g=0$ and $\mu g^2\to2$. Each such polynomial belongs to the form domain by cutoff and the moment estimates. Its indicated distributional value under $A_\mu$ belongs to $L^2(\mu)$ by the score bounds. Integration by parts against the original core $C_c^\infty$ then gives membership in the domain of the closed operator. The spectral theorem and \eqref{gap} place $\lambda_n$ within $O(h^5)$ of $\lambda_0$.

To obtain the higher integer orders, we evaluate the Rayleigh quotient more accurately. The exact moments in Appendix~\ref{spapp} yield the following quotient:
\[
 \frac{\mu g^2}{\mathcal E_\mu(g)}
 =2+h^2+\frac{h^4}{9}+\frac{83h^6}{972}
            -\frac{20467h^8}{583200}+O(h^{10}).
\]
The finite calculation is valid before any spectral comparison. Let $\lambda_g=\mathcal E_\mu(g)/\mu g^2$. Then $\lambda_g=\lambda_0+O(h^6)$ and the squared residual at $\lambda_g$ is $O(h^{10})$. For $n$ large the next distinct positive eigenvalue is at least $1-O(h)$, by \eqref{gap} and the irreducibility argument. The elementary variance inequality for the spectral measure, supported on $\{\lambda_n\}\cup[\lambda_{2n+1},\infty)$, reads
\begin{equation*}
 \frac{\|(A_\mu-\lambda_g)g\|_{L^2(\mu)}^2}{\|g\|_{L^2(\mu)}^2}
                    \ge(\lambda_g-\lambda_n)(\lambda_{2n+1}-\lambda_g).
\end{equation*}
Indeed, integrate $(s-\lambda_n)(s-\lambda_{2n+1})\ge0$ with respect to the normalized spectral measure of $g$. Hence the error between $\lambda_g$ and $\lambda_n$ is $O(h^{10})$. Taking the ratio of the mass and energy expansions proves the formula for $\mathcal P_n^\sharp$ in \eqref{pasym}, including the $O(n^{-5})$ remainder. This is an expansion of the actual eigenvalue, not merely of a trial quotient.

We also obtain an exact moment formula in each fixed dimension. For each integer $d\ge1$, let $\mathbf m_d$ be the vector of coordinate monomials of total degrees from one to $d$, centered individually with respect to $\mu$, in any fixed order. Set
\begin{equation}\label{pmat}
 M_d:=\mu(\mathbf m_d\mathbf m_d^{\mathsf T}),\qquad
 K_d:=\big(\mu\Gamma(m_{d,i},m_{d,j})\big)_{i,j},
\end{equation}
where $m_{d,i}$ is the $i$th component of $\mathbf m_d$. Their entries are given explicitly by the kernel moment recursion \eqref{moms} and ordinary Gaussian moments.

\begin{proposition}\label{pmth}
For every fixed rank $n$,
\begin{align}
 \mathcal P_n^\sharp&=\lim_{d\to\infty}\lambda_{\max}(K_d^{-1}M_d),\notag\\
 &=\lim_{d\to\infty}
                 \left[\operatorname{tr}((K_d^{-1}M_d)^d)\right]^{1/d}.
 \label{pmom}
\end{align}
\end{proposition}
The coordinate polynomials form a core for the closed weighted form. To see this, if $u$ is orthogonal to all polynomials in the graph inner product, consider the Euclidean distribution
\begin{equation*}
 T=p u-\operatorname{div}_{\mathbb R^{2n+1}}
              (p B(w)^{\mathsf T}\nabla_Hu),\qquad \nabla_H=B(w)\nabla_{\mathbb R^{2n+1}} .
\end{equation*}
Its two coefficient functions have a small positive exponential moment, by Cauchy--Schwarz, the horizontal Gaussian law, and the central moment generating function in Lemma~\ref{klc}. Thus its Fourier transform is analytic in a tube about the real frequency space. All derivatives at zero vanish by orthogonality to monomials. Analytic continuation gives $T=0$, so $u$ is orthogonal in the graph inner product to the original form core $C_c^\infty$ and must be zero. This proves polynomial density. The matrices $M_d,K_d$ from \eqref{pmat} have explicit entries by \eqref{moms} and Gaussian integration. Positivity of $K_d$ follows from horizontal connectedness. Rayleigh--Ritz and the core property give \eqref{pmom}.
In fact the largest eigenvalue of $K_d^{-1}M_d$ increases to the sharp quotient, and the ratio between the displayed trace root and that eigenvalue is between one and $(\binom{2n+1+d}{d}-1)^{1/d}$, which tends to one for fixed $n$. Unlike the nonlinear entropy quotient, this auxiliary sharp problem is truly quadratic.

\subsection{Symmetry, dimension comparison, and relations between constants}

We first prove the exact restricted constant \eqref{hopf} on the algebra invariant under the common phase rotation generated by $\mathscr T$.
For such a smooth function,
\begin{equation*}
 L_G f:=\Delta_w f+(r^2/4)f_{zz}=\Delta_H f,\qquad
 \Gamma_G(f):=|\nabla_w f|^2+(r^2/4)f_z^2=\Gamma(f).
\end{equation*}
Both operations preserve the invariant algebra, so the same reduction applies to $\Gamma_2$. Write $a(w)=r^2/4$ and $m=2n$. We compute the iterated carr\'e du champ of $L_G=\Delta_w+a\partial_z^2$ directly. For $r>0$, the product rule gives
\begin{align*}
 \Gamma_2^G(f)
 &=\|D_w^2 f\|_{\rm HS}^2+2a|\nabla_w f_z|^2+a^2f_{zz}^2
    +\tfrac12(\Delta_w a) f_z^2
    +2f_z\nabla_w a\cdot\nabla_w f_z-f_{zz}\nabla_w a\cdot\nabla_w f\\
 &=\|D_w^2 f\|_{\rm HS}^2-(f_r/r)^2
       +2a\left|\nabla_w f_z+\frac{w}{r^2}f_z\right|^2
       +(af_{zz}-f_r/r)^2+\frac{m-2}{4}f_z^2.
\end{align*}
Differentiating the invariance $f(e^{tJ}w,z)=f(w,z)$ twice at $t=0$ shows that
\[
 D_w^2 f(Jw/r,Jw/r)=f_r/r.
\]
It follows that the first difference on the last line is nonnegative, and all the other terms are nonnegative as well. Thus $\Gamma_2(f)=\Gamma_2^G(f)\ge0$ off the axis and, by continuity of $\Gamma_2(f)$, on the axis. This is the single cancellation needed for common phase invariance. For $n\ge2$ this invariant algebra strictly contains the algebra of functions radial in each conjugate coordinate plane (for example, a compactly supported radial cutoff times $\operatorname{Re}(w_1\overline w_2)$ in complex coordinates). Compare the radial calculations in \cite{BBBC08,Q10}. The calculation does not assert a nonnegative curvature bound on the full algebra.

We apply the standard entropy interpolation on the original group (see \cite{BGL14}), so no auxiliary metric completeness or diffusion at the singular axis is required. The semigroup $P_t$ preserves the invariant algebra. For $h=f^2+\epsilon$ and $u=P_{t-s}h$, differentiation gives
\begin{equation*}
 \frac{d}{ds}P_s[u\Gamma(\log u)](o)=2P_s[u\Gamma_2(\log u)](o)\ge0 .
\end{equation*}
For smooth compactly supported $f$ the differentiation is justified by $u\ge\epsilon$ and heat kernel decay; one may first use compact cutoffs and then pass to the limit. Integrating the interpolated entropy derivative from zero to $t$ gives
\begin{equation*}
 P_t(h\log h)-(P_th)\log(P_th)\le t P_t(\Gamma(h)/h)
                                      \le4tP_t(|\nabla_H f|^2).
\end{equation*}
Let $\epsilon\downarrow0$ and extend to the invariant form domain by averaging smooth approximations. For the reverse bound in \eqref{hopf}, take $f=e^{b|w|^2/2}$ with $0<b<1/4$. The horizontal Gaussian marginal gives entropy divided by energy equal to
$[4b+(1-4b)\log(1-4b)]/(4b^2)$, which tends to $4$ as $b\uparrow1/4$. These functions can be approximated in the form by smooth cutoffs. Thus \eqref{hopf} holds.

The distinction between \eqref{hopf} and the full inequality can be seen in spherical harmonics. Write $f(r\omega,z)=g(r,z)v(r,\omega,z)$ with $g^2:=\int f^2\,d\sigma$ on the horizontal sphere $S^{2n-1}$ and $\int v^2d\sigma=1$ where $g>0$. Let $d\mu=d\nu(r,z)d\sigma(\omega)$ and expand $v$ in simultaneous spherical Laplace and common phase modes $v_{l,k}$. Here $-\Delta_S$ has eigenvalue $l(l+2n-2)$, and $\mathscr T$ has eigenvalue $ik$, $|k|\le l$, $k\equiv l\pmod2$. By Beckner \cite{Bec93}, differentiating the sharp spherical Sobolev inequality at order zero gives
\begin{equation*}
 \operatorname{Ent}_\sigma(v^2)
 \le\sum_{l,k} b_{2n-1}(l)\|v_{l,k}\|_{L^2(\sigma)}^2,\qquad
 b_m(l):=m\big(\psi(l+m/2)-\psi(m/2)\big)\le2l,
\end{equation*}
where $\psi$ is the digamma function. The derivative of the Sobolev exponent $2m/(m-2s)$ contributes $2/m$ times the entropy, and that of the multiplier contributes twice the difference of digamma functions, which explains the coefficient. The horizontal energy splits exactly:
\begin{align*}
 \mathcal E_\mu(f)-\mathcal E_\mu(g)
 =\int g^2\sum_{l,k}\bigg(&\|\partial_r v_{l,k}\|_{L^2(\sigma)}^2
 +\frac{l(l+2n-2)-k^2}{r^2}\|v_{l,k}\|_{L^2(\sigma)}^2\notag\\
 &+\frac{r^2}{4}\|\partial_z v_{l,k}+2ik r^{-2}v_{l,k}\|_{L^2(\sigma)}^2\bigg)d\nu .
\end{align*}
Indeed the angular average normalization removes the cross terms involving derivatives of $g$, and the central and Hopf derivatives combine into the last square. These formulas extend across zeros of $g$ by the Sobolev chain rule for the norm of $f$ on the sphere. In combination with \eqref{hopf} and the entropy chain rule they bound the excess of the full entropy over $4\mathcal E_\mu(f)$ by the sum of the angular spectral entropy minus four times the displayed mode energies. In particular the angular coefficient
$b_{2n-1}(l)-4[l(l+2n-2)-k^2]/r^2$ is nonpositive when $r^2\le4(n-1)$. An extremizer for the full constant must have a nonzero common phase mode, since the restricted constant in \eqref{hopf} is four. It must also depend on the central variable, since every function independent of $z$ obeys the horizontal Gaussian inequality with constant four. The completed square identifies a possible mechanism for the reduction of energy involving the central and angular derivatives; it does not imply that a particular mixed integral is nonzero for every extremizer. In particular it does not decide whether $\omega_n^\sharp=2\mathcal P_n^\sharp$.

We next prove strict dimension monotonicity. Let $n\ge2$, take $\nu=(\mu^{(1)})^{\otimes n}$, where each factor is the time one heat kernel on $\mathbb H^1$, and write $F$ for the pullback of $f$ on $\mathbb H^n$ by summing the central coordinates. For the following calculation $\mathbb E_{-j}$ denotes integration in all blocks except the $j$th. Conditional variance gives
\begin{equation*}
 \sum_j\mathbb E_\nu\operatorname{Var}_{-j}F
 =n\operatorname{Var}_\nu F-\sum_j\operatorname{Var}_\nu(\mathbb E_{-j}F)
 \ge(n-1)\operatorname{Var}_\nu F .
\end{equation*}
The centered single block spaces are pairwise orthogonal, and equality holds exactly for sums of single block functions. For $G=F^2$ of mass one, similarly,
\begin{equation*}
 \sum_j\mathbb E_\nu\operatorname{Ent}_{-j}G
 =n\operatorname{Ent}_\nu G-\sum_j\operatorname{Ent}(\mathbb E_{-j}G)
 \ge(n-1)\operatorname{Ent}_\nu G.
\end{equation*}
The last loss is the relative entropy to the product of the marginal densities of $G\nu$. Equality requires $G=\prod_jG_j$, $G_j=\mathbb E_{-j}G$. For each fixed block, the quotient of the remaining $n-1$ groups sends their product law to the rank $n-1$ heat kernel, with the remaining horizontal gradient unchanged. Apply the rank $n-1$ inequalities to these slices and sum; every horizontal square energy occurs $n-1$ times. This proves
\begin{equation*}
 \mathcal P_n^\sharp\le\mathcal P_{n-1}^\sharp,\qquad
 \omega_n^\sharp\le\omega_{n-1}^\sharp .
\end{equation*}

If equality held for the Poincar\'e constants, take a smooth, centered Poincar\'e extremizer by compactness. Its pullback must be a sum of single block functions. Invariance under changes $z_i\mapsto z_i+t,z_j\mapsto z_j-t$ with the same sum implies that each central derivative of the corresponding summand is the same constant. More explicitly, one may take smooth representatives for the summands by fixing the other block variables in the additive identity. Comparing the derivatives in different central coordinates gives a function of the $i$th block alone equal to a function of the $j$th block alone. Hence $f(w,z)=a z+\sum_j b_j(w_j)+c$ for a constant $a$. Since the conditional central mean vanishes, $\mu z^2=n$, and $Jw_j$ is divergence free for the radial horizontal Gaussian,
\begin{align*}
 \operatorname{Var}_\mu f&=a^2n+\sum_j\operatorname{Var}_{\gamma_2}b_j,\\
 \mathcal E_\mu(f)&=a^2n+\sum_j\int|\nabla b_j|^2d\gamma_2,\qquad\gamma_2:=N(0,2I_2).
\end{align*}
The Gaussian Poincar\'e inequality has constant two. Thus the quotient is at most two, contrary to the strict lower bound proved above. This proves strict Poincar\'e monotonicity.

Suppose instead that $\omega_n^\sharp=\omega_{n-1}^\sharp$. Then
$\omega_n^\sharp\ge2\mathcal P_{n-1}^\sharp>2\mathcal P_n^\sharp$. By \eqref{comp} and \eqref{ELh} there is a smooth strictly positive nonconstant extremizer in rank $n$. Its pullback has a product square density by the entropy equality above. Taking its logarithm yields an additive decomposition, so the same invariance of the central sum implies
$f(w,z)=e^{az/2}g(w)$ for a constant $a$ and a positive smooth $g$. To justify the logarithm decomposition, product equality holds almost everywhere under a measure with positive density. The mixed ordinary derivatives of the logarithm vanish in distributions, or equivalently one can compare the products on rectangular arrays of block variables and extend these identities by continuity. Substituting this form of $f$ into \eqref{ELh}, dividing by $e^{az/2}$, and taking the odd part in $z$ gives
\begin{equation*}
 -\partial_z\log p(w,z)
       \left(\tfrac12 Jw\cdot\nabla_wg+\tfrac a8 |w|^2g\right)
 =\frac{az}{\omega_n^\sharp}g(w).
\end{equation*}
All remaining terms are independent of $z$ or even in it, since $p$ is even in the center. Lemma~\ref{klc} bounds the central score by $\pi$. Fixing $w$ and letting $|z|\to\infty$ forces $a=0$. Then the heat kernel quotient is a quotient for the Euclidean horizontal Gaussian measure, at most four. This contradicts \eqref{wbd}. Hence $\omega_n^\sharp$ is strictly decreasing as well. In particular $4+2/n<\omega_n^\sharp\le 4+7/n+O(n^{-5/4})$ for $n$ large, by \eqref{casym} and \eqref{wbd}; this is the sharp order of the excess over four but not its leading coefficient.

We conclude by proving the relation \eqref{link} between the two logarithmic constants. By \eqref{fish}, $\mathcal E(\sqrt p)=q/4$. Testing \eqref{alsi} at $\sqrt p$ gives the first bound below. For the second apply \eqref{hlsi} at every base point, integrate in Haar measure, and use invariance. For mass one compactly supported $f$,
\begin{equation*}
 S(f)-\int(P_t f^2)\log(P_t f^2)\,dg
 \le\omega_n^\sharp t\mathcal E(f).
\end{equation*}
The function $P_tf^2$ is a probability mixture of translated heat kernels, so its entropy is at most $S_p-q\log t$ by convexity. The integrals are finite by the heat kernel bounds, and the proof extends by approximation. Minimizing the resulting bound in $t>0$ and applying \eqref{wbd} gives \eqref{link}.
Together with \eqref{wbd} this shows the connection between the three constants while confirming that they arise from distinct sharp inequalities.

\section{Explicit approximations with global error bounds}\label{appx}

The finite approximations in Theorems~\ref{cthm}, \ref{athm} and \ref{wthm} use the same moment operation \eqref{mean} and the same type of affine interpolation. Their principal differences lie in the localization estimates: for the gradient inequality we localize weighted perimeter using the exterior flux; for Haar measure we localize an additive entropy functional using homogeneous dilations; and for the heat kernel we localize centered, unit energy perturbations uniformly in their constant part. We separate the common tools from these three arguments.

\subsection{Common mesh and smoothing estimates}\label{mesh}

We use one moment operation for all three finite approximations. For a finite nonempty list $\mathbf a=(a_i)_{i=1}^N$ of nonnegative numbers and an integer $m\ge2$, put
\begin{align}
 T_m(N)&:=m\max(1,\lceil\log N\rceil),\notag\\
 \mathsf M_m(\mathbf a)&:=\left(\frac1N\sum_{i=1}^N a_i^{T_m(N)}\right)^{1/T_m(N)}.
 \label{mean}
\end{align}
In particular, $e^{-1/m}\max_i a_i\le\mathsf M_m(\mathbf a)\le\max_i a_i$ since $\log N/T_m(N)\le1/m$. For a real list $\mathbf b$ we use $\log\mathsf M_m((e^{b_i})_i)$ as the corresponding logarithmic mean. The integer $m$ is an approximation parameter; the rank $n$ is fixed in all limits in $m$.

For an integer $R\ge1$, each of the boxes used below has integer endpoints in its own coordinate system (the reduced coordinates for the gradient problem and the ordinary group coordinates for the two entropy problems). For $h=2^{-j}$, $j\ge1$, subdivide the box into cubes of side $h$, each cube in dimension $d_0$ into the $d_0!$ Kuhn simplices obtained by ordering the coordinate increments. Use affine interpolation on each simplex, with matching values on common faces. On the prescribed outer faces the nodal values are zero, and the interpolant is extended by zero outside the box. In the reduced half-box of Section~\ref{cmesh} the face $r'=0$ is a free face.

Suppose a smooth function $v$ on a box has all its second coordinate derivatives bounded in absolute value by $H$. Round the values at its free mesh nodes to multiples of $h^2$, with an error at most $h^2$, keeping the zero boundary values where prescribed. The affine interpolant $F$ then satisfies
\begin{equation}\label{intp}
 \|F-v\|_\infty\le(d_0^2H+2)h^2,\qquad
 \|\nabla(F-v)\|_\infty\le\sqrt{d_0}(d_0H+2)h .
\end{equation}
The second estimate holds almost everywhere. In fact each component of the Euclidean gradient on an ordered simplex is the difference quotient between two adjacent vertices. Taylor's theorem bounds the difference from the derivative at any interior point by $d_0hH+2h$, including rounding. The function estimate follows by averaging Taylor's formula with the barycentric coordinates. In the ordinary group coordinates, $d_0=D$, on a box of volume $V_R$ with $|w|\le W_R$ this implies
\begin{align*}
 \|F-v\|_2&\le \sqrt{V_R}(D^2H+2)h^2,\\
 \|\nabla_H(F-v)\|_2&\le \sqrt{V_R}(1+W_R/2)\sqrt D(DH+2)h .
\end{align*}
These estimates apply to signed as well as nonnegative nodal data.

We use the $C^3$ polynomial probability kernel
\[
 k(t):=c(1-t^2)_+^4,\quad \int_{\mathbb R}k(t)dt=1,\qquad
 k_\delta(g):=\delta^{-D}\prod_{i=1}^D k(g_i/\delta),\qquad 0<\delta\le1.
\]
In the two entropy problems we smooth in Euclidean coordinates. In the gradient problem we use left group convolution, to preserve the commutation with the horizontal derivatives. For the Euclidean convolution and $f\in W_H^{1,2}(dg)$ supported in $D_R$, put $v=k_\delta*f$. This Euclidean smoothing does not commute with horizontal differentiation. A useful estimate comes from the center Fourier transform: the Landau commutator inequality gives
\begin{equation*}
 \||D_z|^{1/2}f\|_2^2=\int |\lambda|\|\widehat f(\cdot,\lambda)\|_2^2d\lambda
                         \le\mathcal E(f)/n
\end{equation*}
by \eqref{mag} (or by completing the horizontal conjugate pairs). Writing $k_\delta=k_\delta^w k_\delta^z$, the commutator is
$\nabla_Hv=k_\delta*\nabla_H f+\tfrac12[(Jw)k_\delta^w\partial_z k_\delta^z]*f$.
Since $|\widehat k(s)|\le\min(1,\|k'\|_1/|s|)$ in the probability Fourier convention, horizontal Young and central Plancherel give
\begin{equation}\label{sme}
 \mathcal E(v)^{1/2}\le(1+C_0\sqrt\delta)\mathcal E(f)^{1/2},
 \qquad C_0:=\sqrt{\|k'\|_1/2}.
\end{equation}
In fact $\int |w|k_\delta^w\,dw\le\sqrt{2n}\delta$, and the Fourier multiplier of the central derivative divided by $|\lambda|^{1/2}$ has norm at most $\sqrt{\|k'\|_1/\delta}$.

For the mass error, central translations of length at most $\delta$ have $L^2$ difference at most $2\sqrt{\delta\mathcal E(f)/n}$. To estimate horizontal translations of length at most $\sqrt{2n}\delta$, split the central Fourier transform at $|\lambda|=\delta^{-1}$. On low frequencies,
$\|\nabla_w\widehat f\|_{2,\,|\lambda|\le\delta^{-1}}\le\sqrt{\mathcal E(f)}+(R/\sqrt{2\delta})\sqrt{\mathcal E(f)}$,
since $r\le\sqrt{2n}R$ on the support of those fibers. The high frequency mass is at most $\delta\mathcal E(f)/n$. Averaging the translation estimates yields
\begin{equation}\label{sml}
 \|v-f\|_2\le c_{n,R}\sqrt{\delta\mathcal E(f)},\qquad
 c_{n,R}:=4/\sqrt n+\sqrt{2n}+\sqrt n R .
\end{equation}
These two smoothing estimates apply to horizontal Sobolev functions by form approximation.

The smoothing has the elementary bounds
\[
 \|v\|_\infty\le\|k_\delta\|_2\|f\|_2,\qquad
 \max_{i,j}\|\partial_i\partial_jv\|_\infty
    \le \|f\|_2\max_{i,j}\|\partial_i\partial_jk_\delta\|_2.
\]
The same bounds with $L^1$ kernel norms and $\|f\|_\infty$ hold in place of the two $L^2$ norms. All norms of the polynomial kernel appearing in our prescriptions are elementary integrals on a box.

In each construction we choose dyadic scales $\delta,h$ by explicit error inequalities. Whenever an error tends to zero by first decreasing $\delta$ with $h=0$ and then decreasing $h$ for that fixed $\delta$, we first choose the largest dyadic $\delta$ of the form $2^{-j}$, $j\ge1$, meeting half the stated tolerance with $h=0$, and then the largest dyadic $h$ of the same form meeting the full tolerance. We give any additional conditions where needed. This convention fixes the finite test families in \eqref{csum}, \eqref{bsum}, and \eqref{wsum} without reference to the unknown constants. The inequalities may also be implemented with outward bounds and strict tolerances.

\subsection{The gradient constant: reduced mesh and Gibbs integral}\label{cmesh}

We first construct the reduced family $\mathcal C_m$ and prove \eqref{cferr} and \eqref{gexpr}. The existence of a nontrivial extremal set, together with the exterior flux, lets us localize its weighted perimeter and control the defect under interpolation.

Use the reference bounds in \eqref{cbar}, the perimeter bound $P_*$ from \eqref{perlb}, and the exterior coefficient $A_R$ from \eqref{ext}. For an extremal set of positive load let $u=1_E$, $P=P_\mu(E)$. Then $P_*\le P\le\sqrt q$, the latter by \eqref{fish} and $C_n^\sharp>1$. For the CC cutoff equal to one on $B_R$ and zero outside $B_{2R}$ with gradient at most $1/R$, write $v=\chi_Ru$. For any $c\in[A_R,\overline C_n]$, the exterior bound gives
\begin{equation}\label{cap}
 (C_n^\sharp-c)P\le N_e(v)-c\mathcal V(v)+2c/R,\qquad
 \mathcal V(v)\le\sqrt q+1/R .
\end{equation}
Indeed, split $u=v+(1-\chi_R)u$ in the linear load, bound the exterior term by $c\mathcal V((1-\chi_R)u)$, and use the product rule to bound the sum of the two variations by $P+2/R$.

To approximate $v$, use the probability kernel $k_\delta$ of Section~\ref{mesh} as a group convolution on the left, $v_\delta(g)=\int k_\delta(h)v(h^{-1}g)dh$. This convolution commutes with the left invariant derivatives. Put $B_R^H:=8(n+1)(R+2)^2$, and use $p_-,p_+,L_p,H_p$ from \eqref{kbnd} on the Euclidean box $[-B_R^H,B_R^H]^D$ (thus $W=\sqrt{2n}B_R^H$, $Z=B_R^H$). Since $b_e=-\widehat X_e p$, its Euclidean gradient has bound $L_b:=(1+W/2)H_p+L_p/2$. For $y\in B_{2R}$, $h\in[-\delta,\delta]^D$, the product law gives $|hy-y|_{\mathbb R^D}\le d_\delta:=\sqrt D(1+R)\delta$. The intermediate points remain in the box just chosen. Consequently
\begin{equation}\label{bvsmo}
 |N_e(v_\delta)-N_e(v)|\le L_b d_\delta/p_-,\qquad
 \mathcal V(v_\delta)\le(1+L_p d_\delta/p_-)\mathcal V(v).
\end{equation}
For the load move the convolution to the known source and use $\int v\,dg\le1/p_-$. For the variation, use positivity of convolution, commutation with horizontal derivatives and $p(hy)\le p(y)(1+L_p d_\delta/p_-)$.

Average $v_\delta$ over the stabilizer $U(n-1)$ when $n\ge2$, preserving the load and not increasing the variation. Pass to the coordinates $(x,y,r',s)$ of \eqref{lv4} and on the half-box
\begin{equation*}
 [-B_R^H,B_R^H]^2\times[0,B_R^H]\times[-B_R^H,B_R^H]
\end{equation*}
use the fixed Kuhn mesh of side $h$; the axis $r'=0$ has free node values, while the other faces have zero values. For $n=1$ use the three dimensional box with the $r'$ coordinate omitted. The support of the smoothed function is strictly inside the latter outer faces, as follows from $|w|\le2R+\sqrt{2n}$ and $|z|\le R^2+1+\sqrt{2n}R$ after convolution and $s=z+xy/2$.

Let $M_1:=\max_i\|\partial_i k_\delta\|_1$, $M_2:=\max_{ij}\|\partial_i\partial_j k_\delta\|_1$. By writing $v_\delta(g)=\int k_\delta(gy^{-1})v(y)dy$, differentiating in $g$ (the group product has linear coefficients of size at most $1+R$), and then using $0\le v\le1$, the first and second Euclidean derivative bounds are $(1+R)M_1$ and $(1+R)^2M_2$. Unitary averaging increases these crude componentwise bounds by at most $D$ and $D^2$, respectively. Composing with $z=s-xy/2$ and taking $w'$ in a fixed radial direction yields a second derivative bound in the reduced coordinates
\begin{equation*}
 H_{R,\delta}:=(1+B_R^H)^2D^2(1+R)^2M_2+D(1+R)M_1 .
\end{equation*}
The compactly supported averaged function is smooth before passing to the radial coordinate, and the chosen radial section is smooth on the closed half-line. These facts justify the usual one sided derivatives at the free face $r'=0$.

Round its node values to $h^2\mathbb Z\cap[0,1]$ and use the affine interpolant $F$. Put $d_0=4$ for $n\ge2$, and $d_0=3$ for $n=1$. The gradient difference relative to the smooth function is at most $\sqrt{d_0}h(d_0 H_{R,\delta}+2)$ by \eqref{intp}. Both the reduced load and gradient operators in \eqref{lv4} have coefficient norm at most $3(1+B_R^H)$ on this box, and $\nu_n$ is a probability. Thus each of the load and variation interpolation errors is bounded by
\begin{equation*}
 e_{\rm FE}:=3(1+B_R^H)\sqrt{d_0}h(d_0 H_{R,\delta}+2).
\end{equation*}
In conjunction with \eqref{bvsmo}, this proves
\begin{align*}
 N_e(v)-c\mathcal V(v)\le{}&\ell(F)-cV(F)+E_{R,\delta,h},\\
 E_{R,\delta,h}:={}&L_b d_\delta/p_-+
 \overline C_n(L_p d_\delta/p_-)(\sqrt q+1/R)+(1+\overline C_n)e_{\rm FE}
\end{align*}
uniformly in $c\in[A_R,\overline C_n]$.

Take $R=m$ sufficiently large that $A_R\le\overline C_n$, and choose dyadic $\delta,h$ by the convention of Section~\ref{mesh} with $E_{R,\delta,h}<1/m$. Let $\mathcal C_m$ consist of the interpolants of all node assignments on this reduced box with free values in $\{0,h^2,\ldots,1\}$, not all zero, and the stated zero outer boundary values. These are the tests in \eqref{csum}, with the same mesh also used for \eqref{gibbs}. The lifted tests are compactly supported and have finite weighted variation, which is positive because a function with zero horizontal derivative is constant and the interpolation is injective in its free node values.

The family $\mathcal C_m$ constructed above consists of nonzero affine interpolants in these reduced coordinates, with nodal values in $[0,1]\cap h^2\mathbb Z$ on a prescribed finite mesh. Define
\begin{equation}\label{csum}
 \mathsf H_m:=\mathsf M_m\left(\left(\frac{|\ell(F)|}{V(F)}\right)_{F\in\mathcal C_m}\right).
\end{equation}
On the same mesh let $D_m$ be the number of free nodes and let $F_a$ denote the interpolant of an arbitrary real coefficient vector $a\in\mathbb R^{D_m}$. Set
$\ell_m(a):=\ell(F_a)$, $V_m(a):=V(F_a)$, and $j_m:=m^2D_m$. A second quantity using only integrals is
\begin{equation}\label{gibbs}
 \mathsf G_m:=\left[
 \frac{D_m!}{(D_m+j_m)!}
 \frac{\int_{\mathbb R^{D_m}}|\ell_m(a)|^{j_m}e^{-V_m(a)}da}
      {\int_{\mathbb R^{D_m}}e^{-V_m(a)}da}
 \right]^{1/j_m}.
\end{equation}
\begin{theorem}\label{cthm}
For each fixed rank $n$, these two explicit approximations satisfy
\begin{equation}\label{clim}
 C_n^\sharp=\lim_{m\to\infty}\mathsf H_m
       =\lim_{m\to\infty}\mathsf G_m.
\end{equation}
For all sufficiently large $m$, the finite approximations satisfy
\begin{align}
 \mathsf H_m&\le C_n^\sharp
       \le\max(e^{1/m}\mathsf H_m,A_m)+\frac{1+2\overline C_n}{mP_*},\label{cferr}\\
 \mathsf G_m&\le C_n^\sharp
       \le\max\!\left(\frac{m^{1/m^2}}{1-2/m}\mathsf G_m,A_m\right)
                  +\frac{1+2\overline C_n}{mP_*}.\label{gexpr}
\end{align}
In particular, both approximations have error $O_n(m^{-1})$ for each fixed $n$.

\end{theorem}

\begin{proof}[Proof of \eqref{cferr}]
Let $L_m$ be the maximum of the ratios in \eqref{csum}. By \eqref{mean}, $\mathsf H_m\le L_m\le e^{1/m}\mathsf H_m$; admissibility gives $L_m\le C_n^\sharp$. Take $c=\max(L_m,A_m)$ in \eqref{cap}. If $c\ge C_n^\sharp$, the upper error estimate holds. Otherwise $c\in[A_m,\overline C_n]$, and the approximating entry above has $\ell(F)-cV(F)\le0$, including the possibility $F=0$. Dividing \eqref{cap} by $P\ge P_*$ yields \eqref{cferr}. Since $A_m\to1<C_n^\sharp$, convergence follows. For large $m$, $A_m+(1+2\overline C_n)/(mP_*)<c_n\le C_n^\sharp$, so the maximum in the upper bound must be the moment term. The claimed order of the error follows.
\end{proof}

To prove \eqref{gexpr} we now use the real nodal coefficient space from \eqref{gibbs}. The function $V_m$ is a norm: its kernel consists only of the zero coefficient vector, by horizontal connectedness and the zero outer boundary values. Hence $e^{-V_m}$ has finite integral.
\begin{proof}[Proof of \eqref{gexpr}]
Let $L_m^{\rm aff}$ be the greatest value of $|\ell_m|$ on the unit ball of $V_m$. By homogeneity and integration of dilates, the expression in brackets in \eqref{gibbs} is the mean of $|\ell_m|^{j_m}$ for the uniform measure on that unit ball. Choose a maximum point $a_*$ with $\ell_m(a_*)=L_m^{\rm aff}$. For $m\ge3$ the translate of the ball scaled by $1/m$ about $(1-1/m)a_*$ lies in the unit ball and has relative volume $m^{-D_m}$. On it $|\ell_m|\ge(1-2/m)L_m^{\rm aff}$. Therefore
\begin{equation*}
 (1-2/m)m^{-1/m^2} L_m^{\rm aff}\le\mathsf G_m\le L_m^{\rm aff},\qquad
 L_m\le L_m^{\rm aff}\le C_n^\sharp .
\end{equation*}
The proof of \eqref{cferr} works with $L_m^{\rm aff}$ in place of $L_m$. Combining it with the last inequalities proves \eqref{gexpr}. As for \eqref{cferr}, the exterior term is eventually too small to be the maximum on the right; also $(1-2/m)^{-1}m^{1/m^2}=1+O(m^{-1})$. This proves the asserted error for $\mathsf G_m$ and completes \eqref{clim}.
\end{proof}

The spatial dimension in \eqref{lv4} stays fixed even though the node dimension in the coefficient integral grows. This describes a bridge from the capacity formulation to the moment method, rather than treating the endpoint norm incorrectly as the largest eigenvalue of a quadratic Green matrix.

\subsection{The Haar constant: localization and elementary sums}\label{amesh}

We use the additive functionals
\[
 \beta:=\sup_{\|f\|_2=1}\big(S(f)-q\mathcal E(f)\big),\qquad
 \beta_R:=\sup_{\substack{\|f\|_2=1\\\operatorname{supp}f\subset D_R}}
                  \big(S(f)-q\mathcal E(f)\big)
\]
on the Haar form domain. The following localization bound makes the approximation uniform over the full form domain.

\begin{lemma}\label{press}
For every $R\ge1$,
\begin{equation}\label{ploc}
 \beta_R\le\beta\le\beta_R+\frac{123nq}{20R^2}.
\end{equation}
\end{lemma}

\begin{proof}
First, the dilation $f_s=s^{Q/2}f\circ\delta_s$ satisfies $S(f_s)=S(f)+2q\log s$ and $\mathcal E(f_s)=s^2\mathcal E(f)$. Maximizing $S(f_s)-q\mathcal E(f_s)$ in $s$ gives $s^2=1/\mathcal E(f)$ and the value $S(f)-q\log\mathcal E(f)-q$. Taking the supremum proves $\alpha_n^\sharp=e^{1+\beta/q}$. We now establish the localization estimate \eqref{ploc}.

Let $\chi$ be the unit mass tent function
$\chi(g):=(3/2)^{D/2}\prod_{i=1}^D(1-|g_i|)_+$, and $\chi_R:=R^{-Q/2}\chi\circ\delta_{1/R}$. For $a\in\mathbb H^n$ put $f_a(g):=f(g)\chi_R(a^{-1}g)$, $m(a):=\int f_a^2dg$. By invariance of Haar measure, $\int m(a)da=1$, and the continuous translation IMS identity gives
$\int\mathcal E(f_a)da=\mathcal E(f)+\mathcal E(\chi_R)$. Indeed, the cross term vanishes upon integration in $a$ by differentiation of $\int\chi_R(a^{-1}g)^2da=1$. If $f$ is compactly supported, the entropy decomposition is
\begin{equation*}
 S(f)=\int m(a)S(f_a/\sqrt{m(a)})\,da+\int m(a)\log m(a)\,da-S(\chi_R).
\end{equation*}
Zero mass terms are omitted. The function $m$ is a probability mixture of translates and reflected copies of $\chi_R^2$, so convexity gives $\int m\log m\le S(\chi_R)$. Translating each normalized $f_a$ back to $D_R$, bounding its functional by $\beta_R$, and integrating the energy identity yield $S(f)-q\mathcal E(f)\le\beta_R+q\mathcal E(\chi_R)$. Now the one dimensional tent probability has derivative energy $3$, second moment $1/10$, and entropy $\log(3/2)-2/3$. The mixed central-horizontal terms vanish for their product, giving
\begin{equation*}
 S(\chi)=D(\log(3/2)-2/3),\qquad
 \mathcal E(\chi)=6n+\tfrac14(2n/10)3=123n/20 .
\end{equation*}
Scaling and the density argument following \eqref{FS} prove the result.
\end{proof}

In contrast to restricting the scale invariant quotient directly to a box, \eqref{ploc} controls the error at fixed spatial scale and keeps near optimal energies bounded. We next give a deterministic finite approximation to $\beta_R$ whose inputs are elementary.

Fix an integer $R\ge1$, put
$\mathcal Q_R:=[-R-2,R+2]^{2n}\times[-R^2-2,R^2+2]$,
let $V_R:=|\mathcal Q_R|$ and $W_R:=\sqrt{2n}(R+2)$. Use the mesh of Section~\ref{mesh}, with zero boundary values. On a simplex $T$ with vertices $g_i=(w_i,z_i)$ let the nodal values be $t_0,\ldots,t_D$, and write $F|_T=b_0+b_w\cdot w+b_z z$. When all nodal values are nonnegative the mass, energy, and entropy on $T$ admit the following elementary formulas:
\begin{align}
 M_T&:=|T|\frac{(\sum_i t_i)^2+\sum_i t_i^2}{(D+1)(D+2)},\notag\\
 E_T&:=|T|\left(|b_w|^2+b_z b_w\cdot J\overline w+
                \frac{b_z^2}{4}\frac{|\sum_i w_i|^2+\sum_i|w_i|^2}{(D+1)(D+2)}\right),
 \qquad \overline w:=\frac{\sum_i w_i}{D+1},\notag\\
 S_T&:=D!|T|[t_0,\ldots,t_D]H_D,\qquad
 H_D(t):=\frac{4t^{D+2}}{(D+2)!}
              \left(\log t-\sum_{j=3}^{D+2}\frac1j\right),\quad H_D(0):=0 .
 \label{cell}
\end{align}
Here the last line is a divided difference, for distinct $t_i$ equal to $\sum_i H_D(t_i)/\prod_{j\ne i}(t_i-t_j)$, and with repeated arguments given by its continuous Hermite extension (ordinary derivatives). The first two formulas follow by integrating barycentric coordinates, whose mixed second moments are $(1+\delta_{ij})/((D+1)(D+2))$. For the third, $H_D^{(D)}(t)=t^2\log t^2$; repeated application of the fundamental theorem of calculus gives the Hermite--Genocchi integral over the standard simplex, yielding exactly $S_T$. At zero all derivatives through order $D$ vanish. Thus $M_T,E_T,S_T$ equal the integrals of $F^2,|\nabla_H F|^2,F^2\log F^2$, respectively, without any spatial quadrature. For a nonzero nonnegative interpolant $F$, we thus have
\[
 \|F\|_2^2=\sum_T M_T,\qquad \mathcal E(F)=\sum_T E_T,\qquad S(F)=\sum_T S_T.
\]
Consequently the mass-normalized functional
\[
 \mathsf B(F):=\frac{S(F)}{\|F\|_2^2}-\log\|F\|_2^2
                         -q\frac{\mathcal E(F)}{\|F\|_2^2}
\]
is given entirely by elementary sums.

We next control the approximation error. Let $B_\chi:=S(\chi)-q\mathcal E(\chi)$, and note that $\beta_R\ge B_\chi$ for $R\ge1$. For unit mass tests of pressure at least $B_\chi-1$, the upper bound $S(f)\le q\log(S_n\mathcal E(f))$ and $\log x\le x/2$ show that
\begin{equation*}
 \mathcal E(f)\le B_0:=2(|\log S_n|+|B_\chi|/q+1)+1 .
\end{equation*}
It suffices to approximate such tests. Take nonnegative unit mass functions, since the modulus does not increase energy. Smooth a test $f$ supported in $D_R$ using the Euclidean convolution $v=k_\delta*f$ of Section~\ref{mesh}. The smoothed function is supported at distance at least one from the outer faces of $\mathcal Q_R$, has supremum at most $\|k_\delta\|_2$, and has second coordinate derivatives bounded by $H_\delta:=\max_{i,j}\|\partial_i\partial_jk_\delta\|_2$. Round its nodal values down to multiples of $h^2$ in $[0,A_\delta]$, where $A_\delta:=\lceil\|k_\delta\|_2\rceil+1$. The boundary values vanish. Combining \eqref{sme}, \eqref{sml}, and \eqref{intp}, we obtain an interpolation error controlled by the following quantities.

Define
\begin{align*}
 s&:=c_{n,R}\sqrt{\delta B_0}+\sqrt{V_R}(D^2H_\delta+2)h^2,\\
 t&:=C_0\sqrt{\delta B_0}+\sqrt{V_R}(1+W_R/2)\sqrt D(DH_\delta+2)h .
\end{align*}
Then $\|F-f\|_2\le s$ and $\mathcal E(F)^{1/2}\le\mathcal E(f)^{1/2}+t$. If $s<1/2$, the normalized function $G:=F/\|F\|_2$ satisfies $\|G-f\|_2\le2s$ and $\mathcal E(G)-\mathcal E(f)\le B'-B_0$, where $B':=(\sqrt{B_0}+t)^2/(1-s)^2$. The entropy error is controlled by the Sobolev inequality: with $\epsilon=1/(2n)$ and $C_\epsilon=4/\epsilon+2$,
\begin{equation*}
 |S(G)-S(f)|\le2s C_\epsilon\sum_{\pm}
             (2\sqrt{S_n B'})^{1\pm\epsilon}V_R^{1/2-(1\pm\epsilon)/p_*}.
\end{equation*}
This follows from $|(x^2\log x^2)'|\le C_\epsilon(x^{1-\epsilon}+x^{1+\epsilon})$ for $x\ge0$, Cauchy--Schwarz, and H\"older since $2(1+\epsilon)<p_*$. All errors depend only on the displayed data.

For a positive integer $m\ge2$ take $R=m$ and choose dyadic $\delta,h$ with $s<1/2$ and
\begin{equation}\label{merr}
 2s C_\epsilon\sum_{\pm}
 (2\sqrt{S_n B'})^{1\pm\epsilon}V_R^{1/2-(1\pm\epsilon)/p_*}
                            +q(B'-B_0)\le1/m .
\end{equation}
Use the common dyadic prescription of Section~\ref{mesh}, requiring additionally $s<1/4$ at $h=0$ and $s<1/2$ at the second step. The convergence of the error expressions guarantees that both scales can be chosen.

Let $\mathcal A_m$ be the finite family of interpolants of all interior node assignments with values in $h^2\mathbb Z\cap[0,A_\delta]$, not all zero, and zero boundary values. This specifies the family in \eqref{bsum}. Each normalized functional is given by the elementary simplex calculations above.

Define
\begin{equation}\label{bsum}
 \mathsf b_m:=\log\mathsf M_m\big((e^{\mathsf B(F)})_{F\in\mathcal A_m}\big).
\end{equation}
\begin{theorem}\label{athm}
The sharp Haar constant satisfies
\begin{equation}\label{alim}
 \alpha_n^\sharp=e^{1+\beta/q}
       =\lim_{m\to\infty}e^{1+\mathsf b_m/q}.
\end{equation}
For every integer $m\ge2$ the elementary approximation in \eqref{alim} satisfies
\begin{equation}\label{aferr}
 0\le\log\alpha_n^\sharp-1-\mathsf b_m/q
          \le\frac{2}{qm}+\frac{123n}{20m^2}.
\end{equation}

\end{theorem}

\begin{proof}[Proof of \eqref{aferr}]
By \eqref{mean}, the finite exponential mean satisfies $\mathsf b_m\le\max_{F\in\mathcal A_m}\mathsf B(F)\le\mathsf b_m+1/m$. Every entry is an admissible Haar test, so its pressure is at most $\beta$. On the other hand, for any near optimal unit mass test supported in $D_m$, \eqref{merr} constructs an entry whose pressure is at most $1/m$ below its pressure. Thus $\beta_m\le\mathsf b_m+2/m$. Combine these comparisons with \eqref{ploc} and $\alpha_n^\sharp=e^{1+\beta/q}$ to obtain \eqref{aferr} and the limit in \eqref{alim}.
\end{proof}

The formula \eqref{aferr} is intended as a precise evaluation procedure with an explicit global error, not as a practical search through the entire list at large $m$. The main point is that the localization estimate \eqref{ploc} reduces the scale invariant variational problem to one with bounded energy. Without that estimate a discretization of the quotient would only supply an uncontrolled sequence of lower bounds.

\subsection{The heat kernel constant: approximation uniform at constants}\label{wmesh}

We construct the family $\mathcal W_m$ and prove \eqref{wferr}. We localize normalized directions rather than the original functions. Retain $B$, $B_E(R)$, $\theta_n$, $k_R$, and $e_R$ from Section~\ref{heat} and take $R=m$ in \eqref{ecut}. Put $u=\chi_Rg$ for a normalized direction $g$. For this subsection use the larger box
$\mathcal Q_R:=[-2R-2,2R+2]^{2n}\times[-2R^2-2,2R^2+2]$, volume $V_R$, and horizontal and central bounds $W_R:=\sqrt{2n}(2R+2)$ and $Z_R:=2R^2+2$. Let $p_-,p_+,L_p$ be as in \eqref{kbnd} for these parameters.

Smooth $u$ by $k_\delta$ in Euclidean coordinates and use the mesh of Section~\ref{mesh}. Allow signed nodal values in $h^2\mathbb Z\cap[-A_\delta,A_\delta]$, with
\begin{equation*}
 A_\delta:=\lceil\|k_\delta\|_2\sqrt{B/p_-}\rceil+1,\qquad
 H_\delta:=\sqrt{B/p_-}\max_{ij}\|\partial_i\partial_j k_\delta\|_2 .
\end{equation*}
The bounds $\|u\|_{L^2(dg)}\le\sqrt{B/p_-}$ and $\mathcal E(u)\le B_E(R)/p_-$ justify these choices. Combining \eqref{sme}, \eqref{sml}, and \eqref{intp} yields an approximating entry $F$ with
\begin{equation*}
 \|F-u\|_{L^2(\mu)}\le s,\qquad
 \mathcal E_\mu(F)^{1/2}\le\mathcal E_\mu(u)^{1/2}+t,
\end{equation*}
where we may take
\begin{align*}
 s&:=\sqrt{p_+}\left(c_{n,2R}\sqrt{\delta B_E(R)/p_-}
                             +\sqrt{V_R}(D^2 H_\delta+2)h^2\right),\\
 t&:=\left(\sqrt{1+L_p\sqrt D\delta/p_-}-1\right)\sqrt{B_E(R)}
     +\sqrt{p_+/p_-}\,C_0\sqrt{\delta B_E(R)}\\
 &\qquad+\sqrt{p_+V_R}(1+W_R/2)\sqrt D(DH_\delta+2)h .
\end{align*}
Indeed, in the weighted norm of the principal convolution term, Jensen's inequality and the Lipschitz bound for $p$ give
$\|k_\delta*\nabla_Hu\|_{L^2(\mu)}^2\le(1+L_p\sqrt D\delta/p_-)\mathcal E_\mu(u)$. The remaining Fourier commutator estimate of \eqref{sme} is applied in the unweighted norm and multiplied by $\sqrt{p_+}$. Thus all the errors tend to zero for fixed $R$ by choosing $\delta$ and then $h$ small.

For $\gamma:=1/(2n)$, $H:=p_+^{1/p_*}\sqrt{S_n/p_-}(\sqrt{B_E(R)}+t)$, and $B':=(\sqrt B+s)^2$, use the uniform entropy estimates of Lemma~\ref{scal} to get
\begin{equation}\label{eapp}
 \begin{split}
 &|\operatorname{Ent}_\mu((a+u)^2)-\operatorname{Ent}_\mu((a+F)^2)|\le e_{\rm app},\\
 & e_{\rm app}:=C_\gamma s[(2H)^{1-\gamma}+(2H)^{1+\gamma}]
                        +h_{B'}(s+(2\sqrt B+s)s).
 \end{split}
\end{equation}
Here $H$ bounds the $L^{p_*}(\mu)$ norms of both functions by \eqref{FS}, and the first term follows by Cauchy--Schwarz from \eqref{Jder}. The second controls the change of the first and second moments in \eqref{Jid}. Importantly, there is no dependence on $a$; passage to the limit in $a$ also gives the bound at $a=\infty$ in the notation of \eqref{qamp}.

It remains to replace the amplitude by finitely many scalars. For each entry $F$, one has $|F|\le A_\delta$. Write $G=F-\mu F$, $b=a+\mu F$, and $v=\mu G^2$. If $a\ge4A_\delta+1$, then $b>0$ and $|G/b|\le2/3$. Taylor expansion of $(1+t)^2\log(1+t)^2$ at zero through degree two and of $(1+x)\log(1+x)$ at zero shows that
\begin{equation*}
 |\operatorname{Ent}_\mu((a+F)^2)-2\operatorname{Var}_\mu F|
                                      \le100(1+A_\delta)^3/a .
\end{equation*}
For the first Taylor expansion the absolute third derivative on $|t|\le2/3$ is at most $12$, and $v/b^2\le4/9$, so the displayed constant allows both remainders. On a bounded amplitude interval $[0,A_*]$, the entropy as a function of $a$ has Lipschitz constant at most $20(1+(A_*+A_\delta)^2)$, by the derivative bound for $x^2\log x^2$ and the fact that $\sqrt{\mu(a+F)^2}$ is $1$-Lipschitz in $a$. Choose
\begin{equation*}
 A_*:=\lceil100m(1+A_\delta)^3+4A_\delta+1\rceil,\qquad
 K_a:=\lceil20m(1+(A_*+A_\delta)^2)\rceil .
\end{equation*}
Then the list $a=0,1/K_a,\ldots,A_*$ together with $a=\infty$ approximates the entropy value at any nonnegative amplitude with absolute error at most $1/m$. The value at infinity is $2\operatorname{Var}_\mu F$.

For $R=m$ choose dyadic $\delta,h$ such that
\begin{equation*}
 \overline\omega(2\sqrt{B_E(R)}t+t^2)+e_{\rm app}<1/m.
\end{equation*}
Use the common dyadic prescription of Section~\ref{mesh}. Define $\mathcal W_m$ to be all pairs $(F,a)$ in which $F$ is the interpolant of a nonzero signed interior node list with values in $h^2\mathbb Z\cap[-A_\delta,A_\delta]$ (and zero boundary values), and $a$ belongs to the finite amplitude list just constructed, including infinity. This specifies \eqref{wsum}. Each ratio involves only ordinary heat kernel integrals; outside the box $F=0$, so the remaining mass and entropy contributions are determined by the remaining heat kernel probability.

The family $\mathcal W_m$ constructed above consists of pairs $(F,a)$ with $F$ a nonzero signed affine interpolant and $a$ belonging to a prescribed finite subset of $[0,\infty]$. Define
\begin{equation}\label{wsum}
 \mathsf W_m:=\mathsf M_m\left(
             \left(\frac{\mathcal S_a(F)}{\mathcal E_\mu(F)}\right)_{(F,a)\in\mathcal W_m}
                       \right).
\end{equation}
\begin{theorem}\label{wthm}
For each fixed rank $n$,
\begin{equation}\label{wct}
 \omega_n^\sharp=\lim_{m\to\infty}\mathsf W_m .
\end{equation}
For every $m\ge2$ the finite kernel mean satisfies
\begin{equation}\label{wferr}
 \mathsf W_m\le\omega_n^\sharp\le
     B_E(m)\max(e^{1/m}\mathsf W_m,\theta_n)+e_m+2/m .
\end{equation}
In particular $0\le\omega_n^\sharp-\mathsf W_m=O_n(m^{-1})$.
\end{theorem}

\begin{proof}[Proof of \eqref{wferr}]
The energy of each nonzero node list is positive by horizontal connectedness and compact support. Each ratio is bounded by $\omega_n^\sharp$; at $a=\infty$ use linearization. If $L_m$ is the maximum ratio in \eqref{wsum}, then by \eqref{mean} $\mathsf W_m\le L_m\le e^{1/m}\mathsf W_m$. For any normalized direction $g$, approximate $u=\chi_Rg$ by the entry $F$ above and use the amplitude discretization. This gives
\begin{equation*}
 \operatorname{Ent}_\mu((a+u)^2)
 \le L_m\mathcal E_\mu(F)+e_{\rm app}+1/m
 \le L_m\mathcal E_\mu(u)+2/m .
\end{equation*}
If $F=0$ the entropy of $a+F$ vanishes, so the same bound holds. Combine with \eqref{ecut} and \eqref{ims} to obtain \eqref{wferr}. Since $\theta_n<\omega_n^\sharp$, $B_E(R)\to1$, and $e_R\to0$, the bounds force convergence to the sharp constant in \eqref{wct}. Moreover, for all sufficiently large $m$ the maximum on the right of \eqref{wferr} must equal its first entry: otherwise $B_E(m)\theta_n+e_m+2/m<\omega_n^\sharp$. The error estimate of order $m^{-1}$ now follows from $e_m=O_n(m^{-1})$ and $B_E(m)=1+O_n(m^{-2})$.
\end{proof}

The definition is explicit in the kernel, its low derivatives and ordinary integrals, regardless of which alternative of the compactness result holds. For certified numerical evaluation of all inputs with prescribed accuracy one would in addition need quantitative quadrature estimates for the improper kernel integral $Z$ in \eqref{eta}. No actual large scale numerical evaluation of \eqref{wsum} is asserted here.

\appendix

\section{Numerical heat kernel comparisons}\label{kerap}
We verify the constants in Lemma~\ref{kenv}. The qualitative two-sided estimates of \cite{Eld09,Li10,BC18} do not specify our particular numerical reference bounds. The following argument is included for that reason.

\begin{proof}[Proof of Lemma~\ref{kenv}]
We first recall an elementary estimate for a log-concave density $k$ on the line with mean $a$, variance $\sigma^2$, and maximum $M$. One has
\begin{equation}\label{logc}
 \frac{1}{e\sqrt{12}\,\sigma}\le k(a)\le\frac{\sqrt2}{\sigma}.
\end{equation}
In fact, writing $V:=\log(M/k)$, convexity and dilation about a mode show that $\int e^{-tV}\ge t^{-1}\int e^{-V}$ for $t\ge1$. Differentiation at $1$ gives $\int Vk\le1$, whence $k(a)\ge M/e$ by Jensen. The bound $M\ge1/(\sqrt{12}\,\sigma)$ follows by integrating $\mathbb P(|Z-a|>t)\ge(1-2Mt)_+$. For the reverse bound, translate the mode to zero and let $p_+,p_-$ be the masses of the two half-lines. Log-concavity of their tail integrals implies $\mathbb P(Z>t)\le p_+e^{-Mt/p_+}$ and the analogous bound on the left. Hence $\sigma^2\le\mathbb E Z^2\le2(p_+^3+p_-^3)/M^2$. This proves \eqref{logc}; in particular the weaker bounds $3/(16e\sigma)$ and $8/\sigma$ also hold.

By symmetry suppose $z\ge0$, and use $A,B$ from \eqref{tlfn} on $[0,\pi)$.
Under the exponential tilt of $k_\zeta$ with parameter $\theta$, the mean and variance are $nA(\theta)+\zeta B(\theta)$ and $\sigma^2:=nA'(\theta)+\zeta B'(\theta)$, respectively. Choose the unique parameter for which the mean equals $z$. Equation \eqref{logc} applied to the tilted density implies
\begin{equation}\label{tilt}
 p(g)\asymp \frac{(4\pi)^{-n}(\theta/\sin\theta)^n}{\sigma}
                  e^{-\zeta\theta\cot\theta-\theta z},
\end{equation}
with the two constants in \eqref{logc} after removing $1/\sigma$. The tilt is only a tool in this proof, not an input to the final constant formulas.

The geodesic parameter $\tau\in[0,\pi)$ off the center axis is given by
\begin{equation*}
 r=s\,\frac{\sin\tau}{\tau},\qquad
 z=\frac{s^2(\tau-\sin\tau\cos\tau)}{4\tau^2}=\zeta B(\tau).
\end{equation*}
These are the standard geodesic formulas in this normalization; see \cite{Eld09}. In particular, $\theta\le\tau$. Put $D_\theta:=\pi-\theta$, $D_\tau:=\pi-\tau$, $x:=\zeta/D_\theta$, and $u:=\sin\tau/\tau$. The partial fraction formulas give
\begin{equation*}
 D_\theta^{-2}\le A'\le4D_\theta^{-2},\qquad
 (\pi/2)D_\theta^{-3}\le B'\le32\pi D_\theta^{-3}.
\end{equation*}
For example, $A'=2\sum_{j\ge1}(a_j^2+\theta^2)/(a_j^2-\theta^2)^2$, and $B'=4\sum_{j\ge1}a_j^2(a_j^2+3\theta^2)/(a_j^2-\theta^2)^3$; the first summands and $\sum j^{-2}<2$ give the stated bounds. Also $A(\theta)D_\theta\le2$ by the elementary cotangent inequalities. Since $S_0(v):=\zeta v\cot v+vz$ has derivative $z-\zeta B(v)$,
\begin{equation*}
 0\le s^2/4-S_0(\theta)=\int_\theta^\tau(z-\zeta B(v))\,dv
 \le nA(\theta)D_\theta\le2n .
\end{equation*}
The remaining comparisons are
\begin{equation*}
 \frac{1+rs}{200}\le n+x\le n(1+rs),\qquad
 \frac{1+s^2}{64\pi n(1+rs)}\le D_\theta^{-1}
                         \le\frac{2(1+s^2)}{1+rs}.
\end{equation*}
For the first, use $rs/(2\pi^2)\le\zeta/D_\tau\le rs/(2\pi)$ and the mean equation to obtain $(\zeta/D_\tau)^2\le65x^2+(16n/\pi)x\le68(n+x)^2$. For the second, $A(\theta)\ge D_\theta^{-1}-\pi^{-1}$ gives $D_\theta^{-1}\le1+s^2$, while $D_\theta^{-1}\le u^{-1}$. The minimum of these upper bounds is at most $2(1+s^2)/(1+s^2u)$. If $\tau\le\pi/2$, then $u\ge2/\pi$ and the lower bound is immediate. Otherwise $z\ge s^2/(4\pi)$ and the mean equation gives $s^2/(4\pi)\le4n/D_\theta+4\pi s^2u^2/D_\theta^2$. At least one term is at least $s^2/(8\pi)$, which gives the desired lower bound using also $D_\theta^{-1}\ge1/\pi$. Finally,
$(\pi/2)D_\theta^{-1}\le\theta/\sin\theta\le(\pi^2/2)D_\theta^{-1}$ and
$D_\theta^{-2}(n+x)\le\sigma^2\le32\pi D_\theta^{-2}(n+x)$. Substituting in \eqref{tilt}, with the weaker constants following \eqref{logc}, yields $\ell_n$ and $u_n$.

For $n=1$ put $h(v):=v/\sin v$. Since $h/\sqrt{A'}=v/\sqrt{1-(\sin v/v)^2}$, the lower bound $\sqrt3\le h/\sqrt{A'}$ follows from $\sin v/v\ge1-v^2/6$ for $v^2\le3$ (it is immediate for $v^2\ge3$). Euler's product for $\sin v/v$ gives $\sin v/v\le1-v^2/\pi^2$, hence $h/\sqrt{A'}\le\pi$. The inequalities
$h\le B'/A'\le4h$ follow from
$1/2\le(\sin v/v-\cos v)/(1-(\sin v/v)^2)\le2$. Indeed $(1+\cos v)/2\le\sin v/v\le(2+\cos v)/3$: the lower bound follows from $2\tan(v/2)\ge v$, and the derivative of $v(2+\cos v)-3\sin v$ is $2\sin(v/2)[2\sin(v/2)-v\cos(v/2)]\ge0$. These yield the bounds on the ratio upon division by $1-(\sin v/v)^2$. The partial fraction sum with the first term separated gives $A(\theta)D_\theta\le7/6$: with $a:=\theta/\pi$, it is at most $2a/(1+a)+3a(1-a)/2\le7/6$. Write $X:=\zeta h(\theta)$ and $Y:=\zeta h(\tau)$, so that $X\le Y$ and $rs=4Y$. From $A\le h$, $B(v)\ge(h(v)^2-1)/\pi$, and $B(v)\le(\pi/2)h(v)^2$ (the latter follows by separating $v\le\pi/2$ from $v\ge\pi/2$), we have $Y^2\le6X^2+\pi X$, hence $Y\le3X+1$. The estimates
\begin{equation*}
 \frac{\sqrt3}{\sqrt{1+4X}}
 \le\frac{h(\theta)}{\sqrt{A'+\zeta B'}}
 \le\frac\pi{\sqrt{1+X}},\qquad
 1+4Y\le12(1+X)
\end{equation*}
together with \eqref{logc} now give \eqref{kone}. All comparisons extend to the center axis by continuity.
\end{proof}

\section{Uniform contour estimate for the flux refinement}\label{shpap}
We prove \eqref{shift}--\eqref{scor2}, using the conditional saddle point and the notation of Section~\ref{flux}. The parameter $n$ varies, so spatial asymptotics at fixed $n$ do not provide the required uniform estimate.

\begin{proof}[Proof of \eqref{shift}--\eqref{scor2}]
Shift the contour in \eqref{kform} to $\xi+i\theta$, using the analyticity of the integrand in the strip $|\operatorname{Im}\lambda|<\pi$ and its exponential decay on horizontal lines. Set
\begin{equation*}
 R_\theta(\xi):=\frac{(\xi+i\theta)/\sinh(\xi+i\theta)}{\theta/\sin\theta},
 \qquad T_\theta(\xi):=(\xi+i\theta)\coth(\xi+i\theta)-\theta\cot\theta .
\end{equation*}
At $\theta=0$ these are understood by continuity. The two real identities
\begin{align*}
 |R_\theta(\xi)|^2
 &=\frac{1+\xi^2/\theta^2}{1+\sinh^2\xi/\sin^2\theta},\\
 \operatorname{Re}T_\theta(\xi)
 &=\frac{\sinh^2\xi}{\sinh^2\xi+\sin^2\theta}
          (\xi\coth\xi-\theta\cot\theta)
\end{align*}
are useful at every signed angle. For $|\theta|\le3\pi/4$, put $\sigma:=1$, $M:=n+\zeta$. Otherwise put $\sigma:=\pi-|\theta|$, $M:=n+\zeta/\sigma$. After the change $\xi=\sigma u$, the contour integral, with its positive prefactor removed, is the integral of $e^{M\Psi(u)}$, where
\begin{equation*}
 M\Psi(u):=n\log R_\theta(\sigma u)-\zeta T_\theta(\sigma u)+i\sigma zu .
\end{equation*}
The logarithm is chosen near zero, and outside this neighborhood the exponential expression is used directly. One has $\Psi(0)=\Psi'(0)=0$ and $-\Psi''(0)=h:=H\sigma^2/M\asymp1$. On a fixed complex disk $|u|<c$ all derivatives of $\Psi$ of each fixed order are uniformly bounded: away from the poles this follows from analyticity, and near the poles it follows by factoring out the simple pole of $1/\sinh$ and the simple pole of $\coth$. More explicitly, $R_\theta(\sigma u)$ and $\sigma T_\theta(\sigma u)$ are uniformly analytic there with $R_\theta(0)=1$, and $\sigma |z|/M$ is bounded by the mean equation. By conjugate symmetry,
\begin{equation*}
 \operatorname{Re}\Psi(u)=-hu^2/2+O(u^4),\qquad
 \operatorname{Im}\Psi(u)=O(u^3).
\end{equation*}

Here the tails of the contour integrals are uniform even as $\theta$ approaches a pole. For $|u|\ge c$ the two real identities show that $|R_\theta(\sigma u)|\le1-c_1$ and $\operatorname{Re}T_\theta(\sigma u)\ge c_1/\sigma$, where $c_1>0$ may depend on $c$ only. To see this near a pole, use $\sin^2\theta\asymp\sigma^2$, $\theta\cot\theta\asymp-1/\sigma$, and $\sinh^2(\sigma u)\ge\sigma^2u^2$. Away from the poles use $\sinh^2 u>u^2$ for $u\ne0$ and $u\coth u>1$. Retain four powers of $|R_\theta|$ when estimating the integral with the weight $(1+u^2)e^{2\sigma |u|}$. Away from the poles $|R_\theta(u)|\lesssim(1+|u|)e^{-|u|}$; near the poles $|R_\theta(\sigma u)|\lesssim(1+u^2)^{-1/2}$ when $|\sigma u|\le1$, and $|R_\theta(\sigma u)|\lesssim\sigma(1+|\sigma u|)e^{-|\sigma u|}$ otherwise. Thus the weighted tail integrals are $O(e^{-c_2 M})$ for $n$ sufficiently large. The same tail estimates apply with the amplitudes of the first derivatives in \eqref{scor2} away from the poles.

On the small real interval about zero the real part of $e^{M\Psi(u)}$ differs from $e^{-Mhu^2/2}$ by
$O((Mu^4+M^2u^6)e^{-c_3 Mu^2})$. The imaginary part is $O(M|u|^3 e^{-c_3Mu^2})$. Integration gives
\begin{equation*}
 I_0:=\int e^{M\Psi(u)}du
 =\sqrt{2\pi/(Mh)}(1+O(M^{-1})),\qquad
 \frac{\int u^2\operatorname{Re}e^{M\Psi(u)}du}{I_0}
 =\frac1{Mh}+O(M^{-2}).
\end{equation*}
The complex translation multiplies the integrand by $e^{-2i\theta-2\sigma u}$. The even part of the latter real exponential is $1+2\sigma^2u^2+O(u^4)$ on the small interval, and the odd part is $O(|u|)$. Consequently $e^{2i\theta}k$ has real part $1+2\sigma^2/(Mh)+O(M^{-2})$ and imaginary part $O(M^{-1})$. Since $\sigma^2/(Mh)=1/H$ and $M\ge n$, taking the modulus proves \eqref{shift}. For the scores, differentiate the original integral before shifting the contour. The amplitudes $-(\xi+i\theta)\coth(\xi+i\theta)$ and $i(\xi+i\theta)$ have values $-\theta\cot\theta$ and $-\theta$ at $\xi=0$. In the scale $\sigma=1$, the linear terms integrate to $O(M^{-1})$ after normalization, using the imaginary part estimate just obtained. The quadratic remainders have the same order. This proves \eqref{scor2}.

\end{proof}

\section{Uniform clipping estimates in the Haar problem}\label{trapp}
We prove \eqref{corr}--\eqref{mom4}, keeping all the notation of the radial transport argument in Section~\ref{haar}. In particular, expectations without a subscript are for the joint density $M_\lambda p_\lambda$, $R=\log n$ is the clipping threshold, and the three nonnegative deficits $D,D_0,\mathcal R$ satisfy the bounds established before \eqref{taisc}. The signed transport relation and truncation of the large conditional scales are essential.

\begin{proof}[Proof of \eqref{corr}--\eqref{mom4}]
Using the signed entropy identity for $L,L_1$ and \eqref{Lests}, we have
\begin{equation*}
 n|\mathbb E(uL)|\lesssim\mathbb E_M(|u|D_\lambda)+\mathbb E|uL_1|
                   \lesssim\sqrt{D_0}+RD_0 .
\end{equation*}
The last step uses $|x|\lesssim\sqrt{\Phi(e^x)}+\Phi(e^x)$ and $\mathbb E_M u^2=O(1)$. Replacing the difference $Z_p-Z_g$ by the difference of their clipped versions only adds a contribution on
$A:=\{|Z_g|>R/2\}\cup\{|Z_p-Z_g|>R/2\}$. By \eqref{zlaw}, the gamma tail bound, \eqref{taisc}, the truncated square and tail estimates for $d_0$, and \eqref{Lests}, one has $\mathbb P(A)=O(1/(nR^2))$. More explicitly, on $|d_0|\le n$ use the square estimate at threshold a constant times $R\sqrt n$, while on $|d_0|>n$ use its first moment bound. The same threshold for $c_*$ lies past $K_1$ for large $n$, and the first estimate of \eqref{taisc} gives a smaller bound. For $L$ use its squared bound on $|L|\le1$ and its large value bound outside. The error after multiplying by $\sqrt n$ is at most
\begin{equation*}
 C R n\mathbb E(|L|1_A)\lesssim R(\sqrt{nD_0\mathbb P(A)}+D_0)
                         \lesssim\sqrt{D_0}+RD_0 .
\end{equation*}
To compare the clipped Gaussian target to $-c/\sqrt n$, use the translation law \eqref{zlaw} and $\mathbb E_Mu=0$. Unless $|Z^0|>R/2$ or $|c|>R\sqrt n/2$, the clipped difference is exactly $-c/\sqrt n$. The first event has negligible error by independence and the gamma tails. On the support of $u$ the reference scale $c_0=c_*+d_u$ is $O(R)$. Thus the other event forces $|e_0|>R\sqrt n/4$ for large $n$. Equation \eqref{remsc} gives
\begin{equation*}
 \mathbb E_M[|uc|1_{|c|>R\sqrt n/2}]
       \lesssim R\mathcal R((R\sqrt n)^{-1}+n^{-1})
       \lesssim\mathcal R/\sqrt n .
\end{equation*}
This proves \eqref{corr}.

For \eqref{var}, first compare to $Z^0-c_0/\sqrt n$. On $c_*\le K_1$, the square moment of $c_0$ is uniformly bounded by \eqref{taisc} and $d_u=O(|u|)$. Its clipped square expectation is at most $1+O(n^{-1})$ by the independent moments of $Z^0$. The complementary contribution is at most $R^2\mathbb P(c_*>K_1)=O(RD+n^{-1})$. On $|e_0|\le n$, the squared displacement from this reference target to $Z_g$ has mean $O(\mathcal R/n)$; on $|e_0|>n$ the clipped squares contribute at most $2R^2 O(\mathcal R/n^2)$. Cauchy--Schwarz controls the resulting square expectation error by $O(\sqrt{\mathcal R/n}+\mathcal R/n)$. Similarly, the displacement from $Z_g$ to $Z_p$ is $-2\sqrt n L$. On $|L|\le1$ its squared mean is $O(D_0)$ by \eqref{Lests}, and the complement contributes $O(R^2 D_0/n)$. This proves \eqref{var}.

Finally $\mathbb E|Z_p-Z^0|=O(n^{-1/2})$. Since the clipped fourth power is Lipschitz with constant $4R^3$, its expectation is bounded. To estimate the signed third moment, restrict first to $|L|\le1$, $|d_0|\le n$, and $c_*\le K_1$. There the squared displacement between $Z_p$ and $Z^0$ has mean $O(n^{-1})$. For the clipped variables use the difference of cubes, the fourth moment of $Z^0$, and Cauchy--Schwarz. The error is $O(n^{-1/2}+R/n)$. On the complement, the probability is $O(n^{-2}+1/(n\log n))$ by \eqref{taisc} and the scale and transport bounds. Multiplying by $2R^3$ still gives $o(n^{-1/2})$. The clipped signed third moment of $Z^0$ is $O(n^{-1/2})$ by its cumulant estimates and tails. This proves \eqref{mom4}.
\end{proof}

\section{Moment coefficients for the first positive eigenvalue}\label{spapp}
We collect the coefficients of the polynomial approximation used in Section~\ref{spec}, so its proof is reproducible without repeating lengthy rational arithmetic in the main text. Set $h=n^{-1/2}$, $T=h(R/4-n)$, and $Z=hz$. The variables $x,y$ refer to the first conjugate pair. To evaluate every displayed polynomial, expand in monomials and use the following exact rule. For integers $a,b,j,k\ge0$ with $a,b,k$ even, let $m=(a+b)/2$, $\zeta=R/4$, and write $P_k(n,\zeta)=\mathbb E(z^k\mid w)$ from \eqref{moms}. Then
\begin{equation}\label{scmom}
 \mu(x^a y^b T^j Z^k)
 =\frac{a!b!}{(a/2)!(b/2)!}\,h^{j+k}
      \mathbb E_{\zeta\sim\operatorname{Gamma}(n+m,1)}
             [(\zeta-n)^j P_k(n,\zeta)] .
\end{equation}
The moment is zero if $a,b$ or $k$ is odd. To calculate the right side, use $\mathbb E\zeta^i=(n+m)_i$ and $n=h^{-2}$. This follows by Gaussian polar integration and conditional evenness, and uses no approximation to the kernel density. In particular, the moments in these finite computations are rational polynomials after cancellation of their apparent negative powers of $h$. Boundedness follows as well from the gamma centered moment recursion and the conditional moment identity.

\subsection{Polynomial approximation to the score}
Use the linear systems in Section~\ref{spec} for $F=\sum_{i=0}^5h^iF_i$, $G=\sum_{i=0}^5h^iG_i$. Inserting the rule \eqref{scmom} gives the following coefficients.

\begin{align*}
 F_0&=0,&G_0&=-Z/2,\\
 F_1&=(Z^2-1)/6,&G_1&=TZ/3,\\
 F_2&=T/9-2TZ^2/9,&G_2&=-2T^2Z/9+Z^3/18-Z/6,\\
 F_3&=2T^2Z^2/9-2T^2/27-7Z^4/270+Z^2/10-1/45,
 &G_3&=4T^3Z/27-14TZ^3/135+TZ/5 .
\end{align*}
The last two orders are
\begin{align*}
 F_4&=-16T^3Z^2/81+4T^3/81+26TZ^4/405-8TZ^2/45+T/45,\\
 G_4&=-8T^4Z/81+52T^2Z^3/405-8T^2Z/45-Z^5/90+Z^3/18-Z/27,\\
 F_5&=40T^4Z^2/243-8T^4/243-8T^2Z^4/81+28T^2Z^2/135-2T^2/135\\
 &\hspace{1em}+19Z^6/3402-181Z^4/5670+79Z^2/2835+4/2835,\\
 G_5&=16T^5Z/243-32T^3Z^3/243+56T^3Z/405+19TZ^5/567
                    -362TZ^3/2835+158TZ/2835 .
\end{align*}

For a separate check of the error, form the scalar polynomial
\[
 1-4TF+4(1+hT)(F_T+G_Z)+4(1+hT)(F^2+G^2).
\]
Apply \eqref{scmom} term by term before collecting powers of $h$. The coefficients at powers $0,2,4,6,8,10$ vanish, the coefficient at $12$ equals $16710294646/120558375$, and odd powers vanish by parity. This gives \eqref{scre}; the remainder is $O(h^{14})$ since the computation involves finitely many bounded polynomial moments.

\subsection{Polynomial approximation to the eigenfunction}
Matching coefficients in $A_h g=\lambda g$ through degree four in $h$ gives $g=\sum_{j=0}^4h^jg_j$ with
\begin{align*}
 g_0&=x,\\
 g_1&=yZ/2,\\
 g_2&=-yTZ/4-x(Z^2-1)/24,\\
 g_3&=5yT^2Z/36+7xTZ^2/216-17xT/108-yZ^3/144-5yZ/144,\\
 g_4&=-35yT^3Z/432-53xT^2Z^2/2592+115xT^2/2592
        +7yTZ^3/864-25yTZ/864\\
 &\hspace{1em}-xZ^4/51840-29xZ^2/8640-1063x/51840 .
\end{align*}

In the expression for $A_h$ in Section~\ref{spec}, substitute these coefficients and the polynomials $F,G$ above. After subtracting $(1/2-h^2/4+7h^4/72)g$, the coefficients at powers $0,1,2,3,4$ are identically zero as polynomials in $(x,y,T,Z)$. This is a polynomial identity, before averaging. For the Rayleigh quotient use the two polynomials
\[
 g^2,\qquad
 g_x^2+g_y^2+h g_T(xg_x+yg_y)+(1+hT)(g_T^2+g_Z^2)+h g_Z(-yg_x+xg_y).
\]
Averaging each by \eqref{scmom} gives
\begin{align*}
 \mu(g^2)&=2+h^2/2-941h^4/1296-37651h^6/233280
                              -28046281h^8/18662400+O(h^{10}),\\
 \mathcal E_\mu(g)&=1-h^2/4-761h^4/2592+17399h^6/466560
                              -9026699h^8/12441600+O(h^{10}).
\end{align*}
The error of replacing the true eigenvalue by the quotient is controlled in Section~\ref{spec} by the residual and the next distinct eigenvalue. Merely computing the above ratio would give a one-sided trial bound, not the expansion of the spectral gap.

\section*{Acknowledgements}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgements}
S.-C. Mao is partially supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367).  Y. Zhang has received funding from
the European Research Council under the European Union's Horizon 2020
research and innovation programme (grant agreement GEOSUB, No.~945655).

\bigskip
\noindent\textbf{Competing interests.}
The author declares no competing interests.

\bigskip
\noindent\textbf{Data availability.}
No datasets were generated or analyzed in this study.

\section*{AI declaration}
\phantomsection
\addcontentsline{toc}{section}{AI declaration}
This work was developed with substantial assistance from OpenAI's ChatGPT. The authors directed the research agenda, while AI contributed to the development of mathematical ideas, construction and refinement of proofs, symbolic computations, literature searches, and manuscript preparation. The mathematical arguments have undergone multiple rounds of AI-assisted review, including exact symbolic verification of selected algebraic identities. However, no independent human verification or formal proof verification of the submitted manuscript has been carried out. The authors take responsibility for the submission and this disclosure, and welcomes independent mathematical scrutiny of the results.

\par\medskip
\phantomsection
\pdfbookmark[1]{References}{refs}

\medskip
\mbox{}\\
Sheng-Chen Mao\\
School of Mathematics and Statistics \\
Lanzhou University \\
No. 222 Tianshui South Road \\
Lanzhou 730000, P.R. China \\
Email: maoshengchen@lzu.edu.cn \quad or \quad maosci@163.com  

\mbox{}\\
Ye Zhang (\textit{Corresponding author})\\
SISSA  \\
via Bonomea, 265 \\
34136 Trieste, Italy \\
Email: yezhang@sissa.it \quad or \quad zhangye0217@gmail.com
\end{document}